%% file: main.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage{enumitem,needspace,etoolbox,booktabs,hyperref,bookmark}
\definecolor{inklink}{RGB}{27,72,108}
\hypersetup{colorlinks=true,allcolors=inklink,bookmarksnumbered=true,bookmarksdepth=2,
  pdftitle={Small witnesses to non-divisibility of graph homomorphism counts},
  pdfsubject={Graph homomorphisms and direct product recognition},
  pdfkeywords={graph homomorphisms, divisibility, direct products, finite witnesses}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 1pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\keepresult}[1]{\AddToHook{env/#1/before}{\Needspace{5\baselineskip}}}
\keepresult{theorem}\keepresult{lemma}\keepresult{proposition}
\AddToHook{env/proof/before}{\Needspace{2\baselineskip}}
\AddToHook{cmd/section/before}{\Needspace{6\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{5\baselineskip}}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}

\newtheorem{example}[theorem]{Example}
\keepresult{corollary}\keepresult{claim}\keepresult{definition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\diam}{diam}
\makeatletter
\patchcmd{\l@section}{1.0em \@plus\p@}{.47em \@plus\p@}{}{}
\patchcmd{\l@part}{2.25em \@plus\p@}{1.25em \@plus\p@}{}{}
\makeatother
\title{Small witnesses to non-divisibility of graph homomorphism counts}
\author{Contributed by Radu Curticapean, with no claim of authorship}
\date{}

\begin{document}
\begin{center}
{\LARGE\csname @title\endcsname\par}
\medskip
\csname @author\endcsname
\end{center}

\input{intro}

\clearpage
\begingroup
\small
\tableofcontents
\endgroup
\clearpage
\input{base}
\input{height}
\input{capacity}
\clearpage
\input{grow}

\clearpage
\input{reg}

\input{residual}
\clearpage
\input{fix}

\input{end}
\end{document}

%% file: intro.tex
\begin{abstract}
Let $G$ be a connected nonbipartite graph and let $H$ have $N$ vertices.
How large a connected simple graph $F$ is needed to show that the
number of homomorphisms from $F$ to $G$ fails to divide the number
from $F$ to $H$? For each fixed $G$ we prove that, for all sufficiently
large $N$, any failure has a witness on at most $(1-\varepsilon_G)N$
vertices for some $\varepsilon_G>0$. When both maximum degrees are
bounded, we prove the bound $N$ if both $|G|$ and $N/|G|$ are sufficiently
large. For simple regular $G$ under the same degree bound, $N$ suffices
for all sufficiently large $N$, uniformly in the ratio. Passing every test is equivalent to having $G$ as a
direct factor of $H$. Examples require exactly $N$ vertices with loops
allowed and $N-2$ with simple targets. The general bound $N$ remains open.
\end{abstract}

\section{How small a test will do?}

Write $h_X(F)=|\Hom(F,X)|$ for the number of maps from $V(F)$ to
$V(X)$ that send edges to edges. Lov\'asz's theorem gives a
benchmark for equality \cite[Theorem~5.29 and its proof]{lovasz-book}.
If two nonisomorphic simple graphs $G,H$ have at most $n$ vertices
each, some simple $F$ on at most $n$ vertices has $h_G(F)\ne h_H(F)$.
We may take $F$ connected, since counts multiply over components.

Does the same size bound work for divisibility? A connected simple
graph $F$ passes if $h_G(F)\mid h_H(F)$, with $0\mid b$ exactly when
$b=0$. A failed test is a \emph{witness}. Unequal counts alone need
not give a witness, since one can be a multiple of the other.

Our targets are finite nonempty undirected graphs without parallel edges.
Targets and factors may have loops, counted once in a degree and as odd
cycles. We assume $G$ connected and nonbipartite and allow arbitrary $H$.
Write $|X|=|V(X)|$, $m=|G|$ and $N=|H|$.

We already know that passing every possible test means $H$ has a hidden product structure containing $G$ as a factor.
The product in question is the direct product. Its vertices are pairs,
and an edge requires adjacency in both coordinates. Thus
\[
 h_{G\times Q}(F)=h_G(F)h_Q(F).
\]
For example, take $Q$ to be an edge with a loop on one end.
A map to $Q$ chooses an independent set, the vertices sent to its
unlooped end. For $H=C_5\times Q$ the quotient therefore counts the
independent sets of $F$ whenever $h_{C_5}(F)>0$. Both
$C_5$ and $H$ are simple. A simple two-vertex factor could not account
for $H$, since it would make $H$ bipartite.

\begin{theorem}[All tests]\label{thm:product}
Every test passes if and only if $H\cong G\times Q$ for some graph $Q$.
\end{theorem}

If $Q$ were given with $|G\times Q|=N$ and the targets were simple,
Lov\'asz's bound would let us check $H\cong G\times Q$ through order $N$.
Here we must infer that a single $Q$ works for all tests.

\begin{quote}
\textbf{Question.} If any test fails, must some test on at most $N$
vertices fail?
\end{quote}

The singleton detects $m\nmid N$. Once it passes, $K=N/m$ is the
prospective factor order and $\max(m,N)=N$, exactly the bound for equality.

\subsection{Results}
We give the bounds in the form of recognition theorems. Passing through
order $s$ means passing every test with at most $s$ vertices. Thresholds
in the statements are uniform in all parameters except those indicated.

\begin{theorem}[Fixed divisor]\label{thm:fixed}
For every fixed $G$ there exist $\varepsilon_G>0$ and $N_G$ such that
for every $H$ with $N\ge N_G$, passing through order
$(1-\varepsilon_G)N$ forces $H\cong G\times Q$.
\end{theorem}

\begin{theorem}[Both orders large]\label{thm:growing}
For each $D$ there is $b_D$ such that if both maximum degrees are
at most $D$, $m\ge b_D$ and $N/m\ge b_D$, passing through order
$N$ forces $H\cong G\times Q$.
\end{theorem}

\begin{theorem}[Bounded ratio]\label{thm:ratio}
Fix $D,L$. Suppose both maximum degrees are at most $D$, $G$ is
simple and regular, and $N/m\le L$. For all sufficiently large $N$
depending only on $D,L$, passing through order $N$ forces
$H\cong G\times Q$.
\end{theorem}

\begin{corollary}[Regular divisors]\label{cor:regular}
For every $D$ there is $N_D$ such that, if both maximum degrees are at
most $D$, $G$ is simple and regular, and $N\ge N_D$, any failure
has a witness of order at most $N$.
\end{corollary}
\begin{proof}
For $m<b_D$ take the largest threshold in Theorem~\ref{thm:fixed}
over the finitely many possible $G$. For the other divisors use
Theorem~\ref{thm:growing} or Theorem~\ref{thm:ratio} with $L=b_D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:product} from Theorem~\ref{thm:fixed}]
The forward implication follows by adjoining enough isolated vertices
to $H$, in groups of $m$, to reach $N_G$. This preserves passing on
the singleton and changes no count on a connected test with an edge.
In the resulting product $G\times Q$ the isolates occur precisely
over isolated vertices of $Q$, since $G$ has no isolates. Delete one
such vertex of $Q$ for each group added. The reverse implication is
multiplicativity.
\end{proof}

Connectedness and nonbipartiteness are conditions on the divisor.
For example $K_{1,2}$ divides $K_{1,8}$ numerically on all tests.
On a bipartite test with shore sizes $r,s$ the quotient is
\[
 \frac{8^r+8^s}{2^r+2^s}=4^r-2^{r+s}+4^s,
\]
also for $(r,s)=(1,0)$. Both counts vanish otherwise. A factor would
have three vertices with degrees satisfying $\sum d_i=4$ and
$\sum d_i^2=12$, by the singleton, edge and three-vertex path.
Since $0\le d_i\le3$, equality in $\sum d_i^2\le3\sum d_i$ would force
every degree to be zero or three, which is impossible.

\subsection{How late can the first failure be?}\label{sec:sharp}
The following examples show why we count vertices one at a time.
Even with degrees at most three, a universal bound smaller than $N$
would fail. We give both constructions, since removing the loops
changes how the obstruction is hidden.

\begin{proposition}\label{prop:sharp}
For every $n\ge3$ there are connected targets of order $n$ whose first
failure has order $n$. For every $n\ge6$ there are simple connected
targets of order $n$ whose first failure has order $n-2$.
\end{proposition}
\begin{proof}
A two-sheeted cover of a simple graph has two copies of each vertex,
with signs $0,1$. Lift edges preserving signs except on specified
switching edges, where the sign changes. A map from a connected test has
two lifts or none. It lifts exactly when each cycle traverses an even
number of switching edges in its image, with multiplicity. Indeed a
spanning tree propagates a chosen initial sign and the remaining edges
check the fundamental cycles. Any closed walk traversing an odd number
of switching edges contains a simple cycle with this property, by
splitting at repeated vertices and dropping backtracks.

First let $G$ be the path on $n$ vertices with a loop at each endpoint,
and $H=C_n$. The cycle $C_{2n}$ is the bipartite double cover of $G$
and a two-sheeted cover of $H$ with one switching edge. Every connected
bipartite test of order less than $n$ therefore has the same count in
both targets. There are exactly two lifts of each map into $G$, one per
choice of shore, and two of each map into $H$ by the switching rule.
Smaller nonbipartite tests have zero count into $H$ by bipartiteness or
odd girth.

To count closed walks of length $n$ in $G$, label the large cycle
modulo $2n$. Its reflection $x\mapsto-1-x$ identifies the two lifts of
each vertex of $G$. For odd $n$, any word of $n$ steps $\pm1$ has
odd displacement $b$. Its endpoint projects back to its start precisely
when $2x=-1-b\bmod 2n$, giving two initial lifts. Thus
$h_G(C_n)=2^n>2n=h_H(C_n)$. For even $n$ the displacement must be zero
in the large cycle, whereas in $H$ it can also be $\pm n$. Thus
\[
 h_G(C_n)=n\binom{n}{n/2},\qquad
 h_H(C_n)=n\left(\binom{n}{n/2}+2\right).
\]
The binomial coefficient exceeds two, so this test fails as well.

For the simple example let $L=n-5$. In $G$ join two disjoint triangles
by a path of length $L$ between specified vertices. In $H$ join two
vertices by three internally disjoint paths of lengths $3,3,L$.
Put $\ell=L+3=n-2$. In the double cover of $G$ the two triangles give
two six-cycles, each with opposite attachment points. The two lifted
paths connect the pairs of opposite points. This is also the two-sheeted
cover of $H$ obtained by switching on one edge of the length-$L$ path.
The shortest cycle using that edge has length $\ell$. Thus all smaller
bipartite tests have equal counts. Smaller nonbipartite tests have no
maps into $H$, which is bipartite for odd $L$ and has odd girth $\ell$
for even $L$.

When $\ell$ is odd, $h_H(C_\ell)=4\ell$ from the two shortest odd cycles.
When $\ell$ is even, precisely the $4\ell$ traversals of the cycles
using the switching edge fail to lift, giving
$h_H(C_\ell)=h_G(C_\ell)+4\ell$. In both cases
\[
 h_G(C_\ell)\ge 2(2^\ell+2(-1)^\ell)>4\ell
\]
by counting walks in the two triangles, whose adjacency eigenvalues
are $2,-1,-1$. Thus $C_\ell$ witnesses failure.
\end{proof}

\subsection{Relation to earlier work}
Recognition by equality of homomorphism counts goes back to Lov\'asz.
For simple graphs one can stop at the larger of the two target orders
by inverting the partition of a map into its fibers
\cite[Theorem~5.29 and its proof]{lovasz-book}. If a nonbipartite
factor is given on both sides of an isomorphism, one can cancel it
\cite[Theorem~5.37]{lovasz-book}. Dvo\v r\'ak
\cite[Theorems~12--14]{dvorak} studied how far one can restrict the
tests for equality, and how to recover a factor when the projection
onto the other factor is supplied. Numerical divisibility supplies
neither the quotient graph nor a projection.

Product factorizations enter twice. First, the ordinary and ordered
factorizations specify what has to be found in each component.
Second, the way an isomorphism acts on coordinates permits us to
compare different possible factors. Section~\ref{sec:base} gives the
precise version we need. Gluing graphs at named vertices also gives
a connection to recurrence sequences. A sum of powers has a rational
generating function. The classical Hadamard quotient theorem concerns
coefficientwise quotients of such functions over an infinite sequence
\cite[Theorem~A]{vdp}. Here we have only an initial interval, and
its length competes with the number of vertices already used by the
test. Section~\ref{sec:height} proves the required finite estimate.

An induced copy count is equivalent, up to the number of automorphisms,
to a multiplicity in a deck of induced subgraphs. Related reconstruction
results include those of Groenland, Johnston, Scott and Tan
\cite{cards} on smaller cards and Kostochka, Nahvi, West and Zirlin
\cite[Theorem~1.1]{cubrec} on deleting two vertices in cubic graphs.
Our regular reconstruction step in Section~\ref{sec:match} has
proportional counts only on connected nonbipartite graphs. It also
has to leave a positive fraction of the vertices available for the
arithmetic argument.

\subsection{Guide to the proofs}
Here is why the three ranges call for different arguments. In the
example $C_5\times Q$, the second coordinate is visible in the description
of the graph. From divisibility alone one sees only a list of integers.
A first goal is to represent those integers as counts into a common
object, even if negative coefficients are needed at first.

The two bounded-degree proofs share a local question. If adding
leaves suggests that a vertex has $b$ neighbors in the missing
factor, can $b+1$ named neighbors still behave as if they were
distinct? Section~\ref{sec:capacity} rules this out. The first
proof uses the rule on a bipartite graph, the second within a
prescribed color.

\begin{itemize}
\item In Part~\ref{grow:part} the integer quotients on bipartite tests
become a signed sum of counts into graphs of controlled degree.
This lets us inspect possible factors on the two shores of a double
cover. When both orders grow, inspecting one layer in each direction
costs a vanishing fraction of $N$. The expensive step is testing
whether the exchange of shores gives the right ordinary product. A
reconstruction argument saves space there.
\item In Part~\ref{reg:part} one layer can already use most of the
available vertices. We use regularity to control the number of
neighbors of each color in a prospective projection. Deleting a
sparse set of vertices makes room for numerical comparisons. We
then restore their neighborhoods and test consistency around cycles.
Section~\ref{sec:residual} treats the case where all positive degrees
of the dividend are already as small as possible.
\item Part~\ref{fix:part} is independent of the two bounded-degree
arguments. Readers interested only in a fixed divisor can go there
directly from Section~\ref{sec:base}. We separate a missing prime
factor by counting modulo an auxiliary prime. Small diameter allows
short tests. At large diameter we compare local factorizations along
a path, using small neighborhoods at intermediate positions. The
cost of those comparisons gives the strict saving in
Theorem~\ref{thm:fixed}.
\end{itemize}

Parameters used only in one proof are local to it. In particular we
will sometimes reuse the letters for orders after cancelling a common
factor. We use $\log$ for the natural logarithm unless a base is given.

\paragraph{AI statement.}
Radu Curticapean directed the research. AI systems developed the
mathematical arguments, prepared the manuscript, investigated the
literature, and conducted independent reviews of the proofs.
No claim of human authorship or priority is made.

%% file: base.tex
\part{Common tools}\label{part:base}
\section{Products, marks and the two shores}\label{sec:base}

To decide which factor a test should detect we describe the coordinates
of a product and the action of an isomorphism on those coordinates.
We then show how to discard factors that simply duplicate vertices.

\subsection{Two kinds of product}
An \emph{ordinary} target in the factorization argument is connected
and nonbipartite. An \emph{ordered} target is a connected bipartite graph
with at least one edge and with its two shores named left and right.
Maps of ordered graphs preserve shores. In their product, take pairs
of left vertices and pairs of right vertices, with adjacency required
in both coordinates. Write $X^{\rm op}$ for the result of interchanging
the names. Factors and counts in a single calculation will always use
the same convention.

For any graph $X$ its ordered double cover $\widehat X$ has left and
right copies of $V(X)$, with $x_L$ joined to $y_R$ precisely for
$x\sim_X y$. Its canonical exchange swaps the two copies. Each mapping
of a bipartite graph with named shores into $X$ lifts uniquely to a
shore-preserving map into $\widehat X$. In particular the count on a
connected source with an edge is a sum over ordered components of
$\widehat X$. An ordinary component contributes one such component,
and a bipartite component with an edge contributes its two orientations.

Vertices with the same neighborhood (including the vertex itself
if looped) are \emph{twins}. Collapse each twin class to one vertex of
weight its size. We call this the reduced graph, and recover the original
by replacing each vertex by the indicated number of twins. For a test
mapping to the reduced graph, the contribution is the product over
test vertices of the weights at their images. Marks specify
a list of classes, possibly with repetitions. When an image is pinned
to a particular vertex in its class, its weight is omitted.
A graph is \emph{thin} if no two distinct vertices are twins.

The identity is the looped singleton $J_1$ in the ordinary case and a
single ordered edge in the ordered case. A prime is a nonidentity
which cannot be written as a product of two nonidentities. Uniform
primes are $J_p$ (all edges and all loops on $p$ vertices), or the
complete ordered graphs of sizes $(p,1)$ and $(1,p)$, for an integer
prime $p$.

\subsection{Refinement on the reduced graph}
We need the coordinate conclusion also for class sizes and marks.
For ordinary factorization see McKenzie~\cite{mckenzie} and
van de Woestijne~\cite[Theorem~2.3]{vdw}.
The auxiliary graph below serves the purpose of a Cartesian skeleton
as in Hammack and Imrich~\cite{hi}.
For thin ordered products compare Wang~\cite[Theorems~1.3 and~1.4]{wang}.
We include the argument to make the weight and marking conventions precise.

\begin{proposition}\label{prop:factor}
In each setting prime factorizations exist. An isomorphism between two
prime products matches the nonuniform coordinates and acts on their
twin classes by separate weight-preserving isomorphisms. The uniform
multiplicities agree. In particular two products with marks are
isomorphic with their marks exactly when their prime lists can be
matched with all projected marks preserved.
\end{proposition}
\begin{proof}
Connected nonbipartite graphs admit walks of each parity between any two vertices, and these can be extended by backtracks. In connected ordered graphs the same holds for the parity prescribed by the sides. Taking common lengths proves connectedness of products and, in the ordinary case, nonbipartiteness by closed odd walks. Projection shows that factors of a product in either setting are themselves in that setting. Existence follows by induction on the order, using the product of the two side sizes as order measure in the ordered case.

Collapse twins and keep their positive integer class sizes as weights. In a product every neighborhood is a product of nonempty neighborhoods. Thus the collapsed graph is a product of collapsed graphs and weights multiply, separately on each side when ordered. The gcds of the weights multiply as well. A common divisor of all weights gives a complete looped factor by division of the weights. In the ordered case a common divisor on one side gives a complete ordered factor with the opposite side of size one. If there is a single left class the relation is complete, since there are no isolates. This accounts for precisely the uniform primes, with multiplicities determined by the respective gcds. They have only one possible marking. Remove them, so that each weight function has gcd one.

On a collapsed graph use the following overlaps, where sizes of neighborhoods and intersections are sums of the weights of their vertices
\[
             \rho(x,y)=\frac{|N(x)\cap N(y)|^2}{|N(x)|\,|N(y)|}.
\]
In the ordered setting carry out the next step on each side separately. Distinct vertices have overlap strictly less than one. Join distinct $x,y$ in an auxiliary simple graph $S$ if $\rho(x,y)>0$ and
\[
                   \rho(x,y)>\rho(x,z)\rho(z,y)
                              \quad\text{for all }z\ne x,y .
\]
The graph of positive overlaps is connected by even walks. A positive pair removed in forming $S$ has a two-step replacement with both overlaps strictly larger. Descending induction on the finite set of positive values shows $S$ is connected. Since overlaps multiply, the auxiliary graph of a product is the Cartesian product of the auxiliary graphs. Indeed a pair differing in more than one coordinate fails the strict test by changing one coordinate first. If it differs in only one, the tests in that coordinate are necessary and sufficient. Varying another coordinate in an intermediate vertex introduces a factor strictly below one and cannot destroy a surviving edge.

We will also use this observation on a list of twin classes. Compute
$\rho$ using the full neighborhoods, and allow only classes on the
list as intermediates $z$. The same replacement proof gives
connectivity whenever positive overlaps connect the list. The same
product rule holds for a Cartesian product of lists, since the mixed
intermediate point is still on the list.

For a connected simple graph with two Cartesian presentations, fix a base vertex $o$. Let $A_i$ be the layer through $o$ varying just coordinate $i$ in the first system, and $B_j$ the analogous layer in the second. Let $p_i,q_j$ reset all other coordinates to their base values. Distances are sums of coordinate distances. Thus every shortest path between points in a layer stays in the layer and
\[
                  d(x,a)=d(x,p_i x)+d(p_i x,a)\quad(a\in A_i).
\]
The point $p_iq_jx$ lies on a shortest path from $q_jx$ to $o$, hence in $B_j$ and in $A_i$. Applying the distance formula twice shows it is the unique nearest point of $A_i\cap B_j$ to $x$. Interchanging the roles gives $p_iq_j=q_jp_i$. A nonempty set containing all shortest paths between its elements is closed under mixing their coordinates, as each mixture lies on a shortest path. Thus $A_i$ in the second presentation is exactly the product of its projections $q_j(A_i)=A_i\cap B_j$, and likewise for $B_j$. This gives common coordinates $(p_i q_j x)_{ij}$ on the product of the sets $A_i\cap B_j$, with the two original presentations grouping cells into rows and columns.

Apply the refinement to $S$ under the given identification. In the ordered case the left and right arrays have the same indices for the two prime factorizations. Regard the adjacency relation as a set of arrays of pairs of coordinates, with the first coordinate on the left and second on the right when ordered. The relation is a product over rows and over columns, hence over cells. Indeed given two allowed arrays, copy a row of the second into the first. Then copy a column of this mixed array into the original first array. This replaces just one cell by its value from the second while preserving membership. The projections are symmetric relations in the ordinary case.

Each weight function also splits over cells. The ratio for a change in one cell depends only on the row, and only on the column. As the other row and column entries vary independently, it depends just on the two values in that cell. Starting from the base array and changing one cell at a time gives a constant times a product of positive rational functions of individual cells. Clear denominators within each and normalize its gcd to one. The resulting product of integer functions has gcd one, since for each prime one may avoid that prime in every cell simultaneously. Therefore the overall constant is one. The original weights of each row and column are the corresponding products of the cell weights, by proportionality and gcd one.

Blowing up the cell relations with these weights gives direct factorizations of every original row prime and column prime. The cell graphs are connected, and nonbipartite in the ordinary case, by projection. A cell of size one on all relevant sides gives the identity, since its relation is nonempty and the weights have gcd one. Thus primality leaves exactly one nonidentity cell in each row and each column. These cells match the primes. The common coordinates describe the given identification of the twin classes, so the matching also respects the projected marks. The converse follows by taking the product of the marked isomorphisms.
\end{proof}

\subsection{Which factors descend from the cover?}
An ordered product can carry different operations exchanging its two
shores. To recover the ordinary graph one must keep track of the operation.
For a connected nonbipartite $Y$, cancel the uniform factors by dividing
all class sizes by their gcd. This gcd is the same on either shore of
$\widehat Y$.

\begin{lemma}\label{lem:exchange}
On the nonuniform prime coordinates of the resulting ordered cover,
exchange induces an involution. Its orbits give exactly the ordinary
prime factors of the normalized $Y$. A singleton orbit uses a
weight-preserving isomorphism reversing the shores and squaring to the
identity. A two-element orbit has factors $Q,Q^{\rm op}$ and determines
the ordinary factor up to isomorphism from $Q$ alone.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:factor} to the cover and its opposite.
The coordinate permutation is unique for this map on classes, since
a change in just one coordinate changes its matched coordinate and every
nonuniform prime has at least two classes on each shore. Squaring gives
the identity both on coordinates and on classes. For an exchanged pair
the maps in the two directions are inverse, so naming the second factor
by the first makes them the canonical interchange.

For left classes $x,y$ the ordinary adjacency is the incidence of $x$
with the exchange of $y$. This incidence factors over the orbits, as
does the weight of $x$. The relation in each orbit is symmetric by the
involution. Blowing up the weights gives ordinary factors, connected
and nonbipartite by projection. Their covers with exchange are exactly
the respective ordered subproducts. Any further ordinary splitting would
split the orbit into invariant subsets by Proposition~\ref{prop:factor}.
No uniform factor remains. This proves the assertion.
\end{proof}

If instead a bipartite component $Y$ with an orientation is an ordered
product $\widehat G\times B$, then its underlying ordinary graph is
$G\times B$ with the shores of $B$ forgotten. This follows by sending
$(x_L,b)$ and $(x_R,b)$ to $(x,b)$ on the corresponding shores.

\subsection{Cancelling a common multiplicity}\label{sec:gcd}
A uniform divisor can be tested using only complete bipartite graphs.
The following estimate is useful both for a fixed divisor and for a
varying divisor of bounded degree.

\begin{lemma}\label{lem:gcd}
Let $g$ be the gcd of twin sizes of $G$. Passing tests through order
$O_g(\log^2(2N))$ forces every twin size of $H$ to be divisible by $g$.
Dividing all sizes in both graphs by $g$ preserves the outcome of every
test. If the reduced pair is a product pair, so is the original pair.
\end{lemma}
\begin{proof}
The conclusion is immediate if $g=1$. The singleton forces $g\mid N$.
Suppose some twin size of $H$ fails the assertion and take a prime
$\ell$ with $a=v_\ell(g)>0$ witnessing this. Let $c(S)$ be the number of
common neighbors of a set $S$ in $H$, including $c(\varnothing)=N$.
By inclusion-exclusion, some $c(S)$ is not divisible by $\ell^a$,
since the counts of exact neighborhoods are the twin sizes. Choose $S$
of minimum size $k$. For every $T\subseteq S$ the count of vertices
whose neighborhood meets $S$ in exactly $T$ is congruent to
$(-1)^{k-|T|}c(S)$ modulo $\ell^a$. Hence $2^k\le N$.

Put $b=\min_{|S|=k}v_\ell(c(S))<a$, with infinite valuation at zero,
and $x_S=c(S)/\ell^b$. Set $t=1+\lfloor k\log_\ell N\rfloor$ and
$e=v_\ell(k!)$. Requiring distinct images on the $k$-shore gives,
with signed Stirling numbers of the first kind,
\[
 k!\ell^{bj}\sum_{|S|=k} x_S^j=\sum_{i=1}^{k}s(k,i)h_H(K_{i,j}).
\]
Since $J_g$ divides $G$, passing for these graphs makes the right side
divisible by $\ell^{a(j+1)}$. Thus for $j\ge t+e$ the power sum is zero
modulo $\ell^t$. For $r=\lceil(t+e)/(\ell-1)\rceil$ the polynomial
\[
 z^{(\ell-1)r}\sum_{i=0}^{t-1}\binom{-r}{i}(z^{\ell-1}-1)^i
\]
is $1$ on units modulo $\ell^t$ by the negative binomial identity and
$0$ on nonunits. Its powers range from at least $t+e$ to $O_g(t+e)$.
Summing gives a contradiction since the number of unit sets lies between
$1$ and $N^k<\ell^t$. This uses the stated order. Finally, division of
the weights cancels $g^{|F|}$ on both sides, and the factor $J_g$ can be
restored on the first coordinate of a product.
\end{proof}

\subsection{Reduction to a missing prime}\label{sec:missing}
For later use suppose uniform factors have been removed. First test
ordinary nonbipartite components with connected nonbipartite tests.
Once every such component contains $G$ as a factor, subtract their
counts on connected bipartite tests with an edge. What remains is the
ordered problem with divisor $\widehat G$ and both orientations of
every bipartite component with an edge. These two steps suffice by
Lemma~\ref{lem:exchange} and the observation following it. Once every component
with an edge has been factored, subtracting their orders from $N$ shows
that the isolates come in multiples of $m$ by the singleton test.

In either step, if a component misses a required multiplicity of a
prime $P$, cancel the minimum exponent in the list of components and
drop components still carrying $P$. On the connected tests of that
step positive on $P$ this gives the necessary condition
\begin{equation}\label{eq:prime}
                 h_P(F)\mid\sum_Z t_Z h_Z(F).
\end{equation}
The $Z$ are the remaining connected targets after division, each lacking
$P$, and $t_Z$ are positive integer multiplicities with
$\sum_Z t_Z |Z|\le 2N$. Cancellation is valid even if the original
divisor count vanishes, since in that case the dividend count vanishes
as well. The argument uses the order restriction only for the actual
connected simple graphs tested.
\subsection{Inverting counts}\label{sec:invert}
We use two elementary operations from the homomorphism method
of Lov\'asz~\cite[Section~5.4]{lovasz-book}. In a homomorphism count
one may require distinctness by inclusion-exclusion on pairs, merging
the two positions of each selected pair. Equivalently, one can group
maps by the partition into fibers and invert on partitions. To require
an induced copy, use inclusion-exclusion on absent edges, adding each
selected edge as a requirement. Repetitions of an edge have no effect.
In the ordered setting one merges only on the same shore and tests edges
only between shores. In the ordinary setting we use this inversion with
simple targets, so a quotient carrying a loop has zero count. These
operations do not increase the vertex bound, and preserve connectedness
on connected inputs. A quotient or supergraph of a nonbipartite test
is nonbipartite. For targets with loops, distinctness on the two shores
of the ordered cover is still available.

We will also use pinned counts, in the spirit of the labelled graph
algebra of Lov\'asz~\cite[Lemma~2.4]{lovasz}. Gluing graphs on a common
set of named vertices multiplies their counts when the named images
are fixed. A formal linear combination can therefore specify a condition
on the images. Numerical divisibility need not survive division of two
such linear combinations. We will apply the hypothesis to individual
tests before taking linear combinations of identities, or extract an
individual test from a nonzero combination.

\subsection{A counting lemma for partial partitions}\label{sec:partition}
Two reconstruction arguments will leave unknown only the grouping of
a set of vertices into neighborhoods. Many possible groupings would
be necessary to hide any discrepancy from partial information.

\begin{lemma}\label{lem:partition}
Let $\Omega$ be the partitions of $dt$ named elements into $t$
unordered blocks of size $d\ge2$. Let $w$ be a nonzero signed function
on $\Omega$. Suppose the total weight over all partitions containing
any given set of at most $t-r$ prescribed blocks vanishes, where
$2\le r\le t$. Then
\[
 |\supp w|\ \ge\ \prod_{a=r}^t\max\left(1,\frac{a}{d^2(r-1)}\right).
\]
For $r=1$ the vanishing would force $w=0$.
\end{lemma}
\begin{proof}
After conditioning on some blocks, let $a\ge r$ blocks remain. Fix
a partition of the remaining elements of nonzero weight. On its $a$
blocks form a graph joining two if a block of any remaining partition
in the support meets both. An independent $r$-set would allow us to
prescribe its complement, leaving just the chosen partition. Indeed,
the last $r$ blocks cannot mix and all have size $d$. This contradicts
vanishing at $t-r$ prescriptions.

A greedy independent set shows the maximum degree is at least
$a/(r-1)-1$. At a block of maximum degree, one of its $d$ elements
therefore belongs to at least
\[
       1+\frac{a/(r-1)-1}{d(d-1)}\ \ge\ \frac{a}{d^2(r-1)}
\]
possible blocks. A different block accounts for at most $d-1$
neighbors, and the original block is also possible. Branch on the block
containing this element. The branches are disjoint, and the same
hypothesis holds on every nonempty branch while $a-1\ge r$. Recursion
gives the product. For $r=1$, $t-1$ blocks already force the last one.
\end{proof}

\begin{corollary}\label{cor:partition}
Let $w$ be a signed function on $\Omega$ as in
Lemma~\ref{lem:partition}. Fix $c>0$, $A\ge1$ and $b\ge2$.
Suppose $t\ge cn$, $d\le b$
and $|\supp w|\le A^n$. If $w$ is nonzero, some prescription of
at most $t-\lceil\eta n\rceil$ blocks has nonzero total weight,
for a constant $\eta>0$ depending only on $c,A,b$ and all
sufficiently large $n$.
\end{corollary}
\begin{proof}
Take $0<\eta<c/4$ and $r=\lceil\eta n\rceil$. If every such
prescription had total weight zero, the factors with $a\ge t/2$
in Lemma~\ref{lem:partition} would give
\[
             |\supp w|\ge
             \left(\frac{c}{2b^2\eta}\right)^{cn/2}
\]
when the base is greater than one. Choose $\eta$ small enough
that this exceeds $A^n$. Thus an exponential bound on the number
of completions lets us leave a positive fraction unspecified.
\end{proof}

\subsection{Cutting a graph into balls}

We will need small pieces in two situations. To make a graph
bipartite we can delete a few vertices. To study a minimal
witness we need to keep every vertex and count the edges across
pieces. One partition does both jobs.

\begin{lemma}\label{lem:balls}
Let $n,L\ge1$ be integers. For a graph of order at most $n$ there is
a partition into connected induced subgraphs of radius less than
$L$ and a set $B$ meeting every edge between different pieces, with
\[
                  |B|\le n\big((2n)^{1/L}-1\big).
\]
In particular $|B|=O(n\log(2n)/L)$ when $\log(2n)=o(L)$.
\end{lemma}
\begin{proof}
Put $\xi=(2n)^{1/L}-1$. Start at any remaining vertex and grow a
ball in the remaining graph. Some radius $j<L$ has next layer
of size at most $\xi$ times the size of the ball. Otherwise the
ball of radius $L$ would have more than $(1+\xi)^L=2n$ vertices.
Take the ball of radius $j$ as one piece and put the next layer
in $B$. Remove just the piece and repeat. Every edge between
pieces meets the layer recorded for the earlier piece. Although
a vertex can belong to several recorded layers, we charge their
sizes to disjoint balls, giving the stated bound. The last estimate
uses $\exp(u)-1=O(u)$ as $u\to0$.
\end{proof}

%% file: height.tex
\section{Division of exponential sums on a finite interval}\label{sec:height}

Adding $k$ new vertices with the same prescribed neighbors gives, after
conditioning on the old images, a sum of powers of common-neighborhood
sizes. For bounded degrees there is a fixed finite set of bases. The
coefficients can still be exponentially large in the order of the old
graph. We need an interval of samples whose length is sublinear in the
bit length of those coefficients. Throughout this section $K$ denotes
a sample count.

\begin{theorem}\label{thm:height}
For every integer $D\ge2$ there is a constant $c_D>0$ with the following property. Let $[i][j]=[ij]$, $[i](k)=i^k$. For nonzero sums
\[
A=\sum_{i=1}^D a_i[i],\qquad C=\sum_{i=1}^D c_i[i]
\]
with nonnegative integer coefficients of total mass at most $B\ge2$ each, put
\[
g=\gcd\{i:a_i>0\},\qquad R=C(0)/A(0),\qquad
                  \alpha=\frac D{D+1}.
\]
The polynomial ring on the ordinary primes through $D$ represents these formal sums, with $[1]=1$.

Suppose $K$ is a positive integer and $A(k)\mid C(k)$ for $0\le k<K$.

\begin{enumerate}
\item If $K\ge c_D(\log B)^\alpha$ then $A/[g]$ divides $C$ in the rational polynomial ring.
\item If $K\ge c_D(\log B)^\alpha+\log_2(2R)$ then $A$ divides $C$ in the same ring. The sample at zero already gives $R\ge1$.

\end{enumerate}
\end{theorem}

All formal quotients use integer bases and rational coefficients, possibly signed. In particular with $g=1$ the first assertion gives the full conclusion. A sublinear dependence on $\log B$ alone is impossible for a general common monomial. Take $A(k)=2^k$, $C(k)=2^K$. The second assertion separates this obstruction from the rest. We have made the coefficient of $\log_2(2R)$ explicit because
a later comparison will have room for just one extra vertex per bit
of the initial ratio.

The following four subsections prove Theorem~\ref{thm:height}.

\subsection{A missing factor and an interval with a large denominator}

Let $h=\pi(D)$, let $p_1,\ldots,p_h$ be the primes through $D$ and put $\xi_i=(1,p_1^i,\ldots,p_h^i)$. A monomial in the last $h$ variables associated with $[j]$ evaluates to $j^i$. Set $M=K+\log B$.

Suppose the first formal division fails. A nonmonomial primitive irreducible polynomial $P$ then occurs in $A$ with higher multiplicity than in $C$. Indeed $[g]$ removes all common coordinate powers within $A$. Cancel the copies of $P$ common to the two sums. By Gauss' lemma the remaining numerator $Q$ is integral and coprime to $P$ over the rationals. Since $A(k)>0$ at every sample we have
\begin{equation}
P(\xi_i)\mid Q(\xi_i)
                              \qquad(0\le i<K),                    \label{eq:ht1}
\end{equation}
where we have homogenized $P,Q$ separately in a first variable evaluated at one. Homogenization preserves coprimality since neither polynomial has that variable as a factor.

The original monomials of $P$ and $Q$ have integer bases at most $D$. Indeed the largest base in a nonzero product is the product of the largest bases, with nonzero coefficient. Thus the degrees and numbers of terms are bounded in terms of $D$, and every factor has log coefficient height $O_D(\log B)$. For the latter, on the compact set of pairs of polynomials of the bounded degrees with coefficient sup norms one, the sup norm of the product has a strictly positive minimum. Rescale and use that any nonzero integral cofactor has norm at least one.

Choose $j_0$ in the first half of the sample interval such that the logarithms of the absolute values of all terms of $P(\xi_{j_0})$ differ pairwise by at least $\eta_D K$, with $\eta_D>0$ depending only on $D$. Each pairwise log difference is affine with absolute slope at least $\log(D/(D-1))$. For sufficiently small $\eta_D$ the forbidden intervals from the at most $\binom D2$ pairs leave an integer if $K$ is sufficiently large. Shift the variables by $X_i\mapsto p_i^{j_0}X_i$ for $1\le i\le h$, and divide the shifted $P$ by its integer content. Continue to write $P,Q$ for the shifted rows with this normalization on $P$ alone. The substitution preserves coprimality. The coefficients now have log height $O_D(M)$, and
\[
N_i=|P(\xi_i)|\ \mid Q(\xi_i)\qquad(0\le i<K-j_0).
\]

Take
\[
d=\lceil M^{1/(D+1)}\rceil,\qquad s_d=\binom{d+h}h,\qquad T=4s_d.
\]
It suffices to show $K=O_D(M^\alpha)$. Assume to the contrary that $K$ exceeds a sufficiently large $D$-dependent multiple of $M^\alpha$. As $h+1\le D$, both $dT$ and $d^D$ are $O_D(M^\alpha)$. All $i<T$ are available, and the term separations in logarithm remain at least $\eta_D K/2$. There are at least two terms. Each term has absolute value at least one, so even with cancellation of signs the largest gives
\begin{equation}
\log N_i\ge c'_D K\qquad(0\le i<T)           \label{eq:ht2}
\end{equation}
for some positive $c'_D$.

\subsection{A small polynomial in the joint equations}

We construct a nonzero homogeneous integer polynomial $F$ of degree $d$ and a positive integer $E$ with
\begin{equation}
\log\|F\|_\infty=O_D(M/d),\qquad
 \log E=O_D(M),\qquad
                   N_i\mid E F(\xi_i)\qquad(0\le i<T).              \label{eq:ht3}
\end{equation}
The main point is to pay the content of each elimination polynomial only once, even though its leading coefficient is used repeatedly in polynomial division.

\subsubsection{Finitely many changes of variables}

A primitive homogeneous polynomial $U$ in $r+1$ variables of degree at most $b$ has the following property. For every prime $\ell$ some direction $v=(1,t_1,\ldots,t_r)$, $0\le t_j\le b$ integral, has $U(v)\ne0$ and
\[
v_\ell(U(v))\le v_\ell(L_{b,r})
\]
for a fixed positive integer $L_{b,r}$. Indeed interpolation on that grid recovers all coefficients of $U(1,\mathbf t)$, hence all of $U$, with fixed common denominator $L_{b,r}$. At least one coefficient is a unit at $\ell$. This argument includes $r=0$.

For each such direction $v$ with $P(v)\ne0$ make the integral shear
\[
X=vY_0+(0,Y_1,\ldots,Y_h).
\]
It is invertible over the integers and the leading coefficient of $P$ in $Y_0$ is $a_v=P(v)$, at power $p=\deg P$. Eliminate $Y_0$ from $P,Q$ by their resultant, writing
\[
R_v^*=r_v R_v,\quad r_v>0,
\]
where $R_v$ is primitive. The resultant is nonzero by coprimality. It is an integer polynomial combination of $P,Q$ by the adjugate of the Sylvester matrix. If $Q$ has degree zero in $Y_0$ use $R_v^*=Q^p$. It is homogeneous in $Y_1,\dots,Y_h$ of degree bounded only in terms of $D$. For example, scaling those variables by $t$ scales the $p$ roots of $P$ in $Y_0$ by $t$ with multiplicities, and each substitution into homogeneous $Q$ scales by $t^{\deg Q}$. The determinant also gives log height $O_D(M)$ including $\log r_v$. In particular $N_i$ divides $r_v R_v$ at the transformed integer argument.

Now for each $v$ make all analogous shears in $Y_1,\ldots,Y_h$ with directions $w$ satisfying $b_{v,w}=R_v(w)\ne0$, again from a grid large enough for the bounded degree. The leading term of $R_v$ in the new first variable of this block is $b_{v,w}Y_1^{q_v}$, $q_v=\deg R_v$, renaming the new variables. The leading term of $P$ in $Y_0$ is unaffected. All directions and the number of such choices have bounds depending only on $D$. A constant primitive $R_v$ is $\pm1$ and the reduction by it below has zero remainder.

\subsubsection{Simultaneous remainders}

In each choice of coordinates take a general homogeneous $F$ of degree $d$ and reduce first by $P$ in $Y_0$ and then by $R_v$ in $Y_1$, over the rationals. The second reduction introduces no $Y_0$. Require each final remainder to vanish. These are homogeneous linear equations on the original $s_d$ coefficients of $F$. When $h\ge2$ they number $O_D(d^{h-2})$ in total, since the exponents of $Y_0,Y_1$ in a remaining monomial are bounded by $p-1,q_v-1$ and the remaining $h-1$ exponents have a prescribed sum. If $h=1$ the remainder space is zero when $d$ is sufficiently large, as both exponents are then bounded.

Clearing the equations uses at most the factor $a_v^d b_{v,w}^d$ in each chart. At one stage eliminate the entire coefficient of the current highest power by one leading-coefficient multiplication and a polynomial subtraction. The first stage has at most $d$ steps, as does the second for $q_v\ge1$. With a constant primitive $R_v$ no denominator is needed. The cleared equations have integer entries of log magnitude $O_D(dM)$, since each step grows the coefficient sum norm by at most $\exp(O_D(M))$ and the original changes of variables on a monomial of degree $d$ cost only $\exp(O_D(d))$.

By pigeonholing integer vectors with entries from zero to $\lceil\exp(c M/d)\rceil$ we find a nonzero solution with log coefficient height $O_D(M/d)$. Indeed the logarithm of the number of choices is at least $cs_d M/d$, whereas the logarithm of the number of possible vectors of equation values is $O_D(d^{h-2}(dM+\log s_d+cM/d))$ for $h\ge2$. Choose $c$ sufficiently large and then take $d$ large. Subtract coincident choices. When $h=1$ take any monomial for large $d$.

For each chart, vanishing of the remainder implies
\[
(a_v b_{v,w})^d F=P U+R_v V
\]
with integral polynomial coefficients in the transformed coordinates. Evaluation shows that $N_i$ divides $r_v(a_v b_{v,w})^d F(\xi_i)$. For each prime $\ell$ take a direction $v$ and then $w$ with both leading valuations bounded by the interpolation constants. It follows prime by prime that \eqref{eq:ht3} holds with
\[
E=L^d\prod_v r_v ,
\]
where $L$ is the product of fixed interpolation denominators for both stages. This has $\log E=O_D(M)$ as claimed.

\subsection{Bounding the loss to the common factor}

Write the shifted primitive $P$ as a row on $s$ distinct bases $\lambda_1,\ldots,\lambda_s$, with $2\le s\le D$. In each consecutive block of $d$ indices among $0,\ldots,T-1$ (possibly a shorter last block), starting at $b$, divide the row after shifting to $b$ by its integer content $g_b$. Primitivity before the block shift gives $g_b\mid(\prod_j\lambda_j)^b$, hence $\log g_b=O_D(T)$. The gcd of any $s$ of the normalized values $N_i/g_b$ in this block divides the absolute determinant of the corresponding rows
\[
(\lambda_1^{i-b},\ldots,\lambda_s^{i-b}).
\]
This follows by the adjugate identity. The determinant is nonzero and has log magnitude $O_D(d)$. Indeed a nonzero combination of $s$ exponentials of distinct real frequencies has at most $s-1$ distinct real zeros, by dividing out one exponential, differentiating, and applying Rolle's theorem inductively.

Charge separately the occurrence of each prime power shared with $E$. In a block the first $s-1$ occurrences cost at most $(s-1)\log E$ after summing over prime powers. The rest are paid by the log gcds over $s$-tuples since $\binom{j}{s}\ge j-s+1$ for $j\ge s$. There are $O(d^s)$ tuples in each block. Adding back the possible block content and taking the mean gives
\[
\frac1T\sum_{i<T}\log\gcd(N_i,E)
                       =O_D(M/d+d^s+T)=O_D(M^\alpha).
\]
By \eqref{eq:ht2}, at least half the indices have $\log(N_i/\gcd(N_i,E))\ge c'_D K/2$. Yet every nonzero $F(\xi_i)$ has log magnitude $O_D(M/d+dT)=O_D(M^\alpha)$. For $K$ larger than a sufficiently large multiple of $M^\alpha$, \eqref{eq:ht3} forces zero at all those indices.

The $s_d$ homogeneous monomials evaluate on the sequence $\xi_i$ at distinct positive exponential bases by unique factorization, since their exponents at the ordinary primes also determine that of the homogenizing variable. The nonzero $F$ therefore vanishes at most $s_d-1$ times. Since $T=4s_d$ we have a contradiction. This proves $K=O_D((K+\log B)^\alpha)$ in the missing-factor case, hence $K=O_D((\log B)^\alpha)$.

\subsection{Recovering the common monomial}

Once the first conclusion holds, write $C=(A/[g])\sum_{i\le D}u_i[i]$. The upper bound on the bases again follows by taking the largest in the product. For $0\le j<K$,
\[
\sum_i u_i i^j=g^j\frac{C(j)}{A(j)}\in g^j\mathbb Z.
\]
Since $C(j)/A(j)\le D^j R$, inversion of the first $D$ samples gives one positive integer $L_D$ depending only on $D$ such that $U_i=L_D u_i$ are integers of absolute value $O_D(R)$. Let $S$ denote the forward shift. Apply $\prod_{t\le D,\ t\ne i}(S-t)$ to the last $D$ samples after multiplying by $L_D$. With $j=K-D$ we obtain
\[
g^j\mid U_i i^j\prod_{t\le D,\ t\ne i}(i-t).
\]
If $g\nmid i$ and $U_i\ne0$, a deficient prime valuation forces $2^j\le O_D(R)$, hence $j\le\log_2(2R)+O_D(1)$. The fixed additive cost is absorbed by increasing $c_D$ since $B\ge2$. Thus the second length bound forces every surviving $i$ to be divisible by $g$. This proves full formal division.

\paragraph{A useful special case.} If the largest numerator base is less than twice the largest denominator base, a nonzero formal integer-base quotient has just base one, and equals $R$. When $g=1$ this follows already with the shorter interval in the first assertion.

%% file: capacity.tex
\section{How many distinct neighbors can a quotient support?}
\label{sec:capacity}

If $H=G\times Q$, the quotient
\[
                       q(U)=\frac{h_H(U)}{h_G(U)}
\]
counts maps to $Q$ whenever $h_G(U)>0$. Adding leaves at a vertex
$v$ then measures the degree of its image in $Q$. If that degree
is $b$, at most $b$ neighbors of $v$ can have distinct images.
We prove a version of this rule from a finite interval of divisibilities.
It will serve both for bounding degrees in a signed sum of products
and for counting neighbors of a prescribed color.

Fix $D\ge2$ and put $\alpha=D/(D+1)$. Throughout this section $G,H$
have order at most $N$, maximum degree at most $D$ and an edge each.
The graph $G$ is connected and nonbipartite. Assume
$h_G(F)\mid h_H(F)$ for connected simple $F$ with an edge through
order $N$. Put $d=\Delta_G$. We allow disconnected simple graphs
$U$ in the quotient when the denominator is positive.

\subsection{The local rule}

Mark a vertex $v$ on side 0 and distinct neighbors $x_1,\ldots,x_r$
on side 1. Only marked vertices have sides. The rest of $U$ can
contain odd cycles and each $x_i$ can have arbitrarily many other
neighbors. To \emph{collapse} these marks to an oriented edge
$(p_0,p_1)$ means to map $U$ to $G$ sending all marks on side $j$
to $p_j$. We use either of the following settings.
\begin{enumerate}
\item \emph{All edges.} The marks can collapse to every oriented
edge of $G$, including loops, and the twin class sizes in $G$ have
gcd one. Put $\lambda_0=\lambda_1=1$.
\item \emph{One edge.} The graph $G$ is simple and regular. Fix one
edge $(p_0,p_1)$ to which the marks can collapse. Let $\lambda_j$
be the size of the twin class of $p_j$.
\end{enumerate}
We require the $x_i$ to be independent, so that they can be identified
without creating loops. The collapses survive any such identifications.
We can also add fresh marks on either side with edges to opposite
marks, or move an edge from one $x_i$ to another. The same maps
still work, since the $x_i$ have a common image.

For $m_j$ marks on side $j$ write
\[
       \widetilde q(U)=\lambda_0^{m_0}\lambda_1^{m_1}q(U),
       \qquad B_j=\left\lfloor\frac{\lambda_j\Delta_H}{d}\right\rfloor .
\]
Each surviving mark contributes its factor once, even after a merger.
In both settings $\lambda_j\le d$, so $B_j\le D$. In the second
setting the weights allow us to count the choices of representatives
of a color. Factors at unmarked positions will be constant throughout
the calculation.

For a partition $\pi$ of the named neighbors, form $U/\pi$ by
identifying the blocks and removing duplicate edges. Let $\mu(\pi)$
be the sum of $(-1)^{|E|}$ over edge sets on the list with component
partition $\pi$. These coefficients factor over blocks and implement
inclusion-exclusion for distinct images as in Section~\ref{sec:invert}.
Write $U_k$ for $U$ with $k$ new leaves at $v$, marked on side 1.

\begin{proposition}[Distinct neighbors]\label{prop:capacity}
There is a constant $c_D$ such that for sufficiently large $N$,
$|U|\le N-c_DN^\alpha$ and $1\le r\le D+1$ imply
\begin{equation}\label{cap:conclusion}
      \sum_{\pi}\mu(\pi)\,\widetilde q(U_k/\pi)
                    =\sum_{b=r}^{B_1} a_b b^k\qquad(k\ge0)
\end{equation}
for rational $a_b$. In particular the sum on the left vanishes
already at $k=0$ if $r>B_1$.
\end{proposition}

For two neighbors the left side subtracts the value with the
neighbors identified from the value with them separate. The two
coefficients of $1^k$ must agree, even when the neighbors have
different sets of other incident edges in $U$. Our proof will have to distinguish
two reasons why they might look alike. Their images might coincide,
or their images might be different vertices with the same neighborhood.

Here is the plan. First we bound the bases obtained by adding a
single group of vertices. Next we show which conditions on several
measurements survive division, despite possible negative coefficients.
We use this to distinguish different neighborhoods by a few fresh
vertices. Inside one class of equal neighborhoods we count repeated
choices by a recurrence. Only at the last step do we impose
distinctness.

\subsection{One group of common neighbors}\label{cap:lines}

In any graph with the indicated collapses, take a nonempty set $S$
of marks on one side. A \emph{group} adds $k$ fresh marks on the
opposite side $j$, each adjacent exactly to $S$. For every old map
the number of extensions is $i^k$, where $i$ is the size of the
common neighborhood of the images of $S$. We use $0^0=1$.
The leaves in~\eqref{cap:conclusion} are the case $S=\{v\}$.

\begin{lemma}\label{lem:capline}
For sufficiently large $N$ and an initial graph of order at most
$N-c_D N^\alpha$ with $c_D$ large enough, the weighted quotient after adding
a group is $\sum_{i=0}^{B_j} a_i i^k$ for all $k\ge0$, with rational
coefficients. The zero base can be omitted if every old map to $G$
and every old map to $H$ has positive base.
\end{lemma}
\begin{proof}
The first conclusion of Theorem~\ref{thm:height} leaves a possible
common monomial. We introduce a temporary list that makes this
monomial divide $[\lambda_j]$, then remove the list by interpolation.

Add one common neighbor $y$ of $S$ and $t$ further vertices
$z_1,\ldots,z_t$ adjacent only to $y$. For each map to a target
measure the size $i$ of the common neighborhood of the images of
$S\cup\{z_1,\ldots,z_t\}$. This size is positive, since the image
of $y$ belongs to the intersection. Let $A_t$ and $C_t$ be the sums
of $[i]$ over all these maps to $G$ and $H$, respectively.
Evaluation at $k$ counts maps after adding $k$ common neighbors
of this enlarged set. These are ordinary counts, so the images of
the $z_l$ are free among the neighbors of the image of $y$.

The largest index in $A_t$ is $d$. Indeed we can collapse $S$ to
a vertex of degree $d$ and send all the $z_l$ there too. In the
one-edge setting this uses regularity. For $t\ge D$, every allowed
endpoint $x$ on side $j$ gives a further index
\[
              b_x=|\{z\in V(G):N_G(z)\supseteq N_G(x)\}|.
\]
Use the corresponding collapse, send $y$ to $x$ and display all of
$N_G(x)$ on the list. In the all-edges setting every vertex occurs
as $x$. The $b_x$ are sums of twin sizes over upper sets in the
inclusion order on distinct neighborhoods. Subtracting in decreasing
order recovers every twin size. In the one-edge setting, regularity
forces equality of neighborhoods in this display, so $b_{p_j}=\lambda_j$.
In either case the gcd of the indices of $A_t$ divides $\lambda_j$.

Consequently, for any fixed bounded interval of $t$ starting at $D$,
\begin{equation}\label{cap:division}
                          A_t\mid[\lambda_j] C_t .
\end{equation}
Indeed, apply the first part of Theorem~\ref{thm:height} to the
ordinary sums on the component through $y$. It contains $S$ and
has an edge even at $k=0$. The other components contribute constant
factors, positive for $G$, so can be restored after division. A zero
numerator is harmless. By following a spanning tree the two coefficient
sums on this component are at most $ND^N$. Hence $O_D(N^\alpha)$
samples suffice, with the constant adjusted for our interval of $t$.

We explain why~\eqref{cap:division} persists at $t=0$. Each coefficient
of either sum is a linear combination of $i^t$, $1\le i\le D$, valid
also at zero. Fix the old map and the image of $y$. Let $P$ be the
original common neighborhood of the images of $S$. For $L\subseteq P$
the number of lists leaving every member of $L$ in the intersection is
\[
                    \left|N(y)\cap\bigcap_{u\in L}N(u)\right|^t ,
\]
where $y$ denotes its image. The base is positive since the intersection
contains the image of any member of $S$. Inclusion-exclusion over $P$
recovers the number of lists leaving each exact intersection.

Use coefficient vectors on indices $1,\ldots,D^2$. The columns
\[
            [1]A_t,\ \ldots,\ [B_j]A_t
\]
are independent since multiplication by $A_t$ is injective.
Their span contains $[\lambda_j]C_t$ exactly when the division holds.
Indeed largest indices multiply, so every quotient has largest index
at most $B_j$ if nonzero. Thus we need just the vanishing of the
minors of order $B_j+1$ after adjoining the last column. This includes
$B_j=0$, when we test that column for zero. Each minor is a linear
combination of $i^t$ on positive bases at most $D^{D+1}$. Vanishing
at $D^{D+1}$ consecutive lengths starting at $D$ gives vanishing at
zero by Vandermonde inversion. This fixes the interval used above.

At $t=0$ each old map with positive base $i$ allows $i$ choices
for $y$. Maps of base zero have disappeared.
Apply the ring automorphism $[i]\mapsto [i]/i$ to undo this
multiplicity. Its scalar on $[\lambda_j]$ is immaterial. We have
formal division for the positive parts of the original sums, with
numerator bases scaled by $\lambda_j$. This scaling accounts for
the factor $\lambda_j^k$ of the new marks. The old weights are
constant. Evaluation proves the formula for positive lengths, and
a term on base zero restores the initial value if needed.
\end{proof}

\subsection{Several measurements}\label{cap:joint}

Take a bounded list of groups on the same core, the graph present
before adding the groups. Their fresh vertices are all separate and
each list of required neighbors lies in the core. There is a unique
joint signed array $\mathcal Q$ of coefficients for $\widetilde q$,
on the product of the ranges of Lemma~\ref{lem:capline}. Indeed,
interpolate successively in the lengths using $0,\ldots,D$ since
$B_j\le D$. In each coordinate the one-variable identity extends
these evaluations to any required bounded box. Increase the reserve
constant once for these bounded additions. This uses only bounded
lengths for the joint calculation. The conclusion for the original
leaf count in~\eqref{cap:conclusion} holds for every $k$, since
Lemma~\ref{lem:capline} gives the full sequence for each partition.

Let $\mathcal A$ be the array of actual bases in $G$. In the corresponding
array $\mathcal C$ for $H$ scale the bases of each group by the weight
$\lambda_j$ of a new mark and the counts by the weights on the core.
Then
\begin{equation}\label{cap:arrays}
                             \mathcal C=\mathcal A\,\mathcal Q
\end{equation}
with coordinatewise multiplication of the base vectors and addition
of coefficients at equal outputs. The evaluations agree by definition
of $\widetilde q$, and every product index is at most $D^2$ in
each coordinate. Interpolation through $D^2$ suffices, including zero.
The two arrays of actual counts are nonnegative, whereas $\mathcal Q$
is signed.

We will retain specified bases by taking coefficients. Forgetting a
group sums over its bases by setting its length to zero. Appending
one further position of that group multiplies a retained coefficient
by its base. Duplicate groups with the same list and fresh side
have equal bases on the support, since only their total length matters.
All these statements follow by interpolation. They also hold under
linear combinations made after taking the quotients.

There is an analogous rule for optional edges between opposite
marks of the core. For each subset of them form the arrays with these edges
required. Invert on subsets to obtain arrays specifying an exact
binary vector of incidences. In~\eqref{cap:arrays} multiply these
vectors by bitwise conjunction. Indeed summing the product over
vectors containing given ones gives the product of the two sums,
which proves the rule by inversion.

\begin{lemma}[Passing conditions to the quotient]\label{lem:caprule}
Consider measurements whose fresh marks are all on one side,
together with any optional incidences between opposite core marks. Suppose a condition on these
numbers and bits
\begin{enumerate}
\item holds for actual maps to $G$ and $H$,
\item is invariant under multiplying all the numbers by a common
positive rational, and
\item is preserved by multiplying two data vectors coordinatewise,
taking conjunction on the bits.
\end{enumerate}
Then it holds on every supported entry of $\mathcal Q$, even when
other measurements and incidences are retained.
\end{lemma}
\begin{proof}
First fix other group lengths and require any subset of the other
edges. If some supported quotient entry $(I,E)$ fails the condition,
choose one maximal under increasing the numbers $I$ and adding ones
to the bits $E$. The denominator has a map with all the indicated
bases $d$ and all bits one. Use the collapse sending the old lists
to a vertex of degree $d$ and extend it to all fresh marks.
Thus the chosen entry contributes to $(dI,E)$, which also fails.

Every contributing quotient entry is at least $(I,E)$ in this order
since each denominator base is at most $d$. This remains true at
zero coordinates. A strictly larger entry satisfies the condition,
so all its outputs satisfy it too. The remaining contributions
are positive multiples of the same nonzero coefficient. They cannot
cancel, yet $(dI,E)$ is absent from $\mathcal C$ by the first two hypotheses.
This proves the assertion. Interpolation in the fixed lengths and
inversion on remaining edges preserve each of the zeros just proved.
\end{proof}

\subsection{Recognizing twins}

Fix two marked neighbors $x,u$ of $v$ and measure their degrees
$d_x,d_u$ and the size $c_{xu}$ of their common neighborhood,
all with fresh marks on side 0. We use the same symbols for these
bases in all three arrays. All are positive since $v$ is common.
For the quotient this follows from Lemma~\ref{lem:capline}.

\begin{lemma}\label{cap:twinface}
Every supported entry of $\mathcal Q$ satisfies $c_{xu}\le d_x,d_u$.
Call $d_x=d_u=c_{xu}$ the twin condition on $x,u$. For any list of
such pairs among the marked neighbors, imposing the twin conditions
and summing out the comparison bases gives
\[
  \lambda_0^{m_0}\lambda_1^{m_1}
  \frac{\#\{\text{maps to }H\text{ satisfying the twin conditions}\}}
       {\#\{\text{maps to }G\text{ satisfying the twin conditions}\}} .
\]
On actual maps the conditions mean equality of neighborhoods, allowing
equal images. Apply the formula before taking differences for optional
edges, with other groups at fixed lengths included in $U$.
\end{lemma}
\begin{proof}
The inequalities pass to the quotient by Lemma~\ref{lem:caprule}.
For positive numbers satisfying these inequalities, a product
attains equality exactly when both factors do. Thus restricting
\eqref{cap:arrays} to all the indicated equalities gives the product
of the restricted arrays. The denominator attains them simultaneously
by the collapse. Summing the coefficients, which evaluates the
comparison groups at length zero, proves the formula. Other groups
can now be retained at coefficient level by interpolation in their
fixed lengths. One may duplicate the comparison groups for this purpose.
\end{proof}

Two consequences will be useful. First, on each supported entry
of a fully compared list the twin condition is an equivalence
relation. Also, two twins have the same incidence to a further
opposite mark when both bits are recorded. To see both statements,
apply Lemma~\ref{lem:caprule} again. Include positivity of the
three comparison bases and the two inequalities in the condition.
On a product the twin relation is the intersection of the relations
on the two factors, by the equality criterion in the proof above.
Intersections preserve transitivity, and conjunction preserves
agreement of the two bits. Both properties hold for actual maps
and are unchanged by common scaling. This proves them entry by
entry, so cancellation between different entries causes no problem.

Second, we may redistribute edges among positions required to be
twins, keeping each one adjacent to $v$. Both restricted counts
in Lemma~\ref{cap:twinface} remain unchanged, even if an edge is
duplicated and the repetition removed. For example, requiring an
edge to one twin gives the same restricted value as requiring both.
This reasoning applies also to the edges of attached groups with
fixed lengths, followed by interpolation.

\subsection{Distinguishing neighbors by adjacency words}
\label{cap:words}

We could try to remember how each $x_i$ meets all other old vertices.
That list could be as long as the test. Instead we will introduce
one fresh witness when two neighborhoods differ. We can put each
witness on side 0 even if the old vertices have no common side.

Let $z_1,\ldots,z_p$ be such witnesses, with some edges to the $x_i$
possibly required. Record the exact incidence matrix $E$ between
the two lists, one row per $x_i$. For every $S\subseteq\{1,\ldots,p\}$
measure with fresh marks on side 1 the common neighborhood of
$\{v\}\cup\{z_j:j\in S\}$, with base $I_S$. In particular
$I_\varnothing$ measures the degree at $v$.

For example, with two witnesses the word $10$ describes a neighbor
that sees $z_1$ but misses $z_2$. Its multiplicity should be
$I_{\{1\}}-I_{\{1,2\}}$. The word $00$ should have multiplicity
$I_\varnothing-I_{\{1\}}-I_{\{2\}}+I_{\{1,2\}}$.

Separate bounds on these numbers would miss a compatibility condition.
For example two subsets of a two-element set cannot both have size
two and have intersection size one. The number of elements belonging
to neither would be $2-2-2+1=-1$. We need all the corresponding
cell sizes to be nonnegative even for entries of a signed quotient.

\begin{lemma}\label{cap:word}
On any supported quotient entry there are unique nonnegative integers
$n_w$, one for each binary word $w$ of length $p$, such that
\begin{equation}\label{cap:wordcounts}
        I_S=\sum_{w:\ w_j=1\ (j\in S)} n_w
                    \qquad(S\subseteq\{1,\ldots,p\}).
\end{equation}
Each row of $E$ has positive mass $n_w$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:caprule} to the existence of nonnegative
\emph{rational} masses as in~\eqref{cap:wordcounts}, positive on
every named row. Actual maps have such masses, by listing all
neighbors at $v$ according to their adjacency words. The condition
is unchanged by common positive rational scaling. For a product,
pair words with product masses and read their conjunction, adding
masses for equal outputs. The sum for each $S$ then multiplies,
and each named row still occurs by pairing the two corresponding
rows. This proves existence. Subset inversion gives uniqueness and
makes the masses integers since the $I_S$ are integers.
\end{proof}

For later use, adding $k$ further neighbors of $v$ on side 1
required to have word $w$, with no other constraints, multiplies
a retained coefficient by $n_w^k$. For one neighbor, expand the zero
bits by inclusion-exclusion. Each term increments a group length,
and the sum of the resulting base multipliers is exactly $n_w$
by~\eqref{cap:wordcounts}. Repeat independently at the $k$ positions.

\subsection{How many twins can occupy a word?}
\label{cap:powers}

Identifying two positions is stronger than requiring twin images.
We need the dependence on the number of positions left separate
within a twin class. The following inductive argument makes that
dependence precise even when the quotient array has negative entries.

\begin{lemma}\label{cap:repeat}
Retain the measurements and incidences of Lemma~\ref{cap:word} and
a named neighbor $x$ with word of mass $n\ge1$. We may also retain any fixed
linear restrictions on the other measured bases and incidences
of the old positions. Write $T_k$ for the coefficient
after adding $k$ new neighbors of $v$ on side 1 required to be
twins of $x$ in the sense of Lemma~\ref{cap:twinface}. They have no
other requirements. For $0\le k\le D$ there exist coefficients
$\gamma_i$ independent of $k$ such that
\[
                            T_k=\sum_{i=1}^n\gamma_i i^k .
\]
\end{lemma}
\begin{proof}
Suppose $k$ new twins of $x$ are already required. Add one more
neighbor with just the word of $x$. This multiplies $T_k$ by $n$.
The new neighbor is either a twin, in which case the word condition
is automatic by redistribution, or it fails the twin condition. Thus
\begin{equation}\label{cap:step}
                           T_{k+1}=nT_k-U_k ,
\end{equation}
where $U_k$ uses $k$ new twins and one more neighbor $u$ with
the specified word but failing the twin condition. This splitting
is a sum over the comparison bases of $x,u$.

If the word were enough to recognize a twin then $U_k$ would
vanish. When it does not, we make the word more informative.
In $U_k$ retain the three bases comparing $x,u$. Choose an endpoint
$y$ with $d_y-c_{xu}>0$ and let $y'$ be the other. Add a witness
on side 0 adjacent to $y$ and forbid its adjacency to $y'$.
The difference of the two evaluations, with the edge to $y'$ free
or required, multiplies the coefficient by $d_y-c_{xu}$, by incrementing
the two corresponding lengths in turn. Divide by this number.
Retain incidences and all measurements for the enlarged witness list.

On every nonzero term the old word now splits, with $x,u$ in different
words of positive integer masses. The masses for the two extensions
of a word sum to its old mass by~\eqref{cap:wordcounts}. Thus the
mass at $x$ is at most $n-1$. The splittings are independent of $k$.
Indeed we sum over all possible triples, choosing the endpoint by
a fixed rule, and all extended data on the old positions and $u$,
including zero coefficients. None of the $k$ twins is used in those
conditions. Hence $U_k$ is a fixed linear combination of sequences of
the same form at smaller mass, with $u$ now among the old positions.

For $n=1$ the split is impossible and $U_k=0$. Otherwise induction
expresses $U_k$ as a linear combination of $i^k$ for $1\le i<n$.
For a term $\delta_i i^k$ of $U_k$, a particular solution of
\eqref{cap:step} is $\delta_i i^k/(n-i)$. After subtracting these
solutions the remainder is a multiple of $n^k$. This proves the
claim through $k=D$.
\end{proof}

\subsection{From twins to distinct images}\label{cap:distinct}

\begin{proof}[Proof of Proposition~\ref{prop:capacity}]
Expand each summand of~\eqref{cap:conclusion} in the degree base
at $v$ by Lemma~\ref{lem:capline}. Fix a base $b_0<r$. We show
its coefficient vanishes, keeping this base throughout.

There are two partitions to track. The partition $\pi$ specifies
which positions have actually been identified in the test. The
second partition records which of the remaining images have equal
neighborhoods. For example, two positions that remain separate
can still belong to the same block of this second partition.

At every $\pi$ split the remaining listed positions according to their
exact twin partition, using Lemma~\ref{cap:twinface} and the comparison
bases. Pulled back to the original list, this gives a partition $\tau$
coarser than $\pi$. Fix $\tau$, with blocks $S_1,\ldots,S_h$ of sizes
$r_1,\ldots,r_h$. For each $\pi$ refining $\tau$, retain a representative
of each $S_j$ after identification and redistribute all its block's
edges to this representative, except for the edges to $v$.
The resulting common graph is $U/\tau$, supplemented for each $j$
by
\[
                       k_j=|\pi|_{S_j}-1
\]
additional neighbors of $v$ required to be twins of its representative.
Here $|\pi|_{S_j}$ is the number of blocks of $\pi$ within $S_j$.
Require the representatives to be pairwise nontwins. These
conditions suffice because the twin relation is transitive. One can
impose them by exclusion of further twin equalities before using
redistribution. After redistribution the choices of the original
partitions affect the graph only through the $k_j$. We retain
the weights of every separate position, including all $k_j$
additional positions.

Suppose the weighted sum for this $\tau$ is nonzero at $b_0$.
Retain degrees and pair overlaps of the representatives at values
for which the sum remains nonzero. For each pair add a witness
distinguishing them by the positive difference used in the proof
of Lemma~\ref{cap:repeat}. This multiplies all terms by the same
nonzero number, since the bases were retained. Specify all incidences
between these witnesses and the representatives, and retain all
measurements in Lemma~\ref{cap:word}, choosing data with nonzero sum.
The representatives occupy distinct words with positive integer masses
$n_j$ summing to at most $b_0$. Since $\sum_j r_j=r>b_0$, some
$n_j<r_j$.

Fix the partitions on the other blocks. All the retained conditions
are now independent of the partition on $S_j$ apart from the number
$k_j$ of additional twins. By Lemma~\ref{cap:repeat} the dependence
is a linear combination of $i^{k_j}$ for $1\le i\le n_j$.
The sum over partitions $\pi_j$ of $S_j$ therefore vanishes, since
\[
       \sum_{\pi_j}\mu(\pi_j)i^{|\pi_j|-1}
                         =\prod_{u=1}^{r_j-1}(i-u)=0
                      \qquad(1\le i<r_j).
\]
Indeed multiplication by $i$ gives the count of injections into an
$i$-element set by inclusion-exclusion. Factoring $\mu$ over the
blocks of $\tau$ now contradicts the nonzero sum.

Only boundedly many vertices beyond $U$ were needed outside the
one-variable comparison. There are at most $\binom{D+1}{2}$ initial
witnesses. The recursion in Lemma~\ref{cap:repeat} adds at most $D$
more along any branch, since the mass strictly decreases. Even using
all subsets of the witnesses, the number of groups and the necessary
interpolation lengths are bounded in terms of $D$. The number of
summands in an inversion does not affect the order of its tests.
\end{proof}

\subsection{Two examples of the rule}

First return to $G=C_5$ and $H=G\times Q$ from the introduction,
where $Q$ is an edge with a loop on one end. Here $d=2$,
$\Delta_H=4$ and $B_1=2$. Take a star with center $v$, two named
leaves and $k$ further leaves. Its quotient counts independent sets.
If $v$ is chosen none of the leaves can be chosen, and otherwise
the leaves are free. The subtraction for two distinct neighbors is
therefore
\[
             (1+2^{k+2})-(1+2^{k+1})=2\cdot 2^k.
\]
The term on base one disappeared. In terms of maps to $Q$, when
the center goes to the unlooped vertex, both named leaves have to
go to its only neighbor. At the looped vertex they can be sent to
different neighbors in two orders. With three named leaves the
whole sum would vanish.

For the second setting let $G=H$ be the complete tripartite graph
with two vertices in each part. Attach a triangle at the center
of the same star, leaving the two other vertices of the triangle
unmarked. The ordinary quotient is always one. But fixing an edge
of representatives gives two choices of twin at the center and
two at each marked leaf. Here $d=\Delta_H=4$ and $B_1=2$. The
weighted subtraction gives
\[
                     2^{k+3}-2^{k+2}=4\cdot 2^k .
\]
There are two choices at the center and two orders for the named
leaves. Keeping both leaf weights after identifying the leaves
would have given zero. This is why the weight in the colored
application must be counted once per surviving position.

%% file: grow.tex
\part{When both orders grow}\label{grow:part}

Write $m=|G|$ and $K=N/m$. We prove Theorem~\ref{thm:growing}
for bounded degrees when both $m$ and $K$ are large. There are two
distinct tasks. First we look for the double cover of $G$ as a factor
of the ordered double cover of each component. Then we have to
recover the ordinary graph, which requires knowing how the two shores
are exchanged.

We start with a signed identity that will also be useful when $K$
is bounded. It lets us place small induced subgraphs in products
having the desired ordered factor. A choice of coordinate directions
at a single edge propagates through the product. This makes
$O_D(m+K)$ vertices enough to verify a proposed factorization, even
when the component has $mK$ vertices. For the ordinary graph there
are only boundedly many choices left at that edge. We will compare
them by attaching tests to the small subgraph. Some of these tests
can be large. The final step arranges that only one large comparison
is needed in a component taking up most of the order budget.

\input{grow-signed}

\input{grow-directions}
\input{grow-tests}

\input{grow-assembly}

%% file: grow-signed.tex
\section{A signed identity on ordered graphs}\label{grow:signed}

A numerical quotient on a finite set of tests always has an
expansion in homomorphism counts. Our first goal is to control the
degrees of the targets in the expansion. We use $h$ also for
ordered bipartite graphs, with maps preserving the two shores.
For ordered graphs the product pairs corresponding shores.
In particular $h_{\widehat X}(J)=h_X(J)$ for an ordered bipartite
test $J$, where on the right we forget its ordering.

\begin{theorem}[Signed identity]\label{thm:signed}
Fix an integer $D\ge2$ and put $\alpha=D/(D+1)$. There is a constant
$C_D$ such that the following holds for all sufficiently large $N$.
Let $G,H$ have orders at most $N$, maximum degrees at most $D$, and
at least one edge each. Let $G$ be connected and nonbipartite, with
gcd one for the sizes of its twin classes. Suppose
\[
           h_G(F)\mid h_H(F)
\]
for every connected simple $F$ with an edge and $|F|\le N$.
Put $d=\Delta_G$ and $W=\lfloor\Delta_H/d\rfloor$. Then $W\ge1$.
For any positive integer $s\le N-C_DN^\alpha$ there are rational weights
$w_B$ such that
\begin{equation}\label{grow:signequation}
       h_{\widehat H}(J)
           =\sum_B w_B h_{\widehat G\times B}(J)
\end{equation}
simultaneously for all connected ordered bipartite $J$ with an edge
and $|J|\le s$. The sum is over connected ordered bipartite graphs
$B$ with an edge, $|B|\le s$ and $\Delta_B\le W$.
\end{theorem}

Thus each product in the sum has maximum degree at most $\Delta_H$.
The weights may have either sign. We prove a version with labeled
vertices and extra graphs attached to them, so that later we can
use even the nonbipartite tests in the hypothesis.

We use the all-edges setting of Section~\ref{sec:capacity}. Recall
$q(U)=h_H(U)/h_G(U)$ whenever the denominator is positive.
Here $B_1=W$. To see that $W\ge1$, take a single edge $vx_1$.
If $W=0$, Proposition~\ref{prop:capacity} at $r=1,k=0$ would
give $q(vx_1)=0$, whereas both targets have an edge.

Here is how the local rule will control the whole expansion.
We first expand over targets of every degree. Requiring injections
makes the matrix of counts triangular. A test with a vertex of
degree above $W$ can inject only into targets that also exceed
the bound. The local rule will give zero on every such row, so
triangularity forces the unwanted coefficients to vanish, even
though their signs are unknown.

\subsection{Labels and attached tests}\label{grow:labels}

We retain a common expansion while changing the positions where
ordinary tests are attached to a bipartite graph. This flexibility
will let us compare a whole matrix of pinned counts at once.

Fix a list of $2u$ labels arranged in pairs. A labeling $\ell$ assigns
the labels to left vertices of a connected ordered graph $J$ with
an edge, repetitions allowed. To each pair assign an
\emph{experiment} of one of the following forms.
\begin{enumerate}
\item Take a connected simple test with two marked vertices that
admits a homomorphism to $G$. Join each mark to its corresponding
label by a path of the same even length for both marks.
\item Join the two labels directly by a path of odd length.
\end{enumerate}
All the path lengths here are at least $\max(3,\diam\widehat G)$. Each
test and every path interior is fresh, disjoint from $J$ and from
the other new vertices. When the ends of the second kind of path
coincide we obtain an odd cycle. Write $J^+$ for the enlarged
ordinary graph. The number $a$ of vertices added depends only on
the experiments. We include the empty list, for which $a=0$.

\begin{proposition}[Labeled expansion]\label{grow:expansion}
Under the hypotheses of Theorem~\ref{thm:signed}, let
$s+a\le N-C_DN^\alpha$. For the fixed list there are rational weights
$w_{B,\lambda}$ such that for every labeled $J$ as above of order
at most $s$,
\begin{equation}\label{grow:labeled}
             q(J^+)=\sum_{B,\lambda} w_{B,\lambda}\,
                    h_{(B,\lambda)}(J,\ell).
\end{equation}
The targets $B$ satisfy the bounds in Theorem~\ref{thm:signed}.
The count on the right requires that every label be sent to its
specified image in $\lambda$. The weights are independent of
$J$ and $\ell$.
\end{proposition}

\begin{proof}
A walk of either prescribed parity between any given images in $G$
exists at every length of that parity at least $\diam\widehat G$.
Take a shortest path between the appropriate lifts and extend it by
backtracks. Thus after collapsing $J$ to an edge the experiments
can be filled and $q(J^+)$ is defined.

First allow all connected ordered targets of order at most $s$ with
an edge, with the given list of labels and no degree bound. Their
homomorphism columns form a basis on this same finite family of
labeled isomorphism types. Inverting for injections within shores
on the source, moving all labels of a block together when vertices
are merged, gives an upper triangular matrix ordered by vertex and
then edge count. Its diagonal entries are positive since at equal
orders and edge counts a label-preserving injection is a labeled
isomorphism. This gives \eqref{grow:labeled} without the degree
bound.

Apply the same inversion to the left side on any $J$ with a vertex
$v$ of degree greater than $W$. Choose $W+1$ of its neighbors.
Expand all other forbidden equalities first. If two chosen positions
are thereby merged, the remaining exclusion of equalities cancels
in pairs. Otherwise the chosen positions are still separate
neighbors of $v$ on a single shore.

Mark only $v$ and these $W+1$ neighbors. Even after the preliminary
identifications, the whole ordered graph can collapse to any oriented
edge of $G$, with $v$ at the prescribed endpoint. Each experiment
still extends this map as above. In particular, if some labels
have come together, their paths still have separate interiors.
Identifying further neighbors simply carries their labels with
them. Thus identifying in the enlarged graph gives exactly the
graph obtained by attaching the experiments after identification.

We can now apply Proposition~\ref{prop:capacity} with $r=W+1$
and $k=0$ to this enlarged graph. Its order is at most $s+a$,
and $r\le D+1$. The sum imposing the remaining distinctness
is zero. The point of using fresh witnesses in the proposition
is that none of the other neighbors of the $W+1$ positions has
to be marked, even when the attached tests are large.

Every target accepting an injection from such a $J$ has degree
greater than $W$ somewhere. On the subfamily with this property
the triangular matrix is still invertible. The zero entries just
proved therefore force all weights in this subfamily to vanish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:signed}]
Use the empty list in Proposition~\ref{grow:expansion}. Multiplying
by $h_G(J)$ gives \eqref{grow:signequation} since ordered counts
multiply in a product.
\end{proof}

\subsection{Restricting the old graph}\label{grow:restriction}

For an experiment $j$, let $Z_X^{(j)}(p,q)$ count its extensions
with the two attachment endpoints fixed at $p,q$ in an ordinary
target $X$. Endpoints are not counted again. Thus in the second
form of experiment this is an entry of a power of the adjacency
matrix. We read left images in $\widehat X$ as vertices of $X$.

Set $A=\widehat G$ and $Z=\widehat H$. We may require that the
old graph $J$ be mapped injectively and as an induced subgraph, and
specify the exact target degrees at any of its positions, provided
\[
                     (1+D)|J|+a\le N-C_DN^\alpha.
\]
Write $\hookrightarrow$ for the resulting placements. Let
$\ell[j]=(\ell_{2j-1},\ell_{2j})$ denote the pair for experiment
$j$, indexing the individual labels by their numbers. For a map
$\phi$ we write $Z_H^{(j)}(\phi\ell[j])$ for the response at these
two images. Then
\begin{equation}\label{grow:placed}
\begin{aligned}
 &\sum_{\phi:J\hookrightarrow Z}
             \prod_{j=1}^u Z_H^{(j)}(\phi\ell[j])\\
 &\qquad=\sum_{B,\lambda} w_{B,\lambda}
        \sum_{e:J\hookrightarrow A\times B}
          {\bf1}_{\,e_B\ell=\lambda}
                  \prod_{j=1}^u Z_G^{(j)}(e_A\ell[j]),
\end{aligned}
\end{equation}
where $e_A,e_B$ are the projections.

Indeed first multiply \eqref{grow:labeled} by $h_G(J^+)$.
Each pair of old graph maps gives a map into $A\times B$
with the indicated label condition. Apply inclusion-exclusion on
the old graph for the induced injections. A leaf added at an old
position now contributes its degree in $Z$ on the left and in
$A\times B$ on the right. Interpolation on $0,\ldots,D$ takes
at most $D$ leaves per position. The new leaves and all experiment
vertices are unrestricted. Each step uses the same weights because
the list of experiments has been kept fixed. In particular with
the empty list, any sufficiently small connected induced subgraph
of $Z$ with an edge and the specified degrees that occurs on the left
has a placement in at least one product on the right.

%% file: grow-directions.tex
\section{Recovering an ordered factor from small subgraphs}\label{grow:directions}

We next prove a geometric consequence of the signed identity. On the
right of \eqref{grow:signequation} the product accepting a given
subgraph can depend on that subgraph. We will only have to make the
placements agree on a bounded amount of information at a root edge.

\begin{proposition}\label{grow:placement}
Let $A,Z$ be connected ordered bipartite graphs with an edge and
maximum degrees at most $D$. Let $m$ be the larger shore size of $A$
and let $n$ bound each shore size of $Z$. Put $b=m+n/m+1$.
There is a constant $c_D$ with the following property.

Suppose each connected induced subgraph of $Z$ with an edge and at
most $c_D b$ vertices admits an induced injection into some ordered
product $A\times B$ of maximum degree at most $D$. Require equality
of degrees at every vertex whose entire neighborhood in $Z$ was
included. Then
\[
                        Z\cong A\times B_0,\qquad
                        \diam Z=O_D(b).
\]
\end{proposition}

Here and in the proof one may restrict $B$ to a connected component
with an edge, since the placed subgraph is connected. We count
vertices before collapsing twins. We will also keep track of the
possible ways to identify the first factor in a placement.

\subsection{Directions at an edge}\label{grow:choices}

We begin by finding the information that can be propagated from
one vertex to its neighbors. On each shore take the auxiliary graph of
Proposition~\ref{prop:factor} on twin classes. Recall that it retains
a pair $x,y$ of different classes if
\[
  \rho(x,y)=\frac{|N(x)\cap N(y)|^2}{|N(x)|\,|N(y)|}>0,\qquad
  \rho(x,y)>\rho(x,z)\rho(z,y)\quad(z\ne x,y).
\]
Here the counts include multiplicities. This graph is connected, and
in a product it is the Cartesian product of the auxiliary graphs.
Call an edge \emph{horizontal} if it changes the $A$ coordinate,
and \emph{vertical} if it changes the $B$ coordinate.

Knowing the directions of the incident edges at one vertex of a
Cartesian product determines them at the next vertex along any
edge. For instance, traverse a horizontal edge $xy$. For each
vertical edge $xz$ there is exactly one square through these two
edges. Indeed $y,z$ differ in both coordinates, so their two common
neighbors are $x$ and the remaining corner of the square. The
opposite edge to $xz$ is vertical at $y$. This lists every vertical
edge there, by applying the same argument in reverse. Use the
interchanged rule along a vertical edge. The rule only uses squares
through edges already known to have different directions.

An \emph{inspection} in $Z$ consists of selecting centers and taking
the induced subgraph on the union of their radius-twelve balls,
with the degree conditions of Proposition~\ref{grow:placement}.
For a class used as a center take one representative. These
inspections determine the local information just described. In
fact an induced injection with the prescribed degrees fills the
entire ball about the image of each center, by following paths from
it one step at a time. Any class appearing within six steps has all
its members within eight, as twins have a common neighbor. Their
full neighborhoods determine which vertices are twins, in both
directions. Every auxiliary step costs two actual edges. To check
the auxiliary edges at distance at most two auxiliary steps from
the center, one needs their endpoints, all possible competing
classes $z$ with positive overlap at both ends, and the neighborhoods
of those classes. Each competitor with both overlaps positive is at most two actual
steps from an endpoint. All the classes and incidences needed for the
propagation rule are thus present with their correct multiplicities.
In particular the rule gives the same answer using any representative
of a class.

Fix an actual root edge of $Z$, and root the two auxiliary graphs
at the corresponding classes. A \emph{choice} specifies which incident
edges at each of these roots are horizontal. There are at most
$p_D=2^{2D^2}$ choices. Set
\[
                T=\lceil 4D^2 b\rceil,\qquad
                L=100(T+3m+10).
\]
Call a choice admissible if every connected inspection through at
most $L$ centers including the two roots has a placement as in the
proposition inducing that choice. At least one choice is admissible.
Otherwise take a failing inspection for each choice and induce the
union. The union is connected at the root edge, and its order is
at most $p_D L\sum_{j=0}^{12}D^j$, within $c_D b$ on taking $c_D$
large enough. Its placement would restrict to a placement of the
failing inspection for the choice it induces. The degree conditions
of each smaller inspection are preserved by restriction.

We fix any admissible choice. In the following comparisons we use
connected inspections by taking paths in either auxiliary graph
from its root, with the two roots joined by the root edge. The
two-edge walks realizing auxiliary steps are included in the balls.
We will compare a bounded number of paths at a time, never requiring
one placement to realize all paths in the argument at once.

\subsection{Bounding the length of the paths}\label{grow:diameter}

It is important that the admissible choice only promises placements
of small inspections. To stay within this bound we first propagate
directions in a limited region and show that the region is the whole
graph.

On one shore with root $o$, propagate the choice along all auxiliary
paths of length at most $T+3m+10$ from $o$. The answer at a common
endpoint is independent of the path. Inspect the two paths together
and use a placement realizing the fixed choice. In this placement
the rule must give the directions of the product. By the same
argument the rule agrees across all edges and squares within distance
$T+2m+4$ of $o$. Each comparison uses fewer than $L$ centers.

Every class at distance at most $T$ from $o$ lies in a full
horizontal component isomorphic to the auxiliary graph on that
shore of $A$. To verify this, explore from the class by horizontal
edges. If $m+1$ distinct classes were found, inspect the first
$m+1$ along a search tree together with the path from $o$.
Their images would be distinct classes in a single horizontal
layer of the product. This is impossible by the size of $A$.
Thus the search terminates within $m$ classes. Inspect all of
them together with the path. The image is closed under all
horizontal edges in the product, since all incident edges are
visible at every center. By connectedness it is the full layer.
It has at least $m/D^2$ classes. Indeed the smaller shore size of
$A$ is at least $m/D$ by counting edges, and each twin class has
at most $D$ members by considering a common neighbor.

Suppose a shortest path from $o$ has length $T$. Swap successive
vertical then horizontal steps by the squares until all horizontal
steps come first. At each swap the length and endpoints are
preserved, and all positions remain within distance $T$ with the
indicated directions. The new path is still shortest. It has at
most $m-1$ horizontal steps. The subsequent vertical segment cannot
visit a horizontal component twice. Otherwise inspect the path
and a horizontal path of length at most $m-1$ joining the two
visits. In a product the visits agree in the $A$ coordinate along
the vertical segment, and in the $B$ coordinate along the horizontal
path. They are the same class, impossible on a shortest path.
The distinct components visited have at least $m/D^2$ classes each
and the entire shore has at most $n$. Thus the path has length
at most $m-1+nD^2/m<T$, a contradiction.

We have now propagated the directions everywhere on both shores.
Since each auxiliary step takes two actual edges, distinct twins
are at distance two and the roots are adjacent, this also proves
the asserted bound on $\diam Z$.

\subsection{Aligning the layers}\label{grow:layers}

We will give all classes coordinates in a way that can be checked
on a few paths and layers at a time. Call the horizontal components
on each shore \emph{layers}. In any inspection using paths rooted
as above, the directions along them are the ones already determined.
Indeed the rule is deterministic. If a longer route to one of the
centers is used, inspect it together with a shortest path to that
center to compare the answers. These comparisons can be made
separately for each center. All the inspections below use at most
six full layers and six paths of length at most $T+2m$ besides
the two roots, leaving room for these comparisons within $L$.

On one shore form the graph of layers using the vertical edges.
It is connected and every layer is within $T$ steps of the root
layer. No vertical edge is internal to a layer, by inspecting it
and a horizontal path between its endpoints, with a path to the
root. For two adjacent layers the vertical edges between them give
a bijection of their classes. Existence at each class follows by
transporting a witnessing edge along horizontal paths by the
mixed squares. For uniqueness inspect two competing edges from one
class, together with a horizontal path joining their other endpoints
and a path to the root. Both endpoints would have the same two
product coordinates. This proves uniqueness in both directions.

Choose a path of length at most $T$ in the graph of layers from
the root layer to each layer $\gamma$. Lift that path by the
vertical matchings from each class $i$ of the root layer. This
gives names $(i,\gamma)$ to the classes. In any placement of an
inspection containing this particular lift and the root layer, the
first coordinate of $(i,\gamma)$ is the first coordinate of $i$,
provided the placement induces our choice. The starting directions
for the lift are determined along horizontal paths in the root layer.

Inspect the full root layers on the two shores together. Their
images are full layers of $A$ joined through an edge of $B$.
Their binary incidence relation on classes is therefore that of
$A$. Within each layer their weights are the weights on the
corresponding shore of $A$ times a common positive integer. Its
value is fixed by the sum of the weights divided by the actual
size of that shore of $A$. Fix names by one such identification.
In every later placement with this choice and both root layers
included, the identification differs only by a weight-preserving
ordered automorphism on the classes of $A$.

For any layer $\gamma$ let $u_\gamma$ be its total weight divided
by the size of the corresponding shore of $A$. This is a positive
integer, by inspecting that layer and a path to it. Include also
the particular lifted path to $(i,\gamma)$, one $i$ at a time,
and the two root layers. It follows that the weight of
$(i,\gamma)$ is $t_i u_\gamma$ where $t_i$ is the weight of $i$
in $A$. The placements for different $i$ need not be the same.

Declare two layers on opposite shores adjacent when there is any
incidence between them in $Z$. To check the incidence of
$(i,\gamma)$ and $(j,\delta)$ for adjacent layers, inspect the
two layers, the two root layers, the particular lifts to the
proposed classes and a witnessing incidence. Each entire layer has
one second-coordinate class in the placement. These second
coordinates are adjacent by the witness. The proposed incidence
therefore holds exactly when $ij$ is an edge of the reduced $A$.
For nonadjacent layers there are no incidences. Blowing up the
graph of layers with the weights $u_\gamma$ gives $B_0$ and the
required ordered isomorphism $Z\cong A\times B_0$.
This proves Proposition~\ref{grow:placement}.

\begin{corollary}[One subgraph for all choices]\label{grow:universal}
In Proposition~\ref{grow:placement} fix a root edge. There is a
connected induced subgraph $J$ of order $O_D(b)$ containing the
edge, with the given degree conditions, and at most $p_D$ ordered
presentations of $Z$ as $A\times B_i$, with the following property.
Every placement of $J$ as in the proposition induces one of the
corresponding choices. For that choice $J$ contains both full root
layers with their neighborhoods. Their first-coordinate classes in
the placement agree with the corresponding presentation up to a
weight-preserving ordered automorphism of the classes of $A$.
Each class in either layer maps bijectively onto the entire
product class in the placement.
\end{corollary}

\begin{proof}
Use one presentation for each admissible choice, and include both
of its root layers as centers of an inspection. Include also one
failing inspection for each inadmissible choice. The induced union
has the asserted order, and any placement of it has an admissible
choice by restriction. The comparison of root layers just proved
applies. Full product classes are present since the neighborhoods
of their neighbors are saturated.
\end{proof}

\subsection{Application to the double cover}\label{grow:ordered}

We can now separate the geometric and arithmetic costs.
Assume the hypotheses of Theorem~\ref{thm:signed} and let $A=\widehat G$.
Suppose $m=|G|$ and $N/m$ both tend to infinity. For every connected
component $Z$ with an edge in $\widehat H$ apply
Proposition~\ref{grow:placement} with $n=N$. Indeed
$c_D(m+N/m+1)=o(N)$. The empty list in \eqref{grow:placed} applies
to each required induced subgraph, with its degree conditions.
The actual inclusion has positive count on the left. Some product
on the right therefore admits a placement, and has maximum degree
at most $D$. This proves the ordered conclusion for all such
components. In particular every bipartite component with an edge
in $H$ is an ordinary product by $G$, as explained after
Lemma~\ref{lem:exchange}.

%% file: grow-tests.tex
\section{Distinguishing ordinary readings on an odd cycle}\label{grow:deck}

An \emph{ordinary reading} of a connected ordered graph is an
ordinary graph together with an identification of its ordered
double cover with that graph. For the classification of the
possible graphs by conjugacy of shore-reversing involutions see
Abay-Asmerom, Hammack, Larson and Taylor~\cite[Theorem~1]{growreversing}.
For example, the ten-cycle is the double cover both of the
five-cycle and of the path on five vertices with a loop at each end.

Two readings agree on all bipartite tests. We need to distinguish
nonisomorphic readings using a test mapping to a prescribed odd
cycle, so that it will map to certain other factors as well.
For simple targets, Dvo\v r\'ak~\cite[Theorems~13--14]{dvorak}
showed that tests mapping to a fixed nonbipartite graph suffice,
by using the projection onto that graph. We use this idea with
possible loops in the targets and prove a strict saving in the
order bound when both parameters are large.

\begin{lemma}\label{grow:cycle}
Let $X,X'$ be nonisomorphic ordinary readings of the same connected
ordered graph. Write $x=|X|=|X'|$, suppose both maximum degrees are
at most $D$, and let $h\ge3$ be odd. There is a connected simple $F$
mapping to $C_h$ such that
\[
                        h_X(F)\ne h_{X'}(F),\qquad |F|\le xh .
\]
For some $\eta_D>0$ the bound can be replaced by
$(1-\eta_D)xh$ whenever $x$ and $h$ are sufficiently large in terms
of $D$.
\end{lemma}

\begin{proof}
Give $U=X\times C_h$ and $V=X'\times C_h$ the colors of their
cycle coordinate. These are simple graphs even when the readings
have loops. A test with a specified map to $C_h$ has color-preserving
count into $U$ equal to its ordinary count into $X$, and likewise
for $V$ and $X'$. The products are nonisomorphic by cancellation of
$C_h$ using Proposition~\ref{prop:factor}. In particular the
color-preserving induced injection count of $U$ differs in the two
targets. Section~\ref{sec:invert} applies within colors, adding
only edges between compatible colors. This proves the bound $xh$,
as a discrepancy on a disconnected test gives one on a connected
component.

\smallskip
\noindent\textit{Removing vertices in separated layers.}
Call the positions of one color a layer and number the layers
cyclically. Every two consecutive layers induce a connected ordered
copy of the common cover. Suppose now $x,h$ are large. Choose
$\lfloor h/3\rfloor$ exceptional layers with cyclic gaps at least
three. In each exceptional layer delete $\lfloor x/(2D^3)\rfloor$
vertices of the same degree $d$ in $X$, with pairwise disjoint
neighborhoods in $X$. Use the same degree throughout. Such a choice
exists since one positive degree occurs at least $x/D$ times, and
each chosen vertex forbids at most $D^2$ choices by sharing a
neighbor. Write $t$ for the number deleted and $U_0$ for the
remaining induced subgraph. We have $t\ge c xh$ for a constant
$c>0$ depending only on $D$.

The deleted set is independent and each surviving vertex loses at
most one neighbor. Moreover $U_0$ is connected. Each interval of
full layers has length at least two and is connected. Each
exceptional layer retains a vertex, and every such vertex has a
neighbor in each adjacent full layer. Hence the number of induced
embeddings of the named $U_0$ into both targets combined is at most
\begin{equation}\label{grow:deckupper}
                        2xh (2D)^{xh},
\end{equation}
by choosing an image of a root and following a spanning tree.

\smallskip
\noindent\textit{The remaining partition.}
Take any color-preserving induced embedding of $U_0$ into $U$ or $V$.
Full layers map bijectively to full layers. At an exceptional layer
$i$, consider the columns of the incidence matrix from layer $i-1$
toward layer $i$, expressed on the named positions of layer $i-1$.
The multiset of columns in the complete target block is known from
the intact block from $i-1$ toward $i-2$, since these two multisets
agree in either product. Subtract the columns at the retained
positions of $i$. They are known from the induced embedding.
The missing columns are therefore exactly the original missing
multiset. The same holds from $i+1$ toward $i$.

Thus on each side the missing columns are disjoint nonempty sets
of size $d$ and the named vertices in them are known. The two
sides still have to be matched. Each embedding supplies a partition
of the same $2dt$ named positions into $t$ blocks of size $2d$,
given by the full neighborhoods of the missing vertices. These
blocks determine the entire completion. In particular the
exceptional layer of a block is determined by the layers of its
neighbors, since the neighboring layer pairs are disjoint.

\smallskip
\noindent\textit{Many completions would be necessary.}
On each partition take the number of embeddings giving it in $U$
minus the number in $V$. This signed function is nonzero. The
original partition occurs in $U$, and could occur in $V$ only if
the products were isomorphic. The support has size at most
$2xh(2D)^{xh}\le (4D)^{xh}$ by~\eqref{grow:deckupper}. By
Corollary~\ref{cor:partition} with $n=xh$, $A=4D$ and block size at most
$2D$, some prescription of at most $t-\lceil\eta_D xh\rceil$
blocks has nonzero total weight.

Append one position per prescribed block with its exact neighborhood
and its color, and require an induced embedding. Any embedding of
$U_0$ realizing the prescription has just one extension, since
the missing neighborhoods are disjoint and nonempty. An impossible
prescription gives zero directly. Thus the induced counts differ
on at most $(1-\eta_D)xh$ vertices. Invert within colors as before
and take a connected component witnessing a difference.
\end{proof}

\section{Tests at the root layers}\label{grow:response}

We return to \eqref{grow:placed}. The two root layers identify the
ordered cover of $G$. We will vary the attachment endpoints in the
left root layer to test which exchange of shores gives the ordinary
adjacency. One test detects an exchange mixing coordinates of the
two factors. The other tests compare ordinary readings of a fixed
set of coordinates.

\subsection{Independent averages at the labels}\label{grow:average}

We explain how to use all the admissible choices in a single
identity. Let $Y$ be a connected nonbipartite component of $H$ and
take the subgraph $J$ from Corollary~\ref{grow:universal} in
$\widehat Y$, with $A=\widehat G$. For a given choice, index the
left root layer classes by the left classes of $A$ in its ordered
presentation of $\widehat Y$.

For each label independently specify a class in this layer and
average over all actual members of that class, with replacement.
Use \eqref{grow:placed} for each assignment. Index the resulting
matrix of each experiment by actual vertices of the first factor,
using the class of a vertex for the average. For a fixed placement
$\phi$ on the left we obtain the tensor product of its averaged
response matrices, since all the label choices are independent.
Here a tensor product just means the array of products with indices
chosen separately for each matrix.

Consider a fixed placement $e$ and a fixed labeled target
$(B,\lambda)$ on the right, with $e$ inducing the given choice.
Each specified class maps bijectively onto a product of an $A$
class with a single $B$ class common to the layer. The image of
a uniform member is uniform on this product. The condition on its
$B$ label has probability zero or the reciprocal of the size of
that $B$ class, independent of the index in $A$. The experiment in
$G$ is constant on twins at both endpoints because it begins and
ends with paths. Consequently, up to a scalar per experiment,
the matrices on the right are precisely the response matrices in
$G$ with a common identification of the classes up to an ordered
automorphism.

We will also use a \emph{section} of a root layer. By
Proposition~\ref{prop:factor} we can vary a set of nonuniform
prime coordinates of $A$ and fix the others at their root class
values. We do this when the set is invariant under the ordered
automorphisms of $A$ and the relevant exchange. If $G=X\times S$
is the corresponding ordinary splitting, index the section by
actual vertices of $X$. In each such right placement the $X$
coordinates vary up to an ordered class identification, while the
$S$ coordinates remain fixed. Hence the $S$ response contributes
only another scalar. For a left placement identifying the section
with a full section in an ordinary splitting of its target, the same
product formula applies without the $B$-label condition. These
claims allow arbitrary permutations within twin classes.

For example, at the actual inclusion into $Y=X'\times R$, a section
varying the first factor gives the response matrix in $X'$ times
the response in $R$ at the fixed complementary classes. The latter
scalar is positive for a sufficiently long path, and for an
attached test mapping to $R$ with sufficiently long connecting
paths. For each attachment we take the required parity and length at
least $\max(3,\diam\widehat Y,\diam\widehat G)$. The diameter
bounds give the walks in the factors by projection, and the lower
bound three keeps the test simple even if two labels coincide.

A homogeneous polynomial of degree $k$ in the entries of a matrix
is a linear functional on the tensor product of $k$ copies of the
matrix. We may therefore apply it by taking $k$ separate copies
of the experiment. A scalar on each copy multiplies the answer by
the product of those scalars. In particular a square is nonnegative
at each left placement. Allocate separate groups of labels and
experiments to different choices, and take a product of the
functionals for the groups. At fixed $e,B,\lambda$ the indicator
in \eqref{grow:placed} factors over individual labels. Thus the entire term vanishes as soon as the functional for the choice
induced by $e$ vanishes, regardless of the responses in other groups. There is no cost in test
order for the number of label assignments in the linear
combination. We pay for the sum of the orders of the attached
experiments, including their paths.

\subsection{An exchange across the two factors}\label{grow:crossing}

The first test uses just ranks. For any ordinary reading $P$ let
$D_P$ be its adjacency matrix, with loops on the diagonal. If the
ordered cover has biadjacency matrix $A_P$, use the left names on
both indices of $D_P$. The reading then differs from $A_P$ by a
column permutation. In particular
\begin{equation}\label{grow:square}
         M=D_P^2=A_P A_P^{\mathsf T},\qquad
         \delta=D_P{\bf1}=\diag(M)
\end{equation}
are common to all readings in these names. An identification on
classes suffices by expanding each class according to its weight.
Here $\diag$ extracts the vector of diagonal entries.

\begin{lemma}\label{grow:rank}
In an ordered presentation $\widehat Y\cong\widehat G\times B$ let
$I$ be the set of nonuniform prime coordinates of the first factor.
If the exchange of $Y$ does not preserve $I$, there is a homogeneous
quadratic polynomial in the averaged response to one long odd path
on the full root layer that is nonzero at the actual inclusion.
It vanishes on the response of every ordinary reading of
$\widehat G$, under any ordered identification and up to any scalar.
\end{lemma}

\begin{proof}
Let the path length be $l=2k+1$. For any reading of the first
factor its path matrix $Z$ is $D_P^l$. Hence $ZZ^{\mathsf T}$ is
$M^l$ for $M$ in \eqref{grow:square} on that factor. With an extra
scalar it is proportional to $M^l$.

In the actual target
\[
           D_Y^{2k+1}=(A_Y A_Y^{\mathsf T})^k A_Y P_0 ,
\]
where $P_0$ puts the columns in left names by the exchange.
In product coordinates $A_Y$ is a tensor product and so is
$(A_Y A_Y^{\mathsf T})^k A_Y$, with the analogous matrix on each
coordinate. If $\sigma$ is the permutation of nonuniform coordinates
induced by the exchange, the varying rows are in $I$ and the
varying columns before the permutation are in $\sigma I$.
Class labels suffice since entries are constant on twins. A
coordinate varying on just one side contributes only a vector, of
rank at most one. A coordinate varying on both sides contributes
rank at most the rank of its biadjacency matrix. Thus the rank on
this layer is at most the product of those ranks over
$I\cap\sigma I$. Repetition of classes and averaging over twins do
not increase the bound. Uniform factors contribute rank one.

The rank of $D_G$ is the product over all of $I$, since ranks
multiply in tensor products. Every nonuniform factor contributes at
least two, as a binary rank-one matrix with no zero row or column
is all ones. The rank on the layer is therefore strictly smaller
than $\rank D_G=\rank M^l$. Its response is nonzero by the length
of the path, so proportionality fails. Take a two-by-two minor of
the two vectors of entries of $ZZ^{\mathsf T}$ and $M^l$ witnessing
that failure. This is the required polynomial.
\end{proof}

\subsection{Opening one edge}\label{grow:opened}

When the selected coordinates are preserved by exchange, the
section has an ordinary reading. We now compare this reading with
the one required by the divisor. A leaf allows us to recover a
closed count from two long connecting paths even if the adjacency
matrix is singular.

\begin{lemma}\label{grow:linear}
Suppose $G=X\times S$, $Y=X'\times R$ with $Y\to G$, where $X$
and $X'$ are nonisomorphic readings of the same ordered cover.
All the factors are connected and nonbipartite. Let $F$ be
connected and simple with
\[
            F\to S,\quad F\to R,\quad h_{X'}(F)\ne h_X(F).
\]
There is an experiment using a connected simple test $T\to G,R$
with $|T|\le |F|+4$, and two long even paths, with the following
property. A linear functional on its response matrix vanishes in
$X$ and has a fixed nonzero value in $X'$, under any ordered
identification of the common cover.
\end{lemma}

\begin{proof}
First $F\to G$. Indeed if $F\to X$ this follows from $F\to S$.
Otherwise $F\to X'$ gives $F\to Y\to G$. In particular $h_X(F)>0$.

Use a test $T$ as in the statement with marks $u_0,v$, where
$u_0$ is a leaf with neighbor $u\ne v$. Write $T_c$ for the graph
merging $u_0$ with $v$ and suppressing any duplicate edge, and
$T_p$ for the graph obtained from $T$ by adding a leaf at $v$.
For any reading $P$ let $E_P$ count maps of $T$ with the two
marks pinned to the two indices, in the indicated order.
With connecting paths of even length $l$ its response matrix is
\[
                    Z=L E_P L,\qquad L=M^{l/2},
\]
where $M$ is the common matrix of \eqref{grow:square}. Let $L^+$
be the inverse on the image of $L$ and zero on its kernel. Put
\[
        C(Z)=\tr(L^+ Z L^+),\qquad
        B(Z)={\bf1}^{\mathsf T} L^+ Z L^+\delta .
\]
Then
\begin{equation}\label{grow:openvalues}
                C(Z)=h_P(T_c),\qquad B(Z)=h_P(T_p).
\end{equation}
Indeed $L^+ZL^+=\Pi E_P\Pi$ with $\Pi$ the orthogonal projection
onto $\im D_P=\im L$. Each column of $E_P$ belongs to this image,
since summing over the neighbor of the first mark multiplies by
$D_P$. Thus $\Pi E_P=E_P$, so the trace is unchanged by cyclicity.
It counts assignments agreeing at the marks.
Also $\Pi\delta=\delta$ by \eqref{grow:square}. Summing freely at
the first mark and weighting the second by its degree gives $T_p$.
Consequently
\begin{equation}\label{grow:Lambda}
                    \Lambda(Z)=h_X(T_p)C(Z)-h_X(T_c)B(Z)
\end{equation}
has a value depending only on the ordinary isomorphism type of $P$
and vanishes at $P=X$.

Suppose it also vanishes at $P=X'$ for every such $T$. For connected
$U$ mapping to both $G$ and $R$ write
$\theta(U)=h_{X'}(U)/h_X(U)$. We will show $\theta(F)=1$.
For an edge $uv$ already present in $U$, append one leaf $u_0$
at $u$ to form $T$. Then $T_c=U$. Vanishing of
\eqref{grow:Lambda} says that appending a pair of leaves, one
at each endpoint of an existing edge, preserves $\theta$.
All the leaf additions preserve the required maps since the
targets have no isolates.

Now take a nonbridge $uv$ of $U$, put $V=U-uv$ and append a
leaf at $u$ to $V$ for $T$. Vanishing gives
$\theta(U)=\theta(V^+)$ where $V^+$ adds to $V$ one leaf at $u$
and one at $v$. If $V$ is bipartite, this last ratio is one by
the common cover, as is $\theta(V)$. Otherwise there is an even
walk in $V$ from $u$ to a neighbor of $v$. Move the leaf at $u$
along it two steps at a time. At steps $i,j,k$, first append a
pair of leaves at $j,k$ and then remove the leaves at $i,j$,
retaining the separate leaf at $v$ throughout. This preserves
$\theta$ and uses at most four additional vertices even along an
arbitrarily long walk. At the end remove the pair across the edge
to $v$. We get $\theta(U)=\theta(V)$. Starting with $F$ and
deleting nonbridges down to a bipartite graph proves
$\theta(F)=1$, contrary to the choice of $F$. All the tests $T$
used have order at most $|F|+4$.
\end{proof}

In particular Lemma~\ref{grow:cycle} supplies the $F$ in this
lemma if $C_h$ maps to both $S$ and $R$. On the specified section
the complementary response is a scalar. At the actual inclusion it
is strictly positive because $T\to R$.

\subsection{A comparison at large odd girth}\label{grow:girth}

When one reading has large odd girth, we can recognize it from
a small set of rows. This will prevent several different sections
from requiring the largest experiment at the same time.

\begin{lemma}\label{grow:highgirth}
Let $X'$ be a reading of order $x$ and maximum degree at most $D$,
with odd girth $g$ tending to infinity and $\log(2x)=o(g)$.
For a long odd path there is a homogeneous polynomial of degree
$O_D(x\log(2x)/g)$ in the entries of its response matrix which is
positive at $X'$ in its designated labels and zero at every
nonisomorphic reading under any ordered identification.
\end{lemma}

\begin{proof}
Pass to the reduced graph with its weights. Its odd girth is still
$g$, by projection and lifting of walks. We first delete
$O_D(x\log(2x)/g)$ classes to make the rest bipartite.
Gy\H{o}ri, Kostochka and {\L}uczak \cite[p.~279]{growodd} give
the sharper bound $O((x/g)\log(10x/g))$. For the weaker estimate
use Lemma~\ref{lem:balls} with $n=x$ and $L=\lfloor g/3\rfloor$.
Each piece is bipartite by distance parity from its center.
Indeed an edge within one parity would give an odd closed walk
of length at most $2(L-1)+1<g$. Delete the classes in $B$ from
that lemma. No edges remain between pieces, and the total number
deleted is $O(x\log(2x)/g)$ since $\log(2x)=o(g)$.

Let $\sigma$ denote the actual exchange on the ordered class
cover. Mark the deleted classes on the left. After removing both
lifts of these classes, the remaining ordered components occur
in disjoint pairs under $\sigma$, one pair per remaining
ordinary component. This holds also for isolated vertices.
Mark one additional left class per remaining ordinary component.
There are at most one plus $D$ times the number of deleted
classes such components, by connectedness of the original graph.

Suppose another weight-preserving exchange $\tau$ agrees with
$\sigma$ on all the left marks. The two involutions agree on their
right partners too. In particular they pair the remaining ordered
components in the same way, by the additional marks. Define an
ordered map to be the identity on the deleted lifts and on one
component of each pair, and $\tau\sigma$ on the other component.
The latter map preserves that component and fixes the deleted
lifts pointwise, so all boundary edges are respected. This is a
weight-preserving ordered automorphism intertwining $\sigma$ and
$\tau$. The ordinary readings are therefore isomorphic.

For the path length $2k+1$, apply the inverse of $M^k$ on its
image and zero on its kernel to the left of the response matrix,
using \eqref{grow:square}. At any reading this recovers its
adjacency matrix, since the columns belong to the image. For each
marked class take one actual representative and multiply the entries
of its recovered row at all positive positions of the prescribed
row in $X'$. Take the product over all marks. Its degree is at most
$D$ times their number. A reading giving a nonzero product contains
all the prescribed incidences in these rows. The degrees are fixed
by \eqref{grow:square}, so the rows agree exactly. By symmetry each
such row, transposed, is the column of the right class to which the
exchange sends the marked left class. Distinct right classes have
distinct columns. Thus the exchanges agree on the marks, as needed.
\end{proof}

%% file: grow-assembly.tex
\section{Matching the ordinary factors}\label{grow:assembly}

We now prove Theorem~\ref{thm:growing}. We use all the admissible
choices at one root edge. For each of them we will obtain a
polynomial in the responses that vanishes for that choice on the
right of \eqref{grow:placed} and is nonzero at the actual inclusion
on the left. The question is whether the sum of the costs fits the
order bound. We first remove the comparisons of cost $o(N)$ and
then show that the remaining ones can share a single experiment.

\subsection{The component and the choices}\label{grow:components}

We first reduce to a smallest component without the required factor.
Suppose the theorem fails for a fixed degree bound $D$, which we
may take to be at least two. There is then a sequence of counterexamples
with $m\to\infty$ and $K=N/m\to\infty$. The singleton forces $K$ to
be an integer. Divide the twin multiplicities of both graphs by
the gcd for $G$ using Lemma~\ref{lem:gcd}. This divides both
orders by at most $D$, preserves the ratio and gives counterexamples
passing at least through the new order of the dividend. Continue
to use the same notation. In particular $G$ has no uniform factor
and neither does $A=\widehat G$.

By Section~\ref{grow:ordered} every component with an edge in
$\widehat H$ has $A$ as an ordered factor. Every bipartite
component with an edge in $H$ is an ordinary product by $G$.
Remove every component of $H$ isomorphic to a product by $G$
and set aside the isolates. Denote by $H_0$ the remaining graph.
Passing all connected simple tests with an edge through the original
budget $N$ is preserved by subtraction, also when the denominator
is zero. If $H_0$ were empty, the number of isolates would be a
multiple of $m$, and taking the disjoint union of the complementary
factors with the appropriate number of isolates would prove the
theorem. In particular we may use Theorem~\ref{thm:signed} and
\eqref{grow:placed} with $H_0$ and the same budget $N$.

Choose a smallest component $Y$ of $H_0$. It is nonbipartite and
$Y\to G$. For a loopless $Y$ the latter follows by testing $Y$
itself. If $Y$ has a loop, testing the clique on $m+1$ vertices
forces a loop in $G$, so a constant map works. Fix a root edge in
$\widehat Y$. Use the subgraph $J$ from
Corollary~\ref{grow:universal}, with $n=N$, and its presentations
\begin{equation}\label{grow:choicesplit}
                       \widehat Y\cong A\times B_i .
\end{equation}
The number of choices is bounded in terms of $D$. The order of $J$
and the diameters of $\widehat Y$ and $\widehat G$ are
$O_D(m+K)=o(N)$. In the experiments choose each path length as small
as possible subject to its parity and the diameter requirements of
Section~\ref{grow:average}. Thus a bounded number of attachment
paths costs $o(N)$.

Fix prime coordinates of $\widehat Y$, treating uniform factors
separately. By Proposition~\ref{prop:factor} the first factor in
\eqref{grow:choicesplit} corresponds to a subset $I_i$ of its
nonuniform coordinates. The left root layer for this choice varies
exactly these coordinates and fixes every other class at its root
value. If the exchange of $Y$ does not preserve $I_i$, use the
square of the quadratic from Lemma~\ref{grow:rank}, costing four
paths. The square vanishes for this choice on the right
of \eqref{grow:placed} and is strictly positive at the inclusion
on the left. For all
remaining choices Lemma~\ref{lem:exchange} gives
\begin{equation}\label{grow:stablesplit}
                 Y=G'_i\times R_i,\qquad
                 \widehat{G'_i}\cong A,\qquad |R_i|\le K ,
\end{equation}
up to isomorphism. All uniform factors can be put in $R_i$.
No $G'_i$ is isomorphic to $G$, since $Y$ was retained in $H_0$.

In the rest of the proof we pass to subsequences as needed. The
number of nonuniform prime coordinates is bounded in terms of $D$.
Each contributes a factor at least two to the maximum degree on
at least one shore, and these maxima multiply on each shore.
We may therefore fix the numbers of choices and coordinates and
all their matching patterns. For any finite list of positive
parameters or ratios in the argument we may take limits in the
extended nonnegative reals. In particular we may make the
distinctions between bounded and divergent sizes, and between
comparable sizes and ratios tending to zero, simultaneously for
all choices.

\subsection{Tests on groups of coordinates}\label{grow:groups}

A discrepancy in a factor of order $o(m)$ is inexpensive to detect.
The useful groups of coordinates will be invariant under all ordered
automorphisms, so that one group can be observed independently of
the labels in a placement.

Give each nonuniform ordered prime of $A$ the size of its larger
shore. Group the bounded coordinates together. Group the divergent
ones according to whether the ratio of their sizes has a finite
positive limit. The groups are invariant under ordered automorphisms
and under the exchanges of $G$ and $G'_i$, since isomorphism and
reversal preserve the size measure. In particular the two shore
sizes of each group agree. The two shore sizes of each individual
prime differ by at most a factor $D$ by counting edges.

For an $i$ in \eqref{grow:stablesplit}, some group must give
nonisomorphic ordinary factors of $G$ and $G'_i$. Write these as
$X,X'$ and set
\[
           x=|X|=|X'|,\qquad G=X\times S,\qquad Y=X'\times R .
\]
Use $J_1$ for an empty product. There is an odd $h\ge3$ with
$C_h\to S,R$ and $h=O(K+m/x)$. Indeed $R$ is a product of $R_i$
and the factors of $G'_i$ outside this group. The latter together
have order $m/x$, as does $S$. A connected nonbipartite graph has
an odd closed walk of length at most its order, including a loop
as length one. In a product take the maximum of the required odd
lengths, padding shorter walks by backtracks.

By Lemmas~\ref{grow:cycle} and~\ref{grow:linear} the square of a
linear functional on this section separates the choice on the right
from the actual inclusion, at a total cost of
\[
                          O(xK+m+K).
\]
This is $o(N)$ when $x=o(m)$. In particular use it whenever the
bounded group disagrees. If there are at least two divergent groups,
each of them has order $o(m)$ because the other has divergent order.
In this case every choice has been handled at total cost $o(N)$.

It remains to consider a single divergent group in $A$. Denote its
ordinary reading in $G$ by $X$, of order $x\asymp m$, and the
bounded factor by $S$. For every choice not yet eliminated we have
\begin{equation}\label{grow:large}
       Y=X'_i\times S'_i\times R_i,\qquad
       \widehat{X'_i}\cong\widehat X,\qquad
       S'_i\cong S,\qquad X'_i\not\cong X .
\end{equation}
Let $P_i$ denote the subset of $I_i$ corresponding to $X'_i$.
The order $x$ is at most a constant times a fixed power of the
size $p$ of one representative prime in the divergent group,
since all its prime sizes are comparable to $p$.

\subsection{The common section}\label{grow:common}

We show that all remaining comparisons can be supported on a
single section, after possibly using a few more tests of total cost
$o(N)$. The issue arises when even the shortest odd closed walk in the
complement is long.

For every choice in \eqref{grow:large} let $h_i\ge3$ be the least
odd length with $C_{h_i}\to R_i,S$. If every $h_i=o(K)$, the
squared linear tests all cost $O(xh_i+m+K)=o(N)$ and we are done
with the choices. Otherwise take $i_0$ with $h_{i_0}\asymp K$.
Since $S$ has bounded order, $R_{i_0}$ has odd girth $\asymp K$
and order at most $K$.

In $\widehat{R_{i_0}}$ some nonuniform prime coordinate $U$ has
diameter $\Omega(K)$. Indeed a left vertex and its right lift have
distance at least the odd girth. An opposite-shore distance in a
product is the maximum of the projected distances, by backtracking
to equalize their lengths. Uniform coordinates contribute distance
one. Both shore sizes of $U$ are therefore $\Omega(K)$, so every
other coordinate of $\widehat{R_{i_0}}$ is bounded. In particular
$U$ is fixed by the exchange of $Y$, which preserves this
complement. The ordinary factor from $U$ has odd girth
$\asymp K$, since all the other factors of $R_{i_0}$ together
have bounded order. The entire list of divergent coordinates of
$\widehat Y$ is consequently
\begin{equation}\label{grow:allcoordinates}
                         P_{i_0}\cup\{U\}.
\end{equation}

If all $P_i$ in \eqref{grow:large} equal $P_{i_0}$ we already
have the common section. Otherwise, by their common cardinality,
some $P_i$ includes $U$. This forces $p\asymp K$. Every coordinate
in \eqref{grow:allcoordinates} now has diameter $O(K)$, and
$\log(2x)=O(\log(2K))$. The diameters of both $\widehat G$ and
$\widehat Y$ are $O(K)$ by the maximum rule for opposite shores,
using at most one more edge for equal shores.

In this latter case first treat \emph{every} choice in
\eqref{grow:large} for which $X'_i$ has odd girth $g_i=\Omega(K)$.
Use the square of the polynomial in Lemma~\ref{grow:highgirth}.
There are $O_D(x\log(2x)/g_i)$ path copies, each of length $O(K)$
on our subsequence. Since $x\le m$ and $N=mK$, their total cost on
this subsequence is $O(x\log(2K))=o(N)$. This eliminates every choice with
$U\in P_i$, since an odd closed walk projects to the factor from
$U$. We use this comparison before making any eliminations on
the basis of a short odd walk in $R_i$. After passing to a
subsequence, every reading still under consideration in this
case has odd girth $o(K)$.

Thus if any choices remain, their sets $P_i$ are one and the same
set $P_*$. The actual ordinary reading $X'$ on $P_*$ is the
same up to isomorphism for all of them. It is the restriction
of a single exchange of $\widehat Y$ to a fixed set of coordinates.
The section of the root layer is also the same set of classes in
the source, since every other coordinate is fixed at its root
value. Fix its class names once. In every remaining right placement
the varying first-factor classes are those of $\widehat X$ up to
an ordered class isomorphism. Indeed the whole root layers have
the identification in Corollary~\ref{grow:universal}, and the
divergent group is invariant within $A$. We may consequently use
the same functional \eqref{grow:Lambda} for all these choices.

\subsection{The size of the remaining test}\label{grow:lastcost}

We first handle the case where two copies of the final comparison
fit. This will isolate the one situation where we need a sign
without squaring.

If a common section is left, write $Y=X'\times R$ for this section.
Take the smallest odd $h\ge3$ with $C_h\to R,S$. The section
omits $U$, so $h\asymp K$. Since $S$ is bounded and $R$ has
divergent odd girth, eventually $h\le |R|$. In particular
\[
                          xh\le |Y|.
\]
Apply Lemma~\ref{grow:linear} with the strict saving of
Lemma~\ref{grow:cycle}. The order cost for one copy, including
the two attachment paths, is at most
\begin{equation}\label{grow:finalcost}
                      (1-\eta_D)|Y|+o(N).
\end{equation}
Its linear value at the inclusion is nonzero and it vanishes for
every remaining choice on the right.

If $|Y|\le N/2$, use two copies for the square of this functional.
Together with the other squares and $(1+D)|J|$ for the old graph
and its degree requirements, the total is at most
$(1-\eta_D/2)N$ for large orders. If no common section is left,
just the previous squares suffice, regardless of component size.
In either case we may apply the product of functionals to
\eqref{grow:placed} for $H_0$, as in Section~\ref{grow:average}.
Every term on the right is zero. Every term on the left is
nonnegative, and the actual inclusion gives a positive term.
This is impossible. In particular a subsequence with more than
one component of $H_0$ is impossible, by the choice of a smallest
component.

\Needspace{32\baselineskip}
\subsection{The sign in the last component}\label{grow:sign}

We are left with $H_0=Y$ and one common section. Squaring the
last functional would remove any sign issue, but it would require
two copies of a test that can occupy most of $N$. Use just one
copy of the final comparison, leaving all earlier squares in place.
By \eqref{grow:finalcost} the total again fits through
$(1-\eta_D/2)N$ and the right side is zero. To control the sign
on the left we use the fact that its target is now known completely.

Fix a remaining choice $j$ and its actual presentation
\[
          \widehat Y\cong A\times B_j,\qquad
          Y\cong X'\times S'_j\times R_j,\qquad S'_j\cong S.
\]
Compose any left placement of $J$ with this ordered identification.
The result is a placement in a product with first factor $A$,
so it induces one of the admissible choices $i$ of the source.
It need not induce $j$. For $i$ the first-coordinate identification
of the full root layers is nevertheless prescribed up to an ordered
automorphism on classes. Thus in experiments allocated to $i$ the
actual target responses are those of the corresponding section
of $X'\times S'_j$, up to ordered labels and a nonnegative scalar
per experiment.

The distinction between $i$ and $j$ matters for the sign. We chose
$j$ once to describe the target. Each placement chooses its own
$i$, and we must check even the choices already ruled out on the
right. We go through the reasons for exclusion.

\begin{itemize}
\item If $i$ was excluded because exchange crossed the two
coordinate sets, its quadratic test is zero here too. The full
target section is a genuine ordinary reading of $A$.
\item If $i$ was excluded by a disagreement of the bounded group,
its linear test is zero at the actual bounded reading $S'_j\cong S$.
\item If $i$ was excluded by the large odd girth comparison, that
polynomial is also zero. This case was used only when there were
different sections in Section~\ref{grow:common}. Then $X'$ has
odd girth $o(K)$ whereas the tested reading had girth $\Omega(K)$.
They are nonisomorphic.
\end{itemize}

No other earlier exclusions occur in a case reaching this final
comparison. Hence on every left placement still contributing,
$i$ uses the common section. The final matrix is the response
in $X'$ up to ordered labels and a nonnegative scalar. Its linear
value has a fixed sign by \eqref{grow:openvalues}
and \eqref{grow:Lambda}. The inclusion gives a nonzero value and
every earlier square is strictly positive there. The left sum
cannot vanish. This contradiction proves
Theorem~\ref{thm:growing}.\qed

%% file: reg.tex
\part{Regular divisors at bounded ratios}
\label{reg:part}

\section{Bounding the number of types}
\label{reg:transport}

We prove Theorem~\ref{thm:ratio}. Fix a degree bound $D$ and a bound $L$
on $N/m$. As in Section~\ref{sec:capacity}, put $\alpha=D/(D+1)$.
The graph $G$ is simple, connected, nonbipartite and regular
of degree $d$. In particular $d\ge 2$. Suppose the tests through order
$N$ pass. Both $N$ and $m$ may be taken sufficiently large in terms of
$D,L$.

We factor collections of components of $H$ in succession.
First we bound the number of types in $H$, so that testing a type at
one position takes a bounded number of extra vertices. We then count
injections using colors from $G$. Each coloring contributes a signed
sum. Without assuming positivity we show that the type at a position
determines the number of places available there for neighbors of
each color and type.
This will let us reconstruct a whole component from a test that omits a
small set of its vertices. The last step compares even closed walks to
choose consistent labels in the second coordinate of the product.

\subsection{Reductions and the ordered comparison}
\label{reg:reductions}

The following reductions will continue to apply after removing components.
The one-vertex test gives $m\mid N$, and $K_N$ excludes loops in $H$
since $N>D+1$. An edgeless $H$ is a product with an edgeless graph.
We assume that $H$ has an edge.

Twins are vertices with identical neighborhoods. By the common divisor
reduction in Lemma~\ref{lem:gcd}, we may divide all twin multiplicities
of both graphs by the gcd $g$ of those in $G$. This includes the
isolates in $H$, which form one twin class if present. The reduced pair
inherits the tests through the reduced dividend order. The reduced
divisor is still simple, connected, nonbipartite and regular, and a
product lifts by restoring $J_g$ in the first factor. Since $g\le D$,
both orders are still large. We keep the original notation for the
reduced graphs and parameters.

Write $\Gamma$ for the graph of twin classes in $G$, with inherited
adjacency. We call its vertices \emph{colors} and denote their sizes
in $G$ by $t_a$. Then
\begin{equation}\label{reg:twins}
       \gcd_a t_a=1,\qquad
       \sum_{a\sim b} t_a=d\quad(b\in V(\Gamma)).
\end{equation}
The graph $\Gamma$ is simple, connected and nonbipartite. Each color has
at least two neighboring colors. Indeed if $b$ had only neighbor $a$,
then $t_a=d$ and every neighbor of $a$ would have only neighbor $a$,
contradicting nonbipartiteness.

Use the ordered double covers $A=\widehat G$ and $Z=\widehat H$.
Theorem~\ref{thm:signed} gives rational weights $w_B$ with
\begin{equation}\label{reg:signed}
  h_Z(T)=\sum_B w_B h_{A\times B}(T)
   \qquad\left(|T|\le N-C_DN^\alpha\right)
\end{equation}
on connected ordered bipartite tests with an edge. Every product in
the sum has maximum degree at most $D$.

We use~\eqref{grow:placed} with the empty list of experiments.
A connected induced subgraph of $Z$ with an edge and at most
$(N-C_DN^\alpha)/(D+1)$ vertices has an induced injective placement
in some $A\times B$ preserving degrees at any specified positions.
Indeed at most $D$ leaves per vertex suffice to interpolate degrees.
The inclusion into $Z$ contributes on the left, so some placement
exists on the right, whatever the signs. At a position whose entire
neighborhood in $Z$ was included, this placement displays the entire
neighborhood in the product.

Already a single edge gives a useful consequence. Every positive degree
in $H$ occurs at an endpoint of an edge in $Z$, hence occurs also
in some $A\times B$. There it is $d$ times a degree in $B$ by
regularity of $A$. In particular $W=\Delta_H/d$ is an integer.

\subsection{Implications between pairs}
\label{reg:implication}

Start with one type on the active vertices, those of positive degree.
In each round refine the types using the numbers of neighbors of each
current type, retaining the old type as well. The final partition is
equitable, meaning that these counts depend only on the type of the
vertex. We will bound its size by finding short certificates that
certain pairs cannot agree in their second coordinate.

\begin{proposition}\label{reg:typebound}
The number $M$ of final types on the active vertices of $H$ satisfies
$\log M=O_D(N/m)$.
\end{proposition}

Consider any ordered graph of degree at most $D$. We use pairs $x,y$
of distinct vertices on one shore with a common neighbor. In a product
$A\times B$ call such a pair horizontal if its second coordinates are
equal or twins. A horizontal pair has equal degrees since $A$ is regular.

For a pair $x,y$ put $T=N(x)\cap N(y)$. On the full twin classes
inside $N(x)$, with sizes $w_a$, form the overlap graph from the
proof of Proposition~\ref{prop:factor}. For clarity, join distinct
classes $a,b$ when $\rho(a,b)>\rho(a,c)\rho(c,b)$ for every other
class $c$ in this list. The scores use full neighborhoods in the
ambient graph. They are all positive since $x$ is common.
In a product this list is a Cartesian product of the two neighborhood
lists, since all the neighborhoods are nonempty rectangles. Thus
the graph is connected and obeys the Cartesian product rule proved
there. In particular each of its edges changes just one coordinate.

Solve for numbers $p_a$ on the classes in $N(x)$ with
\begin{equation}\label{reg:potential}
    \sum_{b\sim a}\frac{w_b}{w_a+w_b}(p_a-p_b)
       ={\bf1}_{a\subseteq T}-\frac{|T|}{\deg(x)} .
\end{equation}
Multiplying by $w_a$ gives a symmetric weighted Laplacian with edge
weights $w_aw_b/(w_a+w_b)$ and a right side of sum zero. Its quadratic
form is the sum of the weighted squared differences on edges. Thus its
kernel consists of constants, so a solution exists and the differences
are unique.

Say that $x,y$ \emph{imply} every pair of actual vertices across an edge
$ab$ for which $p_a\ne p_b$. Include also the implications obtained in
$N(y)$ by interchanging $x,y$. The rule has two properties.
\begin{enumerate}
\item In a product a horizontal pair implies only horizontal pairs.
Indeed the second-coordinate neighborhoods at $x,y$ agree. The right
side of~\eqref{reg:potential} then depends only on the first coordinate.
Lift a solution for the first factor to be constant in the second,
using the zero solution if the first coordinates agree. The ratios
on first-coordinate edges are unchanged because the weight from the
second coordinate cancels. This solves the system, so every edge with
nonzero difference changes only the first coordinate.
\item Suppose a partition of the opposite shore groups twins and puts
together the endpoints of every implied pair. For each part $U$ sum
\eqref{reg:potential} after multiplying by $w_a$ over classes in $U$.
The internal terms cancel and every crossing difference vanishes. At
the two ends this gives
\[
 |U\cap T|
   =\frac{|T|}{\deg(x)}|U\cap N(x)|
   =\frac{|T|}{\deg(y)}|U\cap N(y)|.
\]
If $x,y$ have equal degree then their counts into every part agree.
\end{enumerate}

In $Z$ an implication can be certified at a cost of $O_D(1)$ vertices
in the placement argument for~\eqref{reg:signed}. Include $x,y$, both neighbor sets and all
neighbors of their members, preserving degrees at $x,y$ and their
neighbors. This preserves the classes and their weights, since every
twin of a displayed neighbor must also be a neighbor of the same center.
It also preserves the scores and the system~\eqref{reg:potential}.
The same inspection certifies a difference of degrees. A chain of
implications costs $O_D(1)$ per step by taking the induced union of
these subgraphs.

\subsection{Charging the boundaries of parts}

We now compare the cost of the certificates with the number of vertices
needed for a full copy of one shore of $A$.
\begin{proof}[Proof of Proposition~\ref{reg:typebound}]
For every pair $e$ as above in $Z$ let $\ell(e)$ be one plus the least
number of implications needed to reach a pair of unequal degrees, or
infinity if none is reachable. A twin pair has infinite length since
its right side in~\eqref{reg:potential} is zero. On each active shore
take the connected components using pairs with $\ell(e)>t$ as edges,
for $t=0,1,\ldots$. Denote the partitions by $\mathcal P_t$.

These partitions refine the types after $t$ rounds. Indeed they are
nested, and for $t\ge1$ a retained pair has equal degrees and implies
only pairs of length greater than $t-1$. The second property above
gives equal counts into every opposite $\mathcal P_{t-1}$ part, proving
the assertion inductively. Each shore of the cover has the ordinary
refinement colors of $H$. Thus the number $m_t$ of left parts satisfies
$m_t\ge\min(1+t,M)$, since each strict round increases the number.

For a left part $U$, let $\partial U$ consist of pairs crossing out of
$U$ with a common neighbor. Include $U$, its neighbors and their
neighbors, prescribing degrees on $U$ and its neighbors. This subgraph
is connected by the definition of the parts. For each $e\in\partial U$
append a shortest chain certifying its finite length. Including the
degree tests, the induced union costs at most
\[
                  C'_D\Bigl(|U|+\sum_{e\in\partial U}\ell(e)\Bigr).
\]
If this fits~\eqref{reg:signed}, an induced injective placement exists
in a product. No crossing pair is horizontal, since that would imply
a horizontal pair of unequal degrees. From the image $(a,b)$ of any
vertex of $U$, every two-step move in $A$ from $a$ to $a'$ gives a
two-step move to $(a',b)$ by using any neighbor of $b$. The prescribed
degrees ensure that both steps are displayed. The endpoint must be
the image of a vertex in $U$ by the crossing exclusion. Iteration
reaches all $m$ left vertices of $A$ at the same $b$ because $A$ is
connected. Hence $|U|\ge m$.

If the cost does not fit, it already exceeds $N/2$ for large $N$.
In both cases $|U|+\sum_{\partial U}\ell(e)\ge c_Dm$ for some $c_D>0$.
Let $a_j$ count left pairs of length $j$. There are at most $ND^2$
pairs in total by counting two-step walks. Summing over the parts gives
\[
                 c_Dm\,m_t\le N+2\sum_{j=1}^t j a_j .
\]
Divide by $t^2$ and sum for $1\le t<M$. Since
$\sum_{t\ge j}t^{-2}\le 2/j$, the right side contributes $O_D(N)$.
The lower bound on $m_t$ proves the assertion.
\end{proof}

\input{reg-local}
\input{reg-types}
\input{reg-stars}
\input{reg-product}

%% file: reg-local.tex
\section{Types, colors and the places for neighbors}
\label{reg:typed}

We now combine the bound on types with the local rule of
Section~\ref{sec:capacity}.
A color records a vertex of $\Gamma$ assigned to a position of the test.
A type is a condition on its image in $H$. Keeping these two labels
separate will allow us to prove that a prescribed type fixes the exact
capacity of every neighboring color.

\subsection{The colored quotient}\label{reg:local}

The ordered products in~\eqref{reg:signed} control the types of $H$.
To recognize an ordinary product we must also use tests with odd cycles.
We will keep one coloring of such a test throughout a series of
comparisons. Our first goal is to bound the number of distinct
neighbors allowed in each color, without a counting interpretation
of the signed entries for a single coloring.

For a simple graph $U$ with a coloring $f\colon U\to\Gamma$, define
\begin{equation}\label{reg:q}
       q_f(U)=\left(\prod_{v\in V(U)}t_{f(v)}\right)
                    \frac{h_H(U)}{h_G(U)} .
\end{equation}
The homomorphism counts here are unrestricted. Choosing a representative
of each color shows $h_G(U)>0$. The prefactors sum to $h_G(U)$ over
the colorings, since a map to $\Gamma$ lifts by choosing a representative
independently at each position. We allow disconnected tests, using
multiplication on components.

For a nonempty list $S$ of positions of color $b$, a group of length $k$
adds $k$ new common neighbors of $S$, all of one color $a\sim b$, with
no other edges. For a fixed map of $U$ to a target, the base of this
group is the number of common neighbors of the images of $S$. The
factor in the count is the $k$th power of the base, with $0^0=1$.
For the quotient the new prefactor contributes $t_a^k$.

For example, if $H=G\times Q$ and $U$ is colorable, then
$q_f(U)=(\prod_v t_{f(v)})h_Q(U)$. At a position mapped to $z$
in $Q$, there are $t_a\deg_Q(z)$ choices for a leaf of a compatible
color $a$.
Requiring $r$ such leaves to be distinct gives the falling factorial
of this number. Our task is to recover the resulting vanishing for
too many leaves even without knowing a factor $Q$, and when the
neighbors can carry arbitrary further edges.

Throughout the local arguments the initial test will have order at most
\begin{equation}\label{reg:slack}
                    N-C_{\mathrm{loc}}N^\alpha .
\end{equation}
We allow any fixed number of further vertices depending on $D,L$ and
on a fixed size of test to be specified later. The constant
$C_{\mathrm{loc}}$ is taken large enough for these choices. Extra edges between existing
positions cost no vertices.

\begin{corollary}\label{reg:capacity}
Let $x_1,\ldots,x_r$ be distinct neighbors of $v$, all of color $a$,
where $1\le r\le D+1$. For each partition $\pi$ of this list let
$f_\pi$ be the inherited coloring on $U/\pi$. In
\begin{equation}\label{reg:inversion}
                  \sum_\pi\mu(\pi)\,q_{f_\pi}(U/\pi)
\end{equation}
measure the degree at $v$ by adding leaves of color $a$.
Only bases $r,\ldots,Wt_a$ can occur.
\end{corollary}
\begin{proof}
Put $b=f(v)$. Choose one representative of each color in $G$.
This gives a collapse to the edge of representatives of $b,a$,
and the listed neighbors are independent since $\Gamma$ is simple.
Use the one-edge setting of Proposition~\ref{prop:capacity} with
$\lambda_0=t_b$ and $\lambda_1=t_a$. Each merged block contributes
$t_a$ once. All unmarked vertices in~\eqref{reg:q} give the same
constant factor for every partition and every leaf count.
Thus~\eqref{cap:conclusion} applies with $B_1=Wt_a$.
\end{proof}

The distinction between the two settings matters here. An arbitrary
colored test can contain odd cycles and need only admit the collapse
given by its coloring. At the one-group step regularity makes $t_a$
itself a denominator base for the temporary list. This is precisely
the factor supplied by the new color at each position. The
tripartite example at the end of Section~\ref{sec:capacity}
illustrates what would go wrong if an identified pair kept both
weights.

%% file: reg-types.tex
\subsection{Neighbor counts with types}

Use the final types of Proposition~\ref{reg:typebound}. Write
\[
 c_{ij}=|N_H(x)\cap\{\text{vertices of type }j\}|,\qquad
 D_i=\sum_j c_{ij}=d k_i
\]
when $x$ has type $i$. These integers are independent of $x$ and $k_i$
is a positive integer by the degree comparison above.

A type predicate on an active vertex of $H$ is a rational linear
combination of counts of rooted trees with the root pinned there.
This uses Dvo\v r\'ak's interpolation for counting predicates
\cite[Observation~4 and Lemma~5]{dvorak}. Here we can use the degree bound to control
the orders directly. Start with the constant one. From the predicates at one
round, attach an edge and sum at its far end to count the neighbors
of each current type. Interpolate these counts on $0,\ldots,D$,
multiply by the predicate of the old type and take the required
linear combinations. Products at a root are obtained by gluing
disjoint copies there. There are at most $M$ rounds, so the orders
of these trees are bounded in terms of $D,L$.

We may restrict the numerator in~\eqref{reg:q} to maps with specified
types at a bounded number of positions incident with edges. For a tree
with $s$ extra vertices at a root, extend the coloring to the new
vertices in any way respecting $\Gamma$. Its denominator multiplier
is $d^s$ by regularity.
Thus to add the tree in the numerator alone, multiply the decorated
quotient by $d^s$ divided by the product of the new color sizes.
This correction is unchanged after any identifications of the old
positions within colors. Copies of decorations remain separate
even if roots coincide. Contradictory prescriptions then contribute
zero.

With type $i$ at $v$, adding an unrestricted leaf of color $a\sim f(v)$
multiplies the restricted quotient by $t_a k_i$. If the new leaf must
have type $j$, the multiplier is $t_ac_{ij}/d$. These facts follow by
counting the choices in each target. In particular with type $i$ at $v$
the degree base for color $a$ is
\begin{equation}\label{reg:places}
                           b=t_a k_i .
\end{equation}
Corollary~\ref{reg:capacity} holds under all the indicated type
prescriptions. Apply it separately to the decorated terms, retaining
the degree base at $v$, and take their linear combination. Since only
base $b$ survives, requiring more than $b$ named neighbors of color $a$
to be distinct gives zero. It suffices to do this for $b+1\le D+1$,
expanding all other forbidden equalities first. If two selected positions
have already been identified the remaining sum cancels on that pair.

\begin{lemma}\label{reg:typedplaces}
Suppose $v$ has prescribed type $i$. Choose a bounded list of neighbors
of color $a$ and prescribe a type on each. Require distinctness on this
list by~\eqref{reg:inversion}, allowing a bounded number of further
type prescriptions. If the resulting value is nonzero, the number on
the list of each type $j$ is at most $t_a c_{ij}/d$, and all these
bounds are integers. Moreover $d\mid c_{ij}$ for every $i,j$.
\end{lemma}
\begin{proof}
If the list has length $r$, then $r\le b$ by~\eqref{reg:places}.
Append a fresh leaf of color $a$ at $v$, distinct from those $r$.
This multiplies the value by $b-r$. Indeed the unrestricted leaf
gives $b$, and each single coincidence gives the old value once,
with the factor for the fresh position dropped at the merger.
Two required coincidences give zero since an old forbidden equality
then cancels in pairs.

Repeat until $b$ positions are named. Each multiplier was positive.
Prescribe types on the appended positions keeping some nonzero value
$A'$, possible since summing over types recovers the unrestricted
value. Let $m_j$ count positions of type $j$ on the resulting list.
Append one more leaf of type $j$ with the same distinctness condition.
The value is zero by Corollary~\ref{reg:capacity}. Subtracting the
single coincidences from the unrestricted value gives
\[
                        0=(t_a c_{ij}/d-m_j)A' .
\]
This proves the assertion on the list.

Finally take a single edge with type $i$ prescribed at one end and
use the assertion there with the empty list. The value is positive,
and any $a$ can serve as the color of new leaves by choosing a neighbor
of $a$ as the color of the center. Thus $d\mid t_a c_{ij}$ for all
$a$. Use~\eqref{reg:twins}.
\end{proof}

\subsection{One coloring of an induced subgraph}
\label{reg:induced}

We next choose one coloring of a large graph on which all the local
capacity bounds must hold. The inversion within colors is related to
Dvo\v r\'ak's use of inversion within fibers
\cite[proof of Theorem~13]{dvorak}. Here we sum over possible colorings and
work with signed contributions.

Fix a graph $U$ with an edge in each component and a coloring $f$.
Call two positions compatible when their colors are adjacent in $\Gamma$. In~\eqref{reg:q} impose distinctness within
each color by inclusion-exclusion on pairs, merging positions and
using the prefactor on the merged graph. For every compatible nonedge
impose absence by inclusion-exclusion on adding edges. Denote the
resulting signed value by $A(U,f)$, with any type restrictions
indicated separately. Before prescribing types,
\begin{equation}\label{reg:ind}
                \operatorname{indinj}_H(U)
                      =\sum_{f:U\to\Gamma} A(U,f),
\end{equation}
where the left side counts induced injections.
Indeed expand the nonedges and equalities in the ordinary count.
A quotient with a loop gives zero since $H$ is simple, and a loopless
quotient with no map to $G$ gives zero by the passing hypothesis,
applied componentwise. On every remaining quotient sum the color
prefactors as in~\eqref{reg:q}. A coloring pulls back to one on $U$
precisely respecting the identifications and the added edges, giving
\eqref{reg:ind}.

We record the rules for using a nonzero signed value in a bounded
extension of this graph.
\begin{enumerate}
\item Prescribe types on any bounded list of positions, or specify
presence or absence of all compatible edges involving a new position,
by branching over the alternatives. Their values sum to the original
one, so at least one branch is nonzero. Imposing a required edge again
has no effect. Requiring a forbidden edge gives zero by cancellation.
\item With type $i$ at $v$, the number of specified neighbors of
color $a$ and type $j$ is at most $t_a c_{ij}/d$. Expand all conditions
except distinctness within the selected list first, then apply
Lemma~\ref{reg:typedplaces} on the identified graphs. Summing over
$a$ gives at most $c_{ij}$ neighbors of type $j$ by~\eqref{reg:twins}.
The total degree at a typed position is at most $D_i$. In particular
on any nonzero branch every position has degree at most $D$ even
before typing, by prescribing types on just a proposed list of $D+1$
neighbors and its center.
\item Suppose $v$ has type $i$ and $r$ neighbors of color $a$.
Adding a new neighbor of color $a$ distinct from all existing
positions of that color multiplies the value by $t_a k_i-r$.
As in Lemma~\ref{reg:typedplaces}, single coincidences with existing
neighbors give the old value. Coincidences with nonneighbors give
zero by the forbidden edge, and multiple coincidences cancel.
\end{enumerate}
We call a typed position \emph{saturated} when it has $t_a k_i$
neighbors of each color $a\sim f(v)$. The rules allow us to saturate
any bounded list of positions, specifying the new incidences and
taking nonzero branches after each addition. Each addition needed
has positive multiplier, and a saturated position cannot gain a
further neighbor on a nonzero branch. Bounded degree allows this
operation also throughout any fixed-radius neighborhood.

\subsection{A comparison on saturated positions}
\label{reg:comparison}

The next observation turns the freedom to choose colors of new
positions into equalities between ordinary counts. It will be used
both for a single common neighbor and for short closed walks.

\begin{lemma}\label{reg:continuation}
Assume the displayed graph has nonzero signed value with distinctness
within colors and all compatible nonedges forbidden. Fix a nonempty set of positions
of a connected simple graph $T$ of bounded order at existing vertices,
possibly with repetitions. Give $T$ a coloring $\gamma$ in $\Gamma$
consistent at the fixed positions. Suppose the stars throughout
distance $|T|$ of the fixed vertices are saturated. Then the number
of extensions to maps into the displayed graph respecting $\gamma$,
divided by $\prod_{u\ {\rm free}}t_{\gamma(u)}$, is independent of
the coloring of the free positions. For a single new common neighbor
of a nonempty list, saturation of one member suffices.
\end{lemma}
\begin{proof}
Attach the test with just its required edges, leaving all new
positions unrestricted as to coincidences. Divide the resulting
signed value by the displayed product. Each old inclusion-exclusion
term is then independent of the free colors, since the uncolored
graphs for numerator and denominator and the old restrictions are
unchanged.

To evaluate the value before division, order the free positions so that
each has a preceding neighbor, starting from the fixed set. Split the
first new position into coincidences with individual existing vertices
of its color and the case of distinctness from them all. Multiple
coincidences cancel. The distinct case vanishes at the saturated
preceding neighbor by Corollary~\ref{reg:capacity}, even with the
remaining test present. Indeed the full list of its neighbors in the
specified color, together with the new position, exceeds the base
in~\eqref{reg:places}. A single coincidence replaces the position
by the corresponding existing vertex. Discard a branch immediately if a
required edge between assigned positions is absent, by forbidden-edge
cancellation. On a surviving branch the assigned paths from the fixed
set use displayed edges, so the next preceding neighbor is within
the saturated region. Iterate. Each surviving assignment contributes
the original value, giving that value times the number of extensions. The same proof for one new common neighbor uses only
one saturated preceding vertex.
\end{proof}

%% file: reg-stars.tex
\section{Recovering an entire component}
\label{reg:restore}

We need a coloring of a whole component even when that component
is larger than the limit in~\eqref{reg:slack}. We will delete some
well-separated vertices, use~\eqref{reg:ind} once on what remains,
and prove that every local restoration with nonzero signed value
must restore exactly the deleted stars.

\subsection{Choice of component and deletion set}
\label{reg:block}

The matrix $C=(c_{ij})$ of neighbor counts has symmetric support.
Call the connected components of this support \emph{blocks}.
On each block choose positive weights $p_i$ with
\begin{equation}\label{reg:perron}
                        \sum_j c_{ij} p_j=\lambda p_i ,
\end{equation}
where $\lambda$ is the largest eigenvalue of that block. Indeed,
if $n_i$ is the size of type $i$, the matrix with entries
$\sqrt{n_i/n_j}\,c_{ij}$ is symmetric by counting edges. A unit
vector maximizing its quadratic form can be taken nonnegative.
The eigenvector equation and connectedness give strict positivity.
Dividing its entries by $\sqrt{n_i}$ gives~\eqref{reg:perron}.
Use one fixed choice of scale per block.

Throughout this section assume $\Delta_H>d$.
Let $\lambda_*$ be the largest of the block eigenvalues.
Then $\lambda_*>d$. On a block containing a type of degree greater
than $d$, the Rayleigh quotient on the vector with entries
$\sqrt{n_i}$ is the average degree on the block, which exceeds $d$.
Choose one maximizing block and write $H_*$ for all components
with types in this block. Every component $Y$ of $H_*$ contains
every type in the block, since each positive $c_{ij}$ permits a
step from type $i$ to type $j$. For $v\in Y$ let $\tau(v)$ denote
its actual type.

\begin{proposition}\label{reg:restored}
Fix a positive integer $l$. For all sufficiently large $N$ in terms
of $D,L,l$, every component $Y$ of $H_*$ has a coloring
$f\colon Y\to\Gamma$ with the following properties.
\begin{enumerate}
\item For every $v\in Y$ and $a\sim f(v)$,
\begin{equation}\label{reg:full}
                 |N_Y(v)\cap f^{-1}(a)|=t_a k_{\tau(v)} .
\end{equation}
\item For any connected simple $T$ of order at most $l$ with a
nonempty set of positions fixed at prescribed vertices of $Y$,
the comparison of Lemma~\ref{reg:continuation} holds in $Y$ with
this coloring. The prescribed vertices need not be distinct.
\end{enumerate}
\end{proposition}

Choose a type $i_0$ minimizing $p_i$ in the block. No vertex of this
type has a neighbor of degree $d$. Indeed such a neighboring type
$j$ would satisfy $c_{j i_0}=d$ by Lemma~\ref{reg:typedplaces}, so
$\lambda_* p_j=d p_{i_0}$ would contradict minimality.

Let $F=Y-S$. If $Y$ fits~\eqref{reg:slack}, take $S=\varnothing$.
Otherwise take $\lceil C_{\mathrm{loc}} N^\alpha\rceil$ vertices of type $i_0$
at pairwise distances greater than ten in $Y$, with the constant
in~\eqref{reg:slack}. This is possible for large $N$.
Indeed each type in the block occurs at least
$|Y|/(M D^{M-1})$ times in $Y$, by starting from a most frequent
type and counting edges along paths of types. Here $M$ is bounded
in terms of $D,L$, and each selection excludes a bounded ball.

Thus $F$ fits~\eqref{reg:slack}. Each surviving vertex loses at most
one neighbor, and any vertex losing one had degree at least $2d$.
In particular $F$ has no isolates. For $x\in S$ put
\[
               P_x=N_Y(x),\qquad r_0=|P_x|=d k_{i_0}.
\]
The sets $P_x$ are disjoint, and the endpoints of any path in $F$
of length at most eight between members of their union belong to the
same $P_x$. Call the vertices of $F$ old. Choose a coloring $f$ of $F$
with $A(F,f)\ne0$ by~\eqref{reg:ind}, using the inclusion of $F$ in $H$.

\subsection{Forcing the actual types}
\label{reg:force}

The type predicates used in a signed value might a priori describe
different types from the ones in this inclusion. A local comparison of
the positive weights rules this out. We will not require simultaneous
type predicates on all of $F$.

\begin{lemma}\label{reg:true}
In any bounded extension retaining the old edges, old forbidden
compatible edges and old distinctness conditions, prescribing the
actual types on any bounded list of old positions leaves the signed
value unchanged.
\end{lemma}
\begin{proof}
It suffices to exclude a nonzero branch with a wrong prescribed
type at one old position. Extend such a branch to assign types
$\eta(v)$ on a ball in $F$ about that position, retaining a nonzero
value. We take radius $M^2+2+M$, which has bounded cost.
At every interior $v$, the assigned counts of its old neighbors
of type $j$ are at most $c_{\eta(v),j}$ by the rules in
Section~\ref{reg:induced}.

Put $R(v)=p_{\eta(v)}/p_{\tau(v)}$. There are at most $M^2$ possible
values. Suppose an interior $v$ has no old neighbor with smaller
ratio. Consider the two multisets
\[
 \mathcal L_v=\{R(v)p_j\ \text{with multiplicity }c_{\tau(v),j}\},
 \qquad
 \mathcal U_v=\{p_j\ \text{with multiplicity }c_{\eta(v),j}\}.
\]
The entries of $\mathcal L_v$ corresponding to surviving neighbors
can be matched to at least as large entries of $\mathcal U_v$ by the
assigned labels. At most one entry was omitted. For every real threshold
the count above it in $\mathcal L_v$ therefore exceeds the count in
$\mathcal U_v$ by at most one. Both counts are multiples of $d\ge2$
by Lemma~\ref{reg:typedplaces}, so the former never exceeds the latter.
Sorting in decreasing order now matches the complete first multiset
into the second with weak increase.

On the other hand~\eqref{reg:perron} gives
\[
               \sum\mathcal L_v
                 = R(v)\lambda_*p_{\tau(v)}
                 = \lambda_*p_{\eta(v)}
                 \ \ge\ \sum\mathcal U_v .
\]
All weights are positive. Thus the multisets agree, in particular
$D_{\tau(v)}=D_{\eta(v)}$. The original matching on the surviving
neighbors also has no strict increase. An omitted entry, if any,
was a minimum of $\mathcal L_v$, so the sum of the survivors is at
least the sum of any equally large submultiset of $\mathcal U_v$.
Consequently every surviving neighbor of $v$ has ratio $R(v)$.

It follows that any interior vertex of wrong degree has a neighbor
of strictly smaller ratio. At that neighbor a larger ratio is present,
so the same conclusion forces a further strict decrease. This process
cannot take $M^2$ steps. The radius chosen therefore proves equality
of assigned and actual degrees throughout the inner ball of radius $M$.

It remains to recover the types from these degrees. At an interior
vertex of this smaller ball suppose all surviving neighbors agree in
the assigned and actual refinement colors of the preceding round.
Each final type determines its color at that round. Group the two
complete neighbor rows for the actual and assigned types by these
colors. They have equal totals, consist of multiples of $d$ and
dominate the same observed vector of counts, with at most one entry
missing in total. Hence they agree coordinatewise. Together with
agreement at the vertex itself in the preceding round, this proves
agreement in the next round. Starting with one color and shrinking
the ball by one each time proves the claim at its center, since
refinement stabilizes within $M$ rounds.
\end{proof}

All old stars outside $\bigcup_{x\in S}P_x$ are therefore full whenever
typed. Each $v\in P_x$ lacks precisely one neighbor. Its color, say
$a(v)$, is determined by the capacities~\eqref{reg:places} and the
old neighbors. Its type must be $i_0$ by the full row of neighbor
counts at $v$ and the actual types of the old neighbors. These
conclusions hold for every new neighbor of an old vertex on any
nonzero branch, by typing just the necessary positions.

\subsection{The neighbors of a new vertex}
\label{reg:boundary}

Fix $v\in P_x$. Append a neighbor $z$ of color $a(v)$ distinct from
all existing positions of that color. The value is unchanged by
the last rule in Section~\ref{reg:induced}. Choose a nonzero branch
on its incidences and complete the stars in a bounded neighborhood
of $z$, specifying all compatible incidences and the needed types.
For example, saturate through distance six by processing successive
distances. A processed vertex cannot acquire further neighbors.
This suffices to inspect the stars at $z$, its neighbors and their
neighbors, even when some vertices were themselves added during the
completion.

Call a new vertex touching an old one a boundary vertex. By
Lemma~\ref{reg:true} it has type $i_0$ and thus $r_0$ neighbors when
saturated. Its old neighbors have degree at least $2d$ when saturated,
and each has just one new neighbor. The next assertion shows that
one missing place determines a whole star.

\begin{lemma}\label{reg:boundaryclaim}
In this completion the neighbors of $z$ are precisely $P_x$.
\end{lemma}
\begin{proof}
We first describe an array at $z$ and the same array at any neighbor
that is itself a boundary vertex. Write $a$ for the color of the
center under consideration. Arrange its neighbors as entries in cells
of a rectangular array. A row is specified by the color $b\sim a$
of an entry. A column is specified by its entire set of neighbors of
color $a$, which includes the center. There are at least two rows
by~\eqref{reg:twins} and the observation following it. The row sums
are $t_b k_{i_0}$.

In each column the cell sizes are proportional to $t_b$ across the
rows, and every cell is nonempty. In particular, any two rows and two
columns give cell sizes of the form
\[
             \begin{pmatrix}t_b u&t_b u'\\ t_{b'}u&t_{b'}u'\end{pmatrix}
                 \qquad(u,u'>0),
\]
so the two diagonal products are equal even if $u,u'$ are fractional.
To prove proportionality, take the union of the sets defining the
columns. For each subset containing the center, compare
the numbers of common neighbors of colors $b\sim a$ by the last
assertion of Lemma~\ref{reg:continuation}. These numbers divided by
$t_b$ agree. Inverting on subsets gives the same assertion for each
exact set, hence for each column.

Call a row or column visible if it contains an old entry $u$.
Each visible row or column has a common old neighbor of all its entries.
\begin{itemize}
\item All entries of a row of color $b$ share the center of color $a$.
By Lemma~\ref{reg:continuation} they have a common neighbor of every
color $a'\sim b$. Choose $a'\ne a$. This neighbor is old since $u$
already has the center as its only new neighbor.
\item In a column the entries share the whole set of neighbors of
color $a$. Besides the center this contains at least
$2t_a-1\ge1$ old vertices by the degree of $u$ and saturation.
\end{itemize}
Thus at most one new entry occurs in a visible row or column, since
a common old neighbor has at most one new neighbor. Old entries there
are joined by paths of length two in $F$, so belong to one $P_y$.
If there is a new entry, it is itself a boundary vertex, and the common
old neighbor also belongs to this $P_y$. Indeed the latter is adjacent
to a new vertex and joined to $u$ by an edge in $F$.

When $d=2$, $G$ is a long odd cycle and $H$ is triangle-free by
the triangle test. No two members of a $P_y$ are adjacent, ruling out
any new entry in a visible row or column. Starting from the cell of
$v$ at $z$, positivity of all cell sizes then makes every row and
column visible, with all entries old and in $P_x$. This proves the
lemma for $d=2$.

Let $d\ge3$. At any of the boundary vertices under consideration,
join old entries when they share a row or a column. Each connected
component of old entries lies in a single $P_y$.

\emph{No singleton component.}
Suppose an old entry $u$ is a singleton. Its column contains $u$ and
at most one new entry. Thus there are exactly two rows, with one entry
each in this column, and their weights $t_b$ are equal. The row of
$u$ also has at most two entries, so there are at most two columns.
One column would give $r_0=2$, impossible. With two columns all four
cells have size one by proportionality. Hence $r_0=4$, $d=4$ and
$k_{i_0}=1$. The new entry in the column of $u$ is a boundary vertex
and thus has exactly $t_a$ neighbors of color $a$. The old entry $u$
has at least $2t_a$ such neighbors, contrary to the definition of a
column.

\emph{Connectedness.}
If there were two or more components of old entries, each visible row
would contain only new entries in every column used by any other
component. Since each visible row contains at most one new entry,
there are just two components and each uses only one column.
Interchanging rows and columns shows that each uses just one row.
The two cross cells in this rectangle have one entry each. By
proportionality the product of the two occupied diagonal cell sizes
is one, contrary to the exclusion of singletons.

\emph{Counting the remaining entries.}
Return to the array at $z$. All its old entries lie in $P_x$.
Call an entry hidden if neither its row nor its column contains an old
entry. If there are hidden entries, there is exactly one invisible
row and one invisible column, since each meets every visible part of
the opposite kind in at least one new entry. In the rectangle formed
with any cell containing an old entry, the two cross cells have
size one. Proportionality forces the hidden cell to have size one
as well. There is then one hidden entry and at least two visible
new entries.

Write $j$ for the number of new entries in visible rows or columns
and $h$ for the number hidden. Each of the $j$ vertices has an old
neighbor in $P_x$. Applying the preceding no-singleton and connectedness
arguments at that vertex gives at least two old neighbors in $P_x$.
These sets are disjoint across the $j$ vertices and disjoint from the
old neighbors of $z$, since each old vertex has at most one new
neighbor. Thus
\[
                        r_0=|P_x|\ge r_0-j-h+2j .
\]
This gives $j\le h$, impossible if $h=1$. Hence $j=h=0$ and the
$r_0$ neighbors of $z$ exhaust $P_x$.
\end{proof}

\subsection{Restoring any bounded list of stars}

The argument just given involved a temporary local completion.
We now keep only the forced neighborhood. This lets one coloring of
the entire component serve all the comparisons, without imposing all
its missing stars in the same test.

\begin{proof}[Proof of Proposition~\ref{reg:restored}]
By Lemma~\ref{reg:boundaryclaim} the missing colors at all members
of each $P_x$ agree. Use this color for $f(x)$. The completed star
has the required counts at $x$ and supplies the unique missing neighbor
at each member of $P_x$. Together with Lemma~\ref{reg:true} this
proves~\eqref{reg:full} on all of $Y$.

In fact, restoring any bounded list of these stars leaves the original
nonzero signed value unchanged. The addition at a first missing place
has multiplier one. Every nonzero branch on incidences and the type
of the new vertex can be completed as above, so only the forced branch
can contribute. Keep this one star, discarding the temporary completion.
Repeat with a new group. Previously restored vertices still count as
new for the boundary argument. Their stars are saturated and their
neighborhoods are disjoint from the current group, so coincidences
with them give zero and the multiplier remains one.

Now fix the prescribed vertices of $T$ in $Y$. Restore all deleted
vertices at distance at most $l+1$ from any of them in $Y$. Their
number is bounded in terms of $l,D$. Prescribe the actual types on
the required old balls by Lemma~\ref{reg:true}. This displays the
induced graph needed for every extension in $Y$ and saturates its
stars through distance $|T|$ of the prescribed vertices.
Lemma~\ref{reg:continuation} proves the assertion. All lists, temporary
completions and type tests beyond $F$ in this argument have order
bounded in terms of $D,L,l$, as allowed in~\eqref{reg:slack}.
\end{proof}

%% file: reg-product.tex
\section{Consistent labels around cycles}
\label{reg:product}

We continue with $\Delta_H>d$ and the collection $H_*$ of
Section~\ref{reg:block}. Choose the least even integer $r>2L+2$ and then
the least integer $l>\max(4r+10,2D+4)$ in Proposition~\ref{reg:restored}.
For each component $Y$ of $H_*$ choose the resulting coloring $f$.
The comparisons at one new vertex will produce a common adjacency
matrix up to reorderings of its rows and columns. We must choose
these reorderings consistently across the component.

\subsection{The states above a color}
\label{reg:states}

For a product given with its projection, corresponding vertices in
different fibers can be recognized up to twins by their neighborhoods
in an intermediate fiber \cite[proof of Theorem~14]{dvorak}.
Here we first need to recover the multiplicities and verify that the
local identifications are consistent.

Write $X_a=f^{-1}(a)$. Every color occurs by~\eqref{reg:full}
and connectedness of $\Gamma$. For each edge $ab$ consider the
binary adjacency matrix from $X_a$ to $X_b$.

\begin{lemma}\label{reg:normalized}
There is a positive integer $q=q(Y)\le L$ such that $X_a$ consists
of $t_a$ copies of each of $q$ states. Adjacency from $X_a$ to
$X_b$ is given on the states by a binary $q$ by $q$ matrix $B_{ab}$,
independently of the copies. No row or column is zero, and
$B_{ba}=B_{ab}^{\mathsf T}$. For fixed $a$, the column multiset of
$B_{ab}$ is independent of $b\sim a$.
\end{lemma}
\begin{proof}
On the original matrix with rows $X_a$, give each column weight
$1/t_b$. For every nonempty subset of $X_a$, the total weight of
columns with ones on this subset is independent of $b$.
For subsets of size at most $D$ use the comparison of one common
neighbor in Proposition~\ref{reg:restored}. Larger subsets have no
common neighbor. No column is zero by~\eqref{reg:full}, so inversion
on subsets proves independence of the weighted column multiset.

Two positions in $X_a$ have identical rows towards one neighboring
color exactly when they do towards all, by this same multiset.
Partition each $X_a$ by that relation, giving each class its size
divided by $t_a$ as weight. As $b$ varies over the neighbors of $a$,
the classes at $b$ are identified by their distinct supports on $X_a$.
Their weights agree, by the weighted column assertion. Thus the
multiset of class weights agrees across a two-step move in $\Gamma$.
It is the same at every color, since any two colors are joined by
an even walk. Each weight multiplied by each $t_a$ is integral.
Hence all weights are positive integers by~\eqref{reg:twins}.

Replace a class of weight $c$ over $a$ by $c$ states each repeated
$t_a$ times. Adjacencies are constant on the classes and the weighted
column assertion gives the ordinary column multiset assertion on states.
The common sum of the weights is $q$, with $|Y|=mq\le Lm$.
\end{proof}

All matrices on directed edges present the same ordered bipartite
graph up to independent permutations on the two shores. Indeed one
can match columns on changing the head of an edge, and rows on
changing its tail. These moves connect all directed edges since the
ordered cover of $\Gamma$ is connected. The graph presented by the
matrices need not be connected.

\subsection{Isometries along walks}
\label{reg:isometries}

The matrices can have kernels. We compare them on their ranges and
return to the actual lists of columns at the end. Put
\[
           P_a=B_{ab}B_{ba},\qquad S_a=\im P_a,\qquad
           U_{ab}=P_a^{-1/2}B_{ab}\colon S_b\longrightarrow S_a .
\]
Here $P_a$ is independent of $b$ by Lemma~\ref{reg:normalized}.
Inverses act only on the indicated ranges. The image of $B_{ab}$ is
$S_a$, and $B_{ab}$ vanishes on $S_b^\perp$. The relation
$P_a B_{ab}=B_{ab}P_b$ holds also for the corresponding real powers
on the ranges by diagonalization. It follows that $U_{ab}$ is an
isometry with inverse $U_{ba}$, and it intertwines $P_b$ and $P_a$.

For a walk $\omega=a_0\ldots a_j$ in $\Gamma$ take the matrix
products in walk order,
\[
           U_\omega=U_{a_0a_1}\cdots U_{a_{j-1}a_j},
           \qquad B_\omega=B_{a_0a_1}\cdots B_{a_{j-1}a_j}.
\]
Thus $U_\omega$ maps the space at the end to that at the start.
On these spaces $B_\omega=P_{a_0}^{j/2}U_\omega$.
For a closed walk of length $2k>0$ this gives
\begin{equation}\label{reg:trace}
 \tr B_\omega\le R_k(Y)=\tr(P_{a_0}^k),\qquad
       \tr B_\omega=R_k(Y)\ \Longleftrightarrow\ U_\omega=I .
\end{equation}
The number $R_k(Y)$ does not depend on $a_0$, by the isometries
and connectedness. To see the equality condition use an orthonormal
eigenbasis on $S_{a_0}$. Each positive eigenvalue to the $k$th power
is weighted by a diagonal entry of an orthogonal matrix. All those
entries are at most one, with simultaneous equality only for the identity.

\begin{lemma}\label{reg:short}
For all even closed walks $\omega$ in $\Gamma$ of length at most
$4r+4$ we have $U_\omega=I$. If $q\le2$, this holds for every
even closed walk.
\end{lemma}
\begin{proof}
Length two follows by inversion. At larger even lengths through
$4r+4$, compare two colorings of a cycle, one given by $\omega$
and one by repeated backtracks at the starting color.
Fix the starting position at a particular vertex of $Y$. Division
by the product of the other color sizes gives the diagonal entry
of $B_\omega$ at that state, since each free position independently
chooses a copy. By Proposition~\ref{reg:restored} this equals the
corresponding entry for the backtracks. Summing once over the states
gives equality in~\eqref{reg:trace}.

For $q=1$ the assertion is immediate. For $q=2$ a matrix with
no zero row or column is all ones, a permutation or a matrix with
three ones. All the directed edge matrices have the same form up to
permutations. All ones give rank one and preserve the positive constant
direction. Permutations would make every actual degree $d$, whereas
the selected block has eigenvalue greater than $d$. In the remaining
case order the states at each color by their distinct row sums, which
are independent of the neighboring color. Each matrix is now the same
symmetric matrix, whose isometry on the range is an involution by
diagonalization.
\end{proof}

\subsection{An observation on the first two steps}
\label{reg:observe}

To treat longer walks we compare the endpoints reachable from
positions zero and two. The comparison has two useful features.
It multiplies under products and is unchanged when a short walk
of colors is lifted to the component $Y$.

In any target let $E_r(x)$ be the set of endpoints of walks of
length exactly $r$ from $x$. For $x,y$ joined by a walk of length two
put
\begin{equation}\label{reg:sigma}
          \sigma(x,y)=
          \frac{|E_r(x)\cap E_r(y)|^2}{|E_r(x)|\,|E_r(y)|}.
\end{equation}
This lies in $(0,1]$ since paths can be padded by backtracks, and
equals one exactly when the sets coincide. Endpoint sets in an ordered
product are rectangles, so $\sigma$ multiplies. For ordinary graphs
it gives the same answer in the ordered cover for two starting
vertices on the same shore.

\begin{lemma}\label{reg:lifts}
Fix a two-step color walk $abc$ in $\Gamma$. For every lift of
this walk into $Y$, the value of $\sigma$ on its ends equals the
value for any lift into $G$.
\end{lemma}
\begin{proof}
For vertices in $G$ the reachable set consists of all copies of
every color reachable in $r$ steps. In $Y$ we must determine the
states reachable over each such color. Write $i,j,h$ for the
states on the given lift. For a color $e$ reachable in $r$ steps
from $a$, every such walk from $a$ to $e$ has the same matrix
product. Comparing two of them gives an even closed walk of length
$2r$ and hence equal isometries by Lemma~\ref{reg:short}.
The positive entries of row $i$ of the common product give exactly
the reachable states at $e$. Indeed the entries count state sequences,
and every admissible transition allows all choices of copies.

We describe the size of this row support. At $a$ join states when
the corresponding entry of $P_a$ is positive. Along any single walk
we can relabel states independently at each occurrence of a color
so that the consecutive matrices are alternately the first matrix
and its transpose, keeping the starting labels. Indeed at each
intermediate color the next matrix has the same column multiset as
the matrix going back, so matching columns chooses the labels at the
next position. Thus in these labels a product of length $r$ is
$P_a^{r/2}$. Its row at $i$ has support exactly the component
of $i$, since $P_a$ has positive diagonal and $r/2>q$. In particular
the row supports agree for all states in that component.
Applying the same relabeling to $abc$ identifies $P_c$ with $P_a$
and places $h$ in the component of $i$, because the two-step product
is $P_a$. Write $b_0$ for their common component size.

For any $e$ reachable in $r$ steps from both $a$ and $c$, prepend
$abc$ to a walk of length $r$ from $c$ to $e$. Its isometry is the
same as for a walk of length $r$ from $a$ to $e$, by comparison
around a closed walk of length $2r+2$. Its matrix product is therefore
$P_a$ times the shorter product. This leaves the row support from
$i$ unchanged by the preceding component description. Through the
given lift of $abc$, this support includes the reachable states
from $h$ at $e$. Both sets have size $b_0$, so they coincide.
All $t_e$ copies of each reachable state occur. Thus the two
cardinalities and their intersection cardinality in~\eqref{reg:sigma}
are all the corresponding quantities in $G$ multiplied by $b_0$.
\end{proof}

For the even cycle of length $2k\ge4$, write $\Sigma_X(k)$ for
the formal sum of $[\sigma(x,y)]$ over its maps to $X$, where $x,y$
are the images of positions zero and two. We index the cycle
positions in order, without dividing by automorphisms. The symbols
multiply by $[u][v]=[uv]$ for positive rational $u,v$.

\begin{lemma}\label{reg:divides}
If $2k+C_{D,L}'\le N-C_DN^\alpha$ for a sufficiently large
constant $C_{D,L}'$, then
\begin{equation}\label{reg:filter}
                    \Sigma_{H_*}(k)=\Sigma_G(k)\,Q_k
\end{equation}
for a finite signed sum $Q_k$ on positive rational indices.
\end{lemma}
\begin{proof}
Use~\eqref{reg:signed} with position zero on the left shore.
First impose membership in $H_*$ at that root by the linear
combination of rooted trees for its types. By connectedness this
selects precisely the desired components on the left. In $A\times B$
a tree with $j$ extra vertices has pinned count $d^j$ times its pinned
count in $B$. Thus the resulting weight depends only on $B$ and the
second coordinate of the root.

We may record~\eqref{reg:sigma} at the two positions by testing all
possible marked induced unions of their balls of radius $r$. Allow
the two centers to coincide, identifying them in this case. Require
injection within each shore on the union, including its centers, and
prescribe degrees of vertices at distance less than $r$ from either
center by leaf interpolation on $0,\ldots,D$. Do not constrain
coincidences with other cycle positions or with the type decorations.
The interior degree requirements force all vertices of the two balls
to be displayed. Dividing by the number of ordered automorphisms
fixing the marks counts each actual configuration once. The endpoint
sets are read from distances and parity. Every comparison uses
connected ordered tests, and these operations cost $O_{D,L}(1)$
vertices beyond the cycle since $r$ was fixed and all targets in
\eqref{reg:signed} have degree at most $D$.

After recording the statistic in this way, the product side has
the root weight described above. Maps into a product are pairs
of maps, and their statistics multiply. Factoring out the full
unweighted sum for $A$, which is $\Sigma_G(k)$, proves~\eqref{reg:filter}.
\end{proof}

\subsection{Excluding a first failure}

We now show that the short comparisons suffice at every length.
The key is that a first failure would strictly decrease a trace only
on walks with statistic below one.

\begin{proposition}\label{reg:allwalks}
In every component $Y$ of $H_*$ we have $U_\omega=I$ for every
even closed walk $\omega$ in $\Gamma$.
\end{proposition}
\begin{proof}
Otherwise choose the least length $2k$ of a failure over all these
components. By Lemma~\ref{reg:short}, $2k>4r+4$ and some component
has $q\ge3$, so $N\ge3m$. A shortest failing walk lifts to a simple
cycle in the double cover of $\Gamma$. Indeed a repeated vertex
other than the closing repetition splits off a shorter even closed
walk. Its isometry is the identity by minimality, and deleting it
would give a shorter failure. Thus $2k\le2|\Gamma|\le2m$, and
Lemma~\ref{reg:divides} applies with linear slack.

Every failing walk at this length has statistic below one in $G$.
Otherwise the endpoint sets at positions zero and two in $G$ coincide.
In a lift to $G$ the vertex at position $r+2$ is reachable from
position two in $r$ steps, hence also from position zero. Project
that shorter path to $\Gamma$ and replace the first $r+2$ steps.
The isometry is unchanged by Lemma~\ref{reg:short} on the comparison
walk of length $2r+2$. This contradicts minimality.

Each projected closed walk $\omega=a_0\ldots a_{2k}=a_0$ gives
\[
           w(\omega)=\prod_{u=0}^{2k-1}t_{a_u}
\]
lifts into $G$ and $w(\omega)\tr B_\omega$ lifts into $Y$.
By Lemma~\ref{reg:lifts} these contribute at the same statistic.
Consequently the formal difference
\[
     E=\left(\sum_{Y\text{ component of }H_*}R_k(Y)\right)
                            \Sigma_G(k)-\Sigma_{H_*}(k)
\]
has nonnegative coefficients by~\eqref{reg:trace}, and is nonzero
since equality fails for a walk in some component. Its support is
contained in that of $\Sigma_G(k)$. It has no term at one, by the
shortening argument, while $\Sigma_G(k)$ has such a term by
backtracking.

For a nonzero finite signed sum on positive indices define its width
as the difference between the logarithms of its largest and smallest
indices with nonzero coefficient. Width is additive under multiplication,
since each extreme of a product comes from a unique pair of extremes.
Thus $E$ has strictly smaller width than $\Sigma_G(k)$, yet
\eqref{reg:filter} makes it a multiple of $\Sigma_G(k)$.
This contradiction proves the proposition.
\end{proof}

\subsection{Choosing the labels simultaneously}
\label{reg:labels}

The isometries now identify the relevant subspaces at different colors.
The full column multisets will turn these identifications into
permutations of actual states, including repeated columns.

\begin{proof}[Proof of Theorem~\ref{thm:ratio}]
For a component $Y$ of $H_*$ choose a base color $o$. Let
$T_a\colon S_a\to S_o$ be the isometry of any even walk from $o$ to
$a$. Such walks exist by connectedness and nonbipartiteness, and
Proposition~\ref{reg:allwalks} makes the choice immaterial. All odd
closed walks at $o$ have the same isometry $\tau$, by concatenating
one with the reverse of another. Its square is the identity and it
commutes with $P_o$. For every directed edge $ab$ we therefore have
on the ranges
\[
             T_a U_{ab} T_b^{-1}=\tau,\qquad
             T_a B_{ab} T_b^{-1}=P_o^{1/2}\tau=B .
\]
This common operator $B$ is symmetric and invertible on $S_o$.

For a coordinate vector $e_i$ at color $a$ let
$\xi_{a,i}=T_a\operatorname{proj}_{S_a} e_i$.
The columns of $B_{ab}$ after applying $T_a$ form the list
$B\xi_{b,j}$, as $B_{ab}$ vanishes on $S_b^\perp$.
By Lemma~\ref{reg:normalized} this multiset is independent of
$b\sim a$. Invertibility of $B$ identifies the multisets of
$\xi_{b,j}$ across every two-step move, hence throughout $\Gamma$.
Order the states at each color according to a common list
$\xi_1,\ldots,\xi_q$, allowing repetitions. Each adjacency block in
these labels has entries
\[
                          \langle \xi_i,B\xi_j\rangle .
\]
This common matrix is symmetric and binary since it is an actual
block. It defines a graph $Q_Y$ on the $q$ states with loops allowed.
Matching the $t_a$ copies of each state with the $t_a$ vertices of
color $a$ in $G$ gives $Y\cong G\times Q_Y$.

Remove the components of $H_*$. Every connected count removed is
a multiple of the corresponding count in $G$, so all tests still
pass for the remainder. Its order is divisible by $m$. Whenever
the remaining maximum degree exceeds $d$, repeat the argument on
that graph, using its own order as the test bound. Each nonempty
remainder has order at least $m$ and ratio at most $L$, so the original
threshold can be chosen uniformly for all repetitions. Every deletion
removes at least $m$ vertices.

If only isolates remain they give an edgeless second factor. Otherwise
all remaining positive degrees equal $d$, a case that includes the
possibility that no deletion was needed. Apply Theorem~\ref{thm:residual}
below to this remainder, with the normalized $G$. Taking the disjoint
union of the second factors and restoring the common multiplicity as
in Section~\ref{reg:reductions} proves the assertion.
\end{proof}

%% file: residual.tex
\section{When all positive degrees equal the divisor degree}\label{sec:residual}
We finish the bounded-ratio proof by treating the remaining components.
In this special case we will not need a bound on the ratio. First the
bipartite tests identify the components of the cover. The work left
is to show that a possible change in the exchange of shores cannot
pass the nonbipartite tests. The main tool will be a way of adding an
edge across an odd walk at a cost of half its length.

\begin{theorem}\label{thm:residual}
Let $G$ be simple connected nonbipartite $d$-regular of order $m$,
$2\le d\le D$, with twin sizes of gcd one. Let $H$ have order $N$ and
all degrees in $\{0,d\}$. For all sufficiently large $N$ depending only
on $D$, passing through order $N$ implies $H\cong G\times Q$.
\end{theorem}

We may assume $m$ tends to infinity by taking a subsequence of any
proposed counterexamples. Bounded $m$ follows from Theorem~\ref{thm:fixed},
whose proof is independent of all bounded-degree results. The clique
on $N>D+1$ vertices excludes loops in $H$. The singleton gives $m\mid N$.
The edge gives $|H_+|=rm$ for an integer $r$, where $H_+$ is the graph with
isolates removed. Assume $r>0$, as otherwise an edgeless factor suffices.

\subsection{The bipartite tests}\label{sec:bi}
In the signed expansion of Theorem~\ref{thm:signed} all ordered factors
have maximum degree one. The only possible connected factor with an
edge is a single ordered edge. Its coefficient is $r$ by the edge test.
Thus, putting $\alpha=D/(D+1)$, we have
\[
 h_H(F)=r h_G(F)
\]
for connected bipartite tests with an edge through $N-O_D(N^\alpha)$.
To use the last few orders we compare endomorphisms with automorphisms.
Write $\operatorname{End}$ for self-homomorphisms.

\begin{lemma}\label{lem:end}

For connected bipartite $F$ of order $k\ge3$ and maximum degree $d\le D$,
\[
\frac{|\operatorname{End}(F)|}{|\operatorname{Aut}(F)|}
                         \ge \frac{\exp(\epsilon_D k)}{C_D k}
\]
for positive constants $\epsilon_D,C_D$.

\end{lemma}
\begin{proof}

Write $W$ for the sum of the sizes of twin classes of size at least two. Keeping the permutation of the twin classes induced by any automorphism, map the vertices independently to their prescribed image classes. This gives
\[
\frac{|\operatorname{End}(F)|}{|\operatorname{Aut}(F)|}
                  \ge\prod_{w\ge2}\frac{w^w}{w!}\ge 2^{W/D},
\]
where the product has one term per nonsingleton class. Different permutations give disjoint sets of maps. Each class has at most $D$ elements, since it is contained in the neighborhood of some vertex.

We give a second bound for few twins. Let $A$ be a smaller side. Count first the side-preserving automorphisms. Start by specifying the image of a single vertex of $A$ in at most $k$ ways. Successively choose a vertex of the opposite side whose neighborhood meets both the already assigned and the still unassigned part of $A$. Connectivity ensures a choice until all of $A$ is assigned. If the current step introduces $j$ new vertices, there are at most $j!$ ways to assign them once the image of the opposite vertex is known. Indeed that image's entire neighborhood must be used. To choose the image of the opposite vertex there are at most $d$ choices via an already assigned neighbor. There are at most $d-1$ if the assigned neighbor has already been used in a previous neighborhood, since that opposite image is excluded. After the first step every assigned vertex has been so used. Since $1\le j\le d-1$ and $(d-1)j!\le(d-1)^j$, the whole cost to this point is at most $2k(d-1)^{|A|-1}$. On the opposite side only permutations of twins remain, costing at most $D^W$. Accounting also for possible side exchange,
\[
|\operatorname{Aut}(F)|\le4k(d-1)^{k/2}D^W .
\]
But $|\operatorname{End}(F)|\ge d^{k/2}$ by collapsing the smaller side onto a vertex of maximum degree and choosing the opposite images freely. For $W$ at most a sufficiently small fixed fraction of $k$ depending only on $D$ this proves the required exponential gain. For larger $W$ use the first bound.

\end{proof}

Put $X=K_2\times G$, $Y=K_2\times H_+$. They are simple and bipartite, $X$ is connected, and $|X|=2m$, $|Y|=2rm$. The counts on connected bipartite tests with an edge into each cover are twice those into the corresponding original graph. On the singleton, the covers have ratio $r$. Thus all connected simple tests on the covers of order at most $N-O_D(N^\alpha)$ have proportionality in ratio $r$, since connected nonbipartite tests vanish.

If $N\ge3m$, for sufficiently large $N$ this already includes $2m+1$. The same proportionality holds for induced injections by partitioning maps by kernels and adding missing edges by inclusion-exclusion. No component of $Y$ can exceed $2m$, since it would contain a connected induced graph of order $2m+1$. Induced counts of $X$ itself give exactly $r$ copies, which exhaust $Y$.

Now suppose $N=2m$, or $N=m$ and $H$ bipartite. Here $1\le r\le2$. If proportionality fails through $N$, take a connected test $F$ of smallest such order $k$ and then of \textbf{largest edge count}. It is bipartite and $N-k=O_D(N^\alpha)$. At these large orders it has an edge. Because $q=h_Y(F)/h_X(F)$ is a positive integer,
\[
\Delta=h_Y(F)-r h_X(F)\ne0,\qquad
            \begin{cases}
              \Delta\ge h_Y(F)/(r+1)&\Delta>0,\\
              |\Delta|\ge h_X(F)&\Delta<0 .
            \end{cases}
\]
Write $J_U(P)$ for the number of induced injections of $P$ into $U$. The discrepancy equals $J_Y(F)-rJ_X(F)$. In fact all terms of the kernel inversion using fewer vertices agree in ratio $r$, as do the injective counts after adding any nonempty set of missing edges, by maximality of the edge count. The target on the side of the excess therefore contains a copy of $F$, so its hom count is at least $|\operatorname{End}(F)|$ by composing with an embedding. This also ensures $\Delta_F\le D$.

For $N=m$ we have $r=1$, so $\Delta>0$. Since $Y$ is two disjoint copies of a graph of order $N$,
\[
\Delta\le J_Y(F)\le 2\binom Nk|\operatorname{Aut}(F)|.
\]
For $N=2m$, $X$ has order $N$. When $\Delta<0$ directly use $|\Delta|\le r\binom Nk|\operatorname{Aut}(F)|$. When $\Delta>0$ the dividend cover could be larger. Take a vertex $v$ with $F-v$ connected, for instance a spanning tree leaf. The smaller induced counts agree and the vertex can be restored in at most $D$ ways, using one of its neighbors. Hence
\[
\Delta\le J_Y(F)\le D r J_X(F-v)
            \le D r\binom N{k-1} k^D|\operatorname{Aut}(F)|.
\]
For the last inequality, automorphisms of $F-v$ stabilizing the old neighbor set of $v$ extend to $F$, and this subgroup has index at most $k^D$.

In all cases the excess bounds and Lemma~\ref{lem:end} contradict the last estimates. Indeed the binomial factors are at most $N^{O_D(N^\alpha+1)}=\exp(o_D(N))$ and $k/N\to1$. Thus proportionality holds through $N$ in these cases.

\paragraph{Reading off the components.}

For $N=m$ and bipartite $H$, $Y$ has at most two connected induced subsets of size $m$, while $X$ has at least $m+1$. The latter follows by successively deleting a spanning tree leaf, counting at each step one connected subset of size $m$ containing that leaf. This rules out the case.

For $N=2m$, every connected induced subset of $Y$ of size $2m$ induces $X$ and there are exactly $r\le2$ such subsets. A component of size at least $2m+2$ would have at least three, by the same spanning tree argument. A component of size $2m+1$ is also impossible because every odd component of a double cover comes in an isomorphic pair, which would exceed the total order $2rm\le4m$. Thus all the counted subsets are components and they exhaust $Y$.

In all cases with $H$ bipartite for which the cover description holds, $Y$ is two disjoint copies of $H_+$. Consequently $H_+$ consists of copies of $K_2\times G$, and the remaining number of isolates is $N-rm$, divisible by $m$. This gives the required product.

When $N\ge2m$ the same conclusion about $Y$ shows that each active
ordinary nonbipartite component has order $m$ and each bipartite
component with an edge is isomorphic to $K_2\times G$. Indeed a
nonbipartite component gives one connected cover of twice its order,
and a bipartite one gives two copies of itself. For $d=2$, a connected
simple $2$-regular graph is a cycle. Every ordinary nonbipartite
component just obtained is therefore $G$. For $N=m$ a nonempty
$H_+$ is all of $H$, and is a disjoint union of cycles. Its odd order
forces an odd cycle, and testing that cycle shows its length is at least
$m$ because $G=C_m$. Thus $H=G$ in this case too. An isolated vertex
of the quotient accounts for each group of $m$ isolates of $H$.

\subsection{Folds and forward comparisons}\label{sec:fold}
Assume henceforth $d\ge3$ and $H$ nonbipartite. Let $g$ be the length
of a shortest odd cycle in $G$. Write $q(U)=h_H(U)/h_G(U)$ on connected
tests with an edge mapping to $G$, and $s=q(C_g)$. Say $U$ is
\emph{proportional} when $h_H(U)=s h_G(U)$, including when both counts
are zero. Adding or removing a leaf while keeping an edge multiplies
both counts by the same factor in the appropriate direction.

A fold identifies two distinct nonadjacent neighbors $x,y$ of a vertex
$v$, merging repeated edges. We use only folds whose result $U'$ maps
to $G$. We will prove the comparison
\begin{equation}
q(U')=q(U) \qquad\text{if}\qquad
     |U|+\log_2(1+q(U))+A_D N^\alpha\le N,                   \label{eq:fold}
\end{equation}
for sufficiently large $A_D$. Here $\alpha=D/(D+1)$ as before.
At $d=3$ we can omit the logarithm. To explain why, we give one
measurement for this comparison and for the later folds where
we do not know the size of the quotient.

\paragraph{One common neighborhood.}
In a connected test $T$ choose a vertex $v$ and a nonempty set
$S$ of its neighbors. Give $v$ a free list $Z$ of $d$ new leaves.
For each map $\phi$ of this enlarged test to $X=G,H$ record the size
\[
           I(S,Z)=\left|\bigcap_{u\in S\cup Z} N_X(\phi(u))\right|.
\]
It lies in $\{1,\ldots,d\}$ since $\phi(v)$ is common. Write
$P_X(T,S)$ for the formal sum of $[I(S,Z)]$ over these maps.
Evaluation at $k$ counts the extensions by $k$ new common neighbors
of $S\cup Z$. At zero the count is $d^d h_X(T)$, since the image
of $v$ has degree $d$ and each of the $d$ leaves is free. In particular the initial ratio is
exactly $q(T)$.

\begin{lemma}\label{lem:foldmeasure}
Suppose some map $T\to G$ sends $S$ to a single vertex. Then
\begin{equation}\label{eq:foldmeasure}
                     P_H(T,S)=q(T)P_G(T,S)
\end{equation}
if $N-|T|\ge C_D N^\alpha+\log_2(1+q(T))$, for a sufficiently
large $C_D$. We can omit the logarithm if the gcd of the indices
of $P_G(T,S)$ divides every index of $P_H(T,S)$.
\end{lemma}
\begin{proof}
A constant list at the common image realizes base $d$ in $G$.
Both coefficient masses are at most $ND^{|T|+d}$ by a spanning
tree. If the numerator vanishes the assertion holds directly.
Otherwise Theorem~\ref{thm:height} gives full formal division.
Indeed its second bound fits after allowing for the $d$ leaves
and the bounded difference between $\log_2(2q(T))$ and
$\log_2(1+q(T))$. In the gcd case divide both sums first by
the common monomial $[a]$, where $a$ is the denominator gcd.
This divides both evaluations at $k$ by $a^k$, preserving
divisibility. The remaining denominator has gcd one, so the first
bound suffices. In either case the numerator has no larger maximum
base than the denominator. The quotient has just base one. Its value at zero proves~\eqref{eq:foldmeasure}.
\end{proof}

\paragraph{Moving the edges of a twin.}
Form $U^*$ by moving every edge at $y$ except $yv$ to $x$ and
merging repetitions. This leaves $U'$ with one leaf attached,
so $q(U^*)=q(U')$. Use $S=\{x,y\}$ on both $U$ and $U^*$.
Any map of $U'$ into $G$ supplies the required collapse on both.

At base $d$ the images of $x,y$ and the whole list are twins,
since their neighborhoods all have size $d$. Moving the edges
therefore changes no assignment at this base in either target.
Write $M_X$ for its common frequency. We have
\[
                   h_X(U')\le M_X\le d^{d+1}h_X(U').
\]
Indeed each map of $U'$ extends by repeating the image of $x$ at
$y$ and throughout $Z$. Conversely an assignment at base $d$ gives
a map of $U'$ on forgetting $y,Z$, and each forgotten position
has at most $d$ choices at the image of $v$.

Thus whenever Lemma~\ref{lem:foldmeasure} applies on both graphs,
\[
                    q(U)=M_H/M_G=q(U^*)=q(U').
\]
To prove~\eqref{eq:fold}, apply the lemma first on $U$. The frequency
bounds give $q(U')\le d^{d+1}q(U)$, so the second application
costs at most $O_D(1)$ additional vertices. Increasing $A_D$
absorbs this cost. The coefficient one on the logarithm is
preserved.

At $d=3$ start with the collapse on either graph. The three
neighbors of the image of $v$ in $G$ cannot all be twins.
Otherwise they and their common neighborhood would form a whole
$K_{3,3}$ component by regularity. Put one leaf of $Z$ at a
neighbor that is not a twin of the common image of $x,y$, and the
others at that common image. The base is then one or two. Since
three also occurs, the gcd is one on each graph. This proves the
cubic comparison in either direction without any bound on the ratios.

\subsection{Controlling the first odd quotient}\label{sec:multiplier}
For $d\ge4$ we need $\log_2(1+s)=o(N)$ to apply the forward comparison
on a fixed fraction of the available order. We show this by duplicating
part of a shortest odd cycle. We will not assume this bound at $d=3$.

First, in a simple $d$-regular graph on $n$ vertices with an odd cycle,
the shortest odd length is at most $\max(3,2n/d)$. Indeed a shortest
odd cycle of length $g\ge5$ has no chord. An outside vertex meeting
the cycle twice cuts off an odd arc of length at least $g-2$, so the
other arc has length two. Three cycle vertices cannot be pairwise two
steps apart on this odd cycle. Thus $(d-2)g\le2(n-g)$.

Take $d\ge4$ and write $C=\log_2(1+s)$.

For $1\le t\le g-1$ let $U_t$ be $C_g$ with a second copy, internally disjoint, of a specified arc of $t$ edges. In particular $U_1=C_g$. Thus $U_t$ consists of two $g$-cycles sharing a path of $g-t$ edges, and
\begin{equation}
h_X(U_t)=\sum_a w_X(a)^2                     \label{eq:mult2}
\end{equation}
where $a$ runs over assignments on the common path and $w_X(a)$ counts completions of one cycle. When passing from $U_{t-1}$ to $U_t$ we forget one endpoint of the shared path. Thus each new $w$ is a sum of at most $d$ old entries. Cauchy–Schwarz gives
\[
h_X(U_{t-1})\le h_X(U_t)\le d h_X(U_{t-1}).
\]
Consequently $q(U_t)\le d q(U_{t-1})$. Identifying the first new vertex on one copy with its counterpart on the other is a fold $U_t\to U_{t-1}$. By \eqref{eq:fold} and induction,
\begin{equation}
q(U_t)=s\quad\text{for}\quad
                g+t+C+B_D N^\alpha\le N                     \label{eq:mult3}
\end{equation}
with a constant $B_D$. The initial case is true even outside this range.

Assume $s>0$. No shorter odd cycle exists in $H$ by the divisibility prefix. In either target every closed odd walk of length $g$ is a shortest odd cycle. Each arc of length $L\le g-1$ on such a cycle is a parity geodesic. A shorter walk of the same parity would yield a shorter odd closed walk. Equivalently the lifted arc in the bipartite double cover is a shortest path.

For fixed endpoints the number of such length-$L$ arcs is at most $d(d/2)^{L-1}$. On a uniformly sampled shortest path the forward entropy is bounded above by the expected sum of the binary logarithms of the forward degrees along the path. There is also the reverse bound. At each internal vertex the forward and backward degrees add to at most $d$. Averaging the bounds and using the geometric mean gives the assertion. Thus in either target the number of possible assignments on a pinned arc of length $L$ is at most $N^2 d(d/2)^{L-1}$. In particular
\begin{equation}
C\le g\log_2(d/2)+O_D(\log N).            \label{eq:mult4}
\end{equation}
Under \eqref{eq:mult3}, writing $L=g-t$, the two moment identities (one cycle and two) and Cauchy–Schwarz give
\begin{equation}
s\le N^2 d(d/2)^{L-1}
                      \frac{\max_a w_G(a)}{h_G(C_g)} .            \label{eq:mult5}
\end{equation}
Indeed $\sum_a w_H(a)=s h_G(C_g)$ and $\sum_a w_H(a)^2=s\sum_a w_G(a)^2\le s h_G(C_g)\max_a w_G(a)$.

If $d=4$ and $g=N/2-o(N)$, then $m=N$ for large orders. Relative to any shortest cycle in $G$, every cycle vertex has exactly two edges to the outside, and every outside vertex has at most two edges into the cycle. All but $o(N)$ outside vertices have two, at positions $i-1,i+1$ for some $i$. These estimates are uniform over cycles.

Take any pinned arc $a$ of length $L$ with a completion. There are $L/2-o(N)$ or more internal positions admitting a replacement by an exterior vertex adjacent to both their neighbors. To see this, count the $2L-O(1)$ exterior contacts from vertices at distance at least two from the ends along the arc. All but $o(N)$ have a second contact two steps away. Each eligible midpoint accounts for at most four contacts. Keep a nonadjacent subset of at least $L/4-o(N)$ positions and just one replacement for each. The new images are distinct by the two-contact condition. Each subset of replacements gives a distinct pinned walk, compatible with every completion of $a$ since its endpoints are unchanged. Homomorphisms suffice here, so no additional disjointness from a completion is required. Thus
\begin{equation}
\frac{\max_a w_G(a)}{h_G(C_g)}
                              \le 2^{-L/4+o(N)}.                   \label{eq:mult6}
\end{equation}
With $L=g-1$ this also improves \eqref{eq:mult4} to $C\le3g/4+o(N)$, since $h_G(C_g)\ge2^{(g-1)/4-o(N)}$.

Suppose along a subsequence $C/N\to c>0$ and $g/N\to u\le2/d$, taking $d$ fixed. Write $b=\log_2(d/2)$. By \eqref{eq:mult4}, $c\le bu$, and in the special case $d=4,u=1/2$ we have $c\le3u/4$. We have $u+c<1$. For $d>4$ use $2\log_2 d<d$ and for $d=4$ use the special estimate if necessary. Choose $t$ as large as possible subject to \eqref{eq:mult3} and $t\le g-1$. Then
\[
L/N\longrightarrow\max(0,2u+c-1).
\]
By \eqref{eq:mult5} this limit is positive and $c\le b(2u+c-1)$. Since $b\ge1$ and $c\le bu$, this implies $(b+1)u\ge1$. The only possibility is $d=4,u=1/2$. In that case \eqref{eq:mult6} gives $c\le3c/4$, again impossible.

\subsection{Retractions and odd walks}\label{sec:retract}
A fold performed in reverse may encounter a large unknown quotient.
A retraction lets us check the possible common-neighborhood sizes on
the smaller graph before performing any such folds.

In this section all tests under discussion have order at most $(1-\epsilon)N$ for a fixed $\epsilon>0$. This includes the auxiliary tests before the bounded lists and arithmetic overhead. We freely use that $N^\alpha=o(N)$. Leaf addition or removal leaving an edge multiplies both counts by the same factor $d$ in the appropriate direction.

Let $U\subseteq J$ be connected simple graphs, $U$ having an edge and mapping to $G$. Suppose a homomorphism $r:J\to U$ fixes $U$ pointwise. Assume $q(U)=s$. We claim
\begin{equation}
q(J)=s.                             \label{eq:ret1}
\end{equation}
This is immediate if $s=0$ by restricting a putative map to $H$. Assume $s>0$. At degree three, successively folding a neighbor outside $U$ onto its retraction image already proves the assertion. For $d\ge4$ we use the same measurement with the extra information
given by the retraction.

Take any $y$ outside $U$ with neighbor $v$ in $U$, and write $x=r(y)$, another neighbor of $v$ in $U$. The two positions $x,y$ are nonadjacent since $U$ is simple. We will compare
the two supports in Lemma~\ref{lem:foldmeasure} before applying
the fold. On $U$ take $S=\{x\}$. By the lemma the frequencies in
$G$ and $H$ agree in ratio $s$, since $\log_2(1+s)=o(N)$ and
we have linear space left. In particular the supports are identical.

Now use $S=\{x,y\}$ on $J$ and on its redirection $J^*$.
In each target the two supports are exactly the old support on $U$.
Indeed restrict an assignment to $U$ and replace $Z$ by a list
displaying all distinct images of $y,Z$, repeating as needed.
They lie in the same $d$-element neighborhood of the image of $v$.
This preserves the intersection and explains our choice of list
length. Conversely extend an assignment along $r$. Then $y$ has
the same image as $x$ and imposes no new condition. The retraction
works also on $J^*$ because it agrees at $x,y$.

Thus on each graph the denominator gcd divides every numerator
index. The short bound of Lemma~\ref{lem:foldmeasure} applies
without knowing $q(J)$ or $q(J^*)$. Comparing the common frequency
at base $d$ as in Section~\ref{sec:fold} proves $q(J)=q(J^*)$.
Removing the leaf $y$ finishes the fold onto $x$.

Repeat with the resulting test, which still contains $U$ and retracts onto it. Connectivity gives a next neighbor until only $U$ remains. No extra edges can be present at the end by the retraction. This proves \eqref{eq:ret1}.

\textbf{Odd walk application.} Let $U+ab$ have a map to $G$, with an odd walk in $U$ from $a$ to $b$ of length $2j+1$. Then
\begin{equation}
q(U)=s\quad\Longrightarrow\quad q(U+ab)=s
          \quad\text{if } |U|+j\le(1-\epsilon)N.                  \label{eq:ret2}
\end{equation}

To see this we may assume $ab$ missing. From the vertex after $j$ steps
add a fresh path of length $j+1$ to $b$. If these ends agree this
means a cycle. The exceptional length two would imply $ab$ already
present. The new graph retracts to $U$ along the suffix, so has ratio
$s$ by \eqref{eq:ret1}. Now fold along the reversed prefix and then use
$ab$. Each next fresh vertex shares a predecessor with its proposed
image, and each intermediate graph maps to $U+ab$, so the folds stay
simple. By \eqref{eq:fold} the ratio remains $s$ at every step. For
$d=3$ this argument works for an arbitrary starting ratio, in either
direction. In that case the order requirement is just
$|U|+j+A_D N^{3/4}\le N$, using Theorem~\ref{thm:height} at range three.
Indeed the added path folds in both directions. If the enlarged test
does not map to $G$, proportionality holds by the divisibility hypothesis.

\subsection{Up to two thirds of the order}\label{sec:two-thirds}
We first propagate a single quotient on nonbipartite tests far enough
to deal with unequal orders. Fix $\epsilon>0$.

Suppose along a sequence that proportionality first fails on a connected simple nonbipartite test at order $k\le(2/3-\epsilon)N$. Such a test maps to $G$ by divisibility. We claim every discrepancy at this order has to be the odd cycle $C_k$.

Indeed in any such $F$ take a maximal collection of disjoint odd cycles beginning with a shortest one of length $a$. Keep them and a spanning tree after contracting the cycles. This spanning subgraph $B$ retracts onto the chosen shortest cycle. Extend the identity by assigning successive bridge edges to cycle edges, and each other odd cycle to a closed walk of its length on $C_a$ based at its attachment. This is possible since every such length is odd and at least $a$. If $a<k$, minimality gives $q(C_a)=s$ and hence $q(B)=s$ by \eqref{eq:ret1}. Add the remaining edges one at a time.

Each missing edge $ab$ has an odd bypass of length at most $k$ in the
current graph. Indeed take a simple path $P$ between the endpoints.

If even, $P$ together with the missing edge makes an odd cycle in $F$. It meets some chosen cycle $C$ by maximality. If there is a single common vertex of $P,C$, insert a traversal of $C$ there. The length is $|E(P)|+|C|\le k$. Otherwise split $C$ at the vertices in $P\cap C$. Some arc has parity opposite to the intervening segment of $P$. The arc lengths have odd sum while the sum of absolute differences of the positions on $P$ is even by telescoping modulo two. Replace that segment by the arc. Its interior misses $P$, so the result is a simple odd path.

Apply \eqref{eq:ret2}, since $3k/2\le(1-3\epsilon/2)N$. Thus $F$ is
proportional. If $a=k$, chordlessness of a shortest odd cycle gives
$F=C_k$. Necessarily $k\ge g+2$. Identify two neighbors $x,y$ of a
vertex $v$ on this cycle, leaving $C_{k-2}$ and a leaf, of ratio $s$.
At $d=3$ this is already a contradiction by the unconditional fold
comparison. Suppose $d\ge4$.

If $k+\log_2(1+q(F))+A_D N^\alpha\le N$, \eqref{eq:fold} gives $q(F)=s$. Otherwise
\begin{equation}
q(F)\ge2^{N-k-o(N)}.                       \label{eq:ret3}
\end{equation}
In particular $k=\Omega_D(N)$ since $q(F)\le ND^k$.

For a simple test $R$ let $J_X(R)$ be the number of induced injections into $X$. Since the cycle is also a discrepancy with most edges at order $k$, kernel inversion and inclusion-exclusion on missing edges give
\[
(q(F)-s)h_G(F)=J_H(F)-sJ_G(F).
\]
All smaller quotients and all strict supergraphs are proportional, with any loops contributing zero. We have
\[
J_H(C_k)\le Nd\,2^{N-k}.
\]
Choose an initial ordered edge. Grow the cycle in order. When there are $i$ possible images for the next vertex with an induced completion, the $i-1$ unchosen options can never be used later, because both source neighbors of the current vertex have now been placed. These discarded images are distinct over the steps. The number of completions is at most the maximum product of branching factors on one path down the decision tree, and $i\le2^{i-1}$. This proves the bound. From \eqref{eq:ret3} and $\log_2(1+s)=o(N)$ we conclude $h_G(C_k)\le2^{o(N)}$.

Thus a shortest odd cycle in $G$ contains a vertex in a singleton twin class. Otherwise extend that cycle to a walk of length $k$ using backtracks on its edges, then freely replace each occurrence by a twin. There would be at least $2^k$ maps.

Now on $F$ and the graph $F^*$ obtained by moving all edges at $y$ except $yv$ to $x$ take the measurement $I(\{x,y\},Z)$ of Section~\ref{sec:fold}. The folded cycle with its leaf admits a map to $G$ taking the leaf $v$ to that singleton vertex. Use the same shortest cycle with backtracks through length $k-2$ and choose the attachment position to be one of its neighbors. This gives on both original tests a map with $x,y$ equal. Choosing a constant list at their image gives base $d$. Listing all neighbors of the singleton gives base one, since a neighborhood containing its neighborhood must be equal to it by regularity. Thus the denominator gcd is one. Lemma~\ref{lem:foldmeasure} on both graphs now gives the fold by comparison at base $d$, without any bound on $q(F)$. This contradicts the discrepancy.

At unequal orders the result is now immediate. Indeed the vertex test gives $m\le N/2$. By Section~\ref{sec:bi} every nonbipartite component of $H$ has order $m$ and the remaining positive bipartite components are copies of $K_2\times G$. The preceding argument gives proportionality on connected nonbipartite tests through $m$. Taking induced injections of $G$ itself shows there are $s$ copies of $G$. No other nonbipartite component is possible, by its own induced test. The remaining isolates occur in groups of $m$. These graphs are exactly products with disjoint unions of looped vertices, unlooped edges and isolated vertices.

\subsection{Sparsity at the first discrepancy}\label{sec:sparse}
We use the same observation about cut vertices twice. Here it
shows that most vertices in a first discrepancy have degree two.
In Section~\ref{sec:match} we run the implication in the other
direction. A graph with many vertices of higher degree must allow
many deletions while staying connected.

\begin{lemma}\label{lem:cut}
Let $J$ be a connected simple graph of maximum degree at most $D$.
Protect a single vertex or a chordless cycle $C$. Suppose that
outside $C$ and a set $B$ of exceptions every vertex is a cut
vertex of $J$. Then at most $O_D(1+|B|)$ vertices of $J$ have
degree greater than two.
\end{lemma}
\begin{proof}
Assume $|J|>2$. Take a spanning tree containing a path spanning $C$.
Its leaves off $C$ belong to $B$ since deleting a leaf leaves
the tree connected. It has at most two leaves on $C$. The number
of branch vertices is bounded by the number of leaves. A tree edge
leaving $C$ starts at an endpoint of the protected path or at a
branch vertex. Thus we mark only $O_D(1+|B|)$ vertices by marking
the leaves, branch vertices, vertices in $B$ and both ends of all
tree edges leaving $C$.

Consider a vertex $u$ off $C$ which is neither marked nor next to
a mark in the tree. It has tree degree two. An extra edge at $u$
would bypass the first tree neighbor on the path to its other
endpoint. That neighbor also has tree degree two and lies outside
$B\cup C$. The extra edge would join the two pieces left by deleting
the neighbor, contrary to its being a cut vertex. Thus $u$ has
degree two in $J$ and has no neighbor on $C$.

Only the marked vertices and their tree neighbors can therefore
supply edges from outside to $C$. There are $O_D(1+|B|)$ such
edges. Inside $C$ the degree is at most two by chordlessness,
which gives the bound on $C$ as well.
\end{proof}

Take $m=N$, so both targets are $d$-regular. In the rest of the proof a discrepancy is a connected simple nonbipartite test that fails proportionality. Suppose there is a first discrepancy of order $k\le(1-\epsilon)N$ along a sequence, for a fixed $\epsilon>0$. Take $F$ with most edges at that order. Write
\[
\delta=h_H(F)-s h_G(F)=J_H(F)-sJ_G(F)\ne0.
\]
Since $q(F)$ is a nonnegative integer different from $s$,
\begin{equation}
h_G(F)\le|\delta|,\qquad h_H(F)\le(s+1)|\delta|.      \label{eq:ret4}
\end{equation}
In particular $F$ embeds as an induced subgraph of at least one target and $\Delta_F\le d$.

A leaf is impossible by minimality. Nor can there be a vertex $v$ whose
neighbors in $F-v$ can all reach one of them by even walks of length
at most $\sqrt N$. In that case $F-v$ would be connected and
nonbipartite. Indeed, the neighbors all remain connected, and a
bipartition would place them on one shore and extend across $v$.
Starting from this smaller proportional graph, attach $v$ by one
edge and add the other edges by \eqref{eq:ret2}. This would give
proportionality of $F$.

We claim that consequently $F$ has only $o_D(N)$ vertices above
degree two.

Apply Lemma~\ref{lem:balls} with $n=N$ and
$L=\lceil(\log(2N))^2\rceil$. This time keep every vertex.
Each piece has diameter $O((\log N)^2)$, and the set meeting all
crossing edges has size $O(N/\log N)$. Since $\Delta_F\le D$,
only $O_D(N/\log N)$ edges go between pieces. In each piece
call the vertices incident with these edges its boundary. The sum of
the boundary sizes plus the number of pieces is $o_D(N)$ since
every proper piece has nonempty boundary.

Consider a piece $J$ with boundary $B$ and diameter $a$. If $J$ is nonbipartite choose a shortest odd cycle $C$ in it, which is chordless. Otherwise protect any one vertex as $C$. Every vertex outside $B\cup C$ is a cut vertex of $J$. Indeed suppose $v$ is not one. Its full neighborhood is in $J$. The connected graph $J-v$ has diameter at most $D(2a+1)$. To see this, the balls about the at most $D$ neighbors of $v$ of radius $a$ in $J-v$ cover $J-v$ by shortest paths to $v$, and we can connect these balls by overlaps or adjacency. If $J$ is bipartite every path between neighbors has even length. Otherwise $J-v$ contains an odd cycle, and we can make any connection even within five times the new diameter plus one, using a short odd closed walk from a breadth-first tree. This would give the forbidden property, since the distances are $o(\sqrt N)$.

Lemma~\ref{lem:cut} gives $O_D(1+|B|)$ vertices of degree above
two in $J$. Only the boundary $B$ can gain degree when we pass
back to $F$. Summing over the pieces proves the sparsity claim.

Every induced embedding therefore requires
\[
            (d-2)k-o(N)\le d(N-k)
\]
edges to the outside, by summing the missing degrees in the copy.
By Section~\ref{sec:two-thirds}, $k\ge2N/3-o(N)$. This rules out
$d\ge5$. At degree four we must have $k=2N/3+o(N)$ and at degree
three $k\le3N/4+o(N)$. We handle both boundary cases.

\subsection{Shortcut moments at degree four}\label{sec:four}
Assume $d=4$. Uniformly over all induced embeddings in either target,
all but $o(N)$ outside vertices have four neighbors in the copy. We
will count the shortcuts these vertices make possible without applying
the fold rule backwards. Here $c_X$ denotes codegree in $X$.

Take a subtree of a spanning tree of $F$ on $\lfloor0.99k\rfloor$ vertices. Call a position ordinary if all vertices within distance five of it in $F$ have degree two. There are $k-o(k)$ ordinary positions by bounded degree. Let $\mathcal P$ consist of pairs $a,b$ of distinct ordinary positions in the subtree with even tree distance at least four. For an assignment $f$ of the positions of $F$ define
\[
T_X(f)=\sum_{\{a,b\}\in\mathcal P}
                                    c_X(f(a),f(b)).
\]
On injections this is at most $16k$, by counting ordered two-edge walks out of the selected positions. We claim that for $1\le j\le \lfloor k/1000\rfloor$,
\begin{equation}
\sum_{f:F\hookrightarrow H\ {\rm induced}} T_H(f)^j
             =s\sum_{f:F\hookrightarrow G\ {\rm induced}} T_G(f)^j .
                                                                    \label{eq:ret5}
\end{equation}

Expand the power as $j$ ordered choices of pairs, allowing repeats. For each pair attach a new vertex adjacent to its ends. Enforce induced injectivity only on the original positions of $F$ by edge inclusion-exclusion and kernel inversion. In each term with a proper quotient or proper edge addition there, the old graph is proportional by minimality or the choice of most edges. Loop terms vanish. For every new vertex, first attach it as a leaf, then add the second edge by \eqref{eq:ret2}, using the image of the even tree path as part of the odd bypass. The path remains a walk if positions are identified, and coincident endpoints require only the leaf. The total required order before the sublinear overhead is at most
\begin{equation}
k+j+0.99k/2+O(1)<N-\Omega(N).                \label{eq:ret6}
\end{equation}
If the final graph has no denominator the conclusion follows from divisibility. Otherwise all intermediate subgraphs map to $G$.

For the term with $F$ itself, begin with a single added vertex $y$ on the first pair. In this enlarged graph delete the second edge on the tree path from $a$ to $b$. Both its endpoints become leaves because the path has length at least four and $a$ is ordinary. The edge has an odd bypass along the rest of the path and $ayb$. Thus its deletion preserves connectivity and nonbipartiteness, the latter by replacing any use of the edge by that walk. Remove the two leaves, leaving a test of order $k-1$ and hence proportional. Attach the leaves again and restore the edge by \eqref{eq:ret2} within \eqref{eq:ret6}. This proves proportionality with the first additional vertex. Attach any others as before. This completes the proof of \eqref{eq:ret5}.

With $h=\lfloor k/1000\rfloor$, apply \eqref{eq:ret5} to
\[
(1-T/(16k))^h .
\]
Only the constant coefficient contributes to the difference of the two induced sums with multiplier $s$, so the difference is $\delta$. On embeddings with $T\ge k/100$ the weight is $\exp(-\Omega(k))$. We will bound the number of the remaining embeddings in either target $X$ by $\exp(-\Omega(k))h_X(F)$.

In each such embedding there are $\Omega(k)$ outside vertices $y$ with four contacts among ordinary positions of the subtree and with no contribution to $T$. Indeed the number of outside vertices is $k/2+o(k)$, all but $o(k)$ have four contacts, at most $4(0.01k+o(k))$ have any contact outside the selected ordinary positions, and at most $k/100$ participate in $T$. Two of the four contacts of each remaining $y$ have the same tree parity. Their tree distance must be two, with midpoint $v$ of degree two in $F$. Replace the image of $v$ by $y$. This preserves the injection and all required edges. It adds one or two new chords, according as $y$ saw the old midpoint or did not.

Choose one move for each such $y$. Retain at least $\kappa k$ moves for a fixed $\kappa>0$, all adding the same number of chords, with disjoint sets of centers and new chord endpoints and no two centers adjacent. This is possible greedily since degrees are bounded and each center can arise for at most four outside vertices. Fix one resulting list at each embedding. For any subset of $i$ moves the resulting map has exactly $i$ disjoint nontrivial stars of chords of the specified size. All unmoved contact positions stay fixed and no two new images are adjacent. To invert a change one chooses a center in each star (at most two choices) and its old image using a fixed neighbor (at most four choices). The original embedding and chosen moves are then known. Thus, writing $J_X^{\rm small}$ for the number of induced embeddings with $T<k/100$,
\[
h_X(F)\ge J_X^{\rm small}
                           (9/8)^{\lfloor\kappa k\rfloor}.
\]

Combining the two ranges of $T$ now gives by \eqref{eq:ret4}
\[
|\delta|\le \exp(-\Omega(k))(h_H(F)+s h_G(F))
                 \le \exp(-\Omega(k))(2s+1)|\delta| ,
\]
a contradiction since $\log(1+s)=o(N)$. This proves proportionality through every fixed fraction below one.

\subsection{An even cycle from two ears}\label{sec:ears}
For $d=3$ we need more information about the form of a first discrepancy.
We prepare a graph lemma. We give the structural details because near
equality we will use the actual subdivision that gives the length bound.

\begin{lemma}\label{lem:ears}

Let $g\ge5$ be odd. In a simple subcubic graph on $k$ vertices with no odd cycle of length less than $g$, either there is a homomorphism to $C_g$ or there is an even cycle of length at most
\[
\frac{2(k+2)}3 .
\]

\end{lemma}
\begin{proof}

In a 2-connected graph, if a 2-connected subgraph is proper, one can add a path with distinct endpoints on it, having all internal vertices and all edges outside it. Such a path is called an ear. Indeed use a missing edge or a component of the remaining vertices, which must attach in at least two places. In a subcubic graph both endpoints have degree two in the old subgraph.

A theta consists of three internally disjoint paths between two distinct vertices. Every theta with no odd cycle shorter than $g$ maps to $C_g$. If all lengths have the same parity the theta is bipartite. Otherwise choose a shortest path of each parity. Together these make an odd cycle of length at least $g$, which maps to $C_g$ by going around once and inserting backtracks. The remaining path follows its same-parity counterpart with backtracks inserted.

Start with a minimal subgraph $X$ that cannot be colored by $C_g$, assuming there is one. It is connected and has no cut vertex, since colorings of pieces at a common vertex can be matched there by rotating the colors. It is not a single edge, a cycle or a theta. Start with a cycle and add two successive ears. The first addition creates a theta. The second joins either two different path interiors of the theta or two points on a single path interior.

\begin{itemize}
\item The first possibility produces a subdivision of $K_4$.
\item The second possibility produces two disjoint cycles joined by two internally disjoint connecting paths with distinct endpoints on each cycle. Call this the two-cycle configuration. One cycle consists of the new ear and the part it parallels. The other consists of the other two paths of the theta.
\end{itemize}

Either configuration with $v$ vertices has $v+2$ edges. In a subdivision of $K_4$ the space of binary even-degree edge sets has dimension three. The subspace of even cardinality has dimension at least two. Take any two-dimensional subspace there. Every nonzero member is a single cycle because the graph is subcubic and has no two vertex-disjoint cycles. Each edge occurs in zero or two of the three nonzero members. Thus one even cycle has at most $2(v+2)/3$ edges.

In the two-cycle configuration, if either of the two cycles is even, let its length be $q$ and let $m=v+2$ be the total number of edges. If $q\le 2m/3$ we are done. Otherwise use the shorter of the two arcs on that cycle between the attachments and both connecting paths. If the opposite cycle is odd, one of its two arcs completes an even cycle. Its length is at most $m-q/2\le2m/3$. If the opposite cycle is even it already has length at most $m-q$. Therefore either a subdivision of $K_4$ or a two-cycle configuration having an even local cycle proves the bound.

We may assume $X$ contains neither of the configurations just shown to suffice. We have two vertex-disjoint odd cycles joined in a ring. In general take $r\ge2$ disjoint odd cycles, each with two distinct designated attachment vertices. Join successive cycles in cyclic order by internally disjoint paths of positive length between their consecutive attachment vertices, with no internal vertex on any cycle. For $r=2$ these are the two connecting paths. We explain why the only possible further ear creates another odd cycle entirely along a single connecting path.

\begin{itemize}
\item If an endpoint of an ear lies in the interior of one arc of a designated cycle between its attachment vertices, take the theta given by its two arcs and a route around the rest of the ring. If the other endpoint is outside the first arc, choose the route to include it whenever needed. The ear then joins different theta path interiors and creates a subdivision of $K_4$. If both endpoints lie in the same arc, the ear gives a new local cycle there. The opposite arc of the original cycle together with a route around the rest of the ring gives a disjoint second cycle. By changing the route across another odd cycle we can give that second cycle even length. The two unused ends of the first arc are the connecting paths. This gives the excluded two-cycle configuration.
\item Suppose the endpoints lie inside two different connecting paths. Between the endpoints there are two routes along the ring in opposite directions, each passing through at least one of the designated cycles. Use one designated cycle on the first route as a local cycle. The ear and the second route form a disjoint cycle, which we can make even by the choice of arc on a designated cycle there. The remaining pieces of the first route link the two cycles as before.
\item The only other possibility has both endpoints inside the same connecting path. The ear and the subpath between its endpoints give an additional cycle. If it is even, it and any old cycle form the excluded configuration by following both directions along the ring. If it is odd the enlarged graph is precisely another ring with one more designated cycle.
\end{itemize}

There are no other possible endpoints because an attachment already has degree three. By repeatedly adding ears we obtain all of $X$ in this form.

Let the sum of the connecting path lengths be $c$, the sum of the designated cycle lengths be $l$, and $v=|X|=l+c-r$. In fact $c<g-1$. Otherwise fix a $C_g$-coloring on each designated cycle, recording the difference between the two attachment colors in the direction of traversal. All increments on the $c$ connecting edges may be chosen independently to be $+1$ or $-1$. Their sum can be any residue modulo $g$ when $c\ge g-1$. Choose it to cancel the sum of the recorded differences. Rotating each individual coloring successively now closes the ring, a contradiction.

For a cycle going around the ring choose one of the two arcs on each designated cycle. Precisely half the choices give even length. Conditioned on even length each arc at each individual cycle occurs half the time, because there is a different odd cycle at which to switch parity. Thus some even cycle has length at most $c+l/2$. We have
\[
6\left(c+\frac l2-\frac{2v}3\right)
                    =2c-l+4r
                    \le 2(g-2)-r(g-4)\le4.
\]
This gives the bound with room to spare, since $v\le k$.

\end{proof}

\subsection{The shape of a cubic discrepancy}\label{sec:three}
Assume $d=3$. We can now use odd detours in both directions. Set
\[
             L=2\lfloor N-k-N^{9/10}\rfloor.
\]
We have $L\ge\epsilon N$ for large $N$. An edge can be deleted if
an odd walk of length at most $L+3$ joins its ends avoiding it,
provided the starting graph maps to $G$. On graphs through order $k+1$
this preserves the ratio by Section~\ref{sec:retract}, with room for
the $O(N^{3/4})$ overhead. It preserves connectivity and nonbipartiteness,
since the odd walk can replace the edge on any odd closed walk.

No nonbipartite discrepancy at order $k$ can map to $C_g$. Indeed,
a leaf could be removed. At a vertex of degree at least three, two
neighbors would have the same image, so identifying them is a fold
onto a smaller graph mapping to $C_g$, contradicting minimality.
The only remaining possibility is an odd cycle, which is either
$C_g$ or folds to a shorter odd cycle of length at least $g$ with
an attached leaf.

In any subcubic discrepancy of order $k$ every vertex of an even cycle of length at most $L$ must have degree three. Deleting an edge there otherwise gives a leaf. Two such cycles cannot meet. In a subcubic graph distinct meeting cycles have a vertex with a common incident edge and two different continuations. Delete the two distinct edges there, using the rest of the respective cycles. Each detour avoids the other deleted edge, and we get a leaf again.

Delete one edge of each of the disjoint even cycles of length at most
$L$, obtaining a discrepancy $F_0$ with no such cycle and of minimum
degree at least two. The detours still work by disjointness. There
are only $o(N)$ vertices of degree three by Section~\ref{sec:sparse}.
Take a subgraph $X$ of $F_0$ minimal among those admitting no map to
$C_g$. It is connected, has minimum degree two, and cannot be a cycle
since all odd cycles have length at least $g$. It has no cut vertex,
by rotating colorings at a cut vertex. Thus it contains a cycle with
an ear, hence an even cycle. In particular $|X|>L$.

This forces $g\to\infty$. Otherwise, suppress all maximal paths whose
internal vertices have degree two in $X$. Each path has length less
than $g-1$, since any two endpoint colors extend along a path of length
at least $g-1$ by taking steps $+1,-1$ modulo $g$. A coloring of the
proper subgraph remaining after deleting its interior would extend,
contradicting minimality. The number of paths is at most three times
the number of degree-three vertices, hence $o(N)$. This contradicts
$|X|>L$ if $g$ is bounded.

Lemma~\ref{lem:ears} gives $L<2(k+2)/3$, so $k\ge3N/4-o(N)$. In any induced embedding of $F$, each of its $k-b$ degree-two vertices, where $b=o(N)$ counts its degree-three vertices, needs an exterior edge, so $k-b\le3(N-k)$. Hence
\begin{equation}
k=3N/4+o(N),\qquad L=(2/3+o(1))k .                     \label{eq:three5}
\end{equation}
Moreover \textbf{all but $o(N)$ outside vertices have three neighbors in the copy}. This holds uniformly over induced embeddings in either target.

Use the proof of Lemma~\ref{lem:ears} on $X$. It supplies a subdivision
$S$ of a four-vertex cubic multigraph with six edges in one of the
following forms.

\begin{itemize}
\item A subdivision of $K_4$.
\item Two vertex-disjoint cycles joined by two paths with disjoint interiors and distinct endpoints on each cycle, with at least one of the cycles even.
\item In the remaining case the minimal subgraph is a ring of $r\ge2$ disjoint odd cycles with two attachment points each. Write $\ell$ for their total length, $c$ for the sum of the intervening path lengths, $v=\ell+c-r\le k$. The ring argument gives $c<g$, $\ell\ge rg$, and $c+\ell/2>L$. Since $g\to\infty$ we have $r=o(k)$, so $c\ge k/3-o(k)$ by \eqref{eq:three5}, and then $g\ge k/3-o(k)$. Hence $r=2$, giving the same four-vertex form with both local cycles odd. Here $v\ge 3c-2=k-o(k)$.
\end{itemize}

In the first two cases the proof gives an even cycle of length at most $2(v+2)/3$, where $v=|S|$, so again $v=k-o(k)$. Thus $|E(S)|=v+2=k+o(k)$ in all cases. Also $S$ is nonbipartite and
\begin{equation}
2g\le k+2.                               \label{eq:three6}
\end{equation}
In the second case the two cycles cannot both be even since $2L>k+2$. The odd one has length at most $k+2-L$. The third case has two disjoint odd cycles. In the $K_4$ case the four triangle subdivisions have total length $2(v+2)$ and evenly many are odd. All even is impossible by $4L>2(k+2)$. If two are odd their total length is less than $2(v+2)-2L<k+2$. If four are odd use their average.

Glue two copies of $C_g$ along a path with three vertices. The resulting connected nonbipartite graph has order $2g-3<k$ and is simple. If $w_X(a)$ counts extensions of a pinned triple on this path then both $\sum_a w_H(a)$ and $\sum_a w_H(a)^2$ are $s$ times the corresponding sums for $G$. For the first equality use the definition of $s$. Cauchy–Schwarz and $\sum w_G(a)^2\le(\sum w_G(a))^2$ give
\begin{equation}
0\le s\le N^3.                           \label{eq:three7}
\end{equation}

\subsection{Three contacts in the double cover}\label{sec:contacts}
The subdivision accounts for almost all positions of $F$. We show
that many outside vertices give a choice of two images for a midpoint
of a path in any induced embedding.

We will use shortest paths in the bipartite double cover of $S$. Its vertices are $(u,i)$ with $u\in S$, $i=0,1$. An edge changes the second coordinate. The distance between two vertices in layer zero is precisely the shortest length of an even walk between their projections in $S$. The cover is connected since $S$ is connected nonbipartite. Every edge lies on a cycle by lifting cycles in $S$, so it has no bridge.

\textbf{Packing claim.} After a subsequence there are $\Omega(k)$ vertices $x$ of $S$ with the following property. Any triple of positions in $S$ including $x$ has two positions joined by an even walk in $S$ of length at most $L$.

To see this, divide every length by $k$. Pass to a subsequence with the same four-vertex description, the same six length parities and convergent normalized lengths on the six paths. The metric graph for the cover has eight branch vertices, twelve paths and total length tending to two. Its limit is the graph with these limiting lengths, contracting zero-length edges. Distances of convergent points converge, since distances before contraction are minima over a fixed finite set of routes. This can also be seen by splitting the few edges at the selected points first.

The limit is connected, has total length two and has no bridges. A surviving edge has an alternate route even after contraction, or is a loop. It has a vertex of degree at least three. In fact the zero-length subgraph on the four base vertices has at most one independent cycle. Every cycle there must be odd by the lower bound on even cycle lengths. In the $K_4$ description two distinct cycles meet and their union contains an even cycle. In the two-cycle description disjoint zero-length cycles would have to be both local cycles, excluded by the even length bound or by $g\ge k/3-o(k)$ in the ring case. Intersecting cycles would again contain an even cycle. In the eight-vertex description the zero-length edges therefore lose at most one cycle on contraction, since an odd cycle has just one doubled lift. The original connected graph had cycle rank $12-8+1=5$. The limit cannot be a single circle.

At any point $u$ of that metric graph the open ball of radius $1/3$ has length at least $2/3$. If the eccentricity of $u$ is less than $1/3$, the ball has length two. Otherwise the level set at almost every radius between zero and $1/3$ has at least two points. A single level crossing in the interior of an edge would make that edge a bridge. Integrating the level-set sizes gives length, since on the edges, split first at $u$ if needed, the distance is piecewise linear of slope $1$ or $-1$. At a branch vertex the inequality is strict by the initial radii. By continuity it remains strict on a small interval in an incident edge, since every level set has length zero.

Three points pairwise at distance at least $2/3$ have disjoint open balls of radius $1/3$. They cannot include a point of a fixed closed subinterval of positive length inside that interval, because the total length is two. Along this subinterval in the approximating graphs, take the projections of vertices of layer zero. There are $\Omega(k)$ of them by alternation on a path. If the claim at these positions failed infinitely often, a converging subsequence of bad triples would contradict this ball calculation, by \eqref{eq:three5}.

Fix an induced copy of $F$ in either target $X$. Call a vertex of $S$ ordinary here if its radius-six neighborhood in $F$ is on a path of degree-two vertices of $F$ and does not meet a branch of $S$. We lose only $o(k)$ vertices throwing out the others, by Section~\ref{sec:sparse}, bounded degrees and $g\to\infty$. For the latter note that $F$ may still contain short even cycles, but every vertex of such a cycle has degree three. Throw out also all positions of $F$ outside $S$.

Each of the $\Omega(k)$ retained positions of the packing claim has a neighbor outside the copy. Thus $\Omega(k)$ distinct outside vertices have all three neighbors among retained ordinary positions of $S$ (not necessarily all three in the packing interval), and at least one in that interval. Here we used the fact that all but $o(N)$ outside vertices have three neighbors in the copy and the fact that the discarded positions account for only $o(k)$ incidences. At each such outside vertex $y$ choose two distinct neighbors $a,b$ with a shortest even walk $W$ between them in $S$ of length at most $L$. Such a walk comes from a simple path in the cover.

\textbf{Claim.} Its length is two. Add one new position to $F$ for $y$, adjacent first only to $a$ and then also to $b$. The enlarged graph maps to $G$. This is clear for $X=G$, and for $X=H$ its embedding gives a positive count so the prefix implies the same. The second edge is covered by the odd detour using $W$. Therefore the enlarged graph has the discrepant ratio of $F$.

Every edge of $S$ occurs at most twice in $W$, because it has just two lifts. The edges used once contain a simple path from $a$ to $b$, by degree parity. Its length is not one because of the triangle with $y$ and the map to $G$. If its length is two then $W$ has length two by minimality. Otherwise its second edge has both endpoints internal and of degree two in $F$, by ordinariness at $a$. Delete this edge. It has an odd bypass of length at most $L+1$ by going around the rest of $W$ and the two new edges. This bypass avoids the edge since it was used only once. Its two endpoints become leaves. Removing both leaves leaves a nonbipartite discrepancy of order $k-1$, impossible. This proves the claim.

We have thus found $\Omega(k)$ pairs consisting of a position $v$ of degree two in $F$ and an outside vertex $y$ adjacent to both its neighbors. The third neighbor of $y$ lies at some other position $w$ in the copy, distinct from $v$ since a triangle is impossible. It is not adjacent to $v$ in $F$. Replacing the image of $v$ by $y$ keeps an injection realizing all edges and creates exactly one extra edge, the chord $vw$.

Thin these replacements to at least $\kappa k$ options for a constant $\kappa>0$ such that their pairs of positions $\{v,w\}$ are disjoint and no two chosen centers $v$ are adjacent in $F$. This is possible greedily with a bounded loss. In particular any fixed $v$ has at most three candidate outside images and any $w$ is used by at most three outside vertices. The same lower bound applies at every induced embedding in either target for all large orders along the subsequence. Choose one such list at each embedding.

For any $j$ simultaneous replacements from that list we obtain an injection with exactly $j$ chords. Indeed no required edge has both endpoints moved, all designated $w$ stay fixed, and the new images have all three neighbors in the original copy. Each resulting map determines its set of chords. To reverse the changes choose one endpoint per chord as the moved position, then one of at most three old images there using a fixed neighbor. Thus there are at most $6^j$ preimages including the chosen moves. The list can be fixed without repeated options at one outside vertex. Consequently
\begin{equation}
h_X(F)\ \ge\ J_X(F)\sum_{j=0}^{\lfloor\kappa k\rfloor}
                          \binom{\lfloor\kappa k\rfloor}{j}6^{-j}
                = J_X(F)(7/6)^{\lfloor\kappa k\rfloor}.              \label{eq:three8}
\end{equation}

Since $\delta=J_H(F)-sJ_G(F)$, equations \eqref{eq:ret4},
\eqref{eq:three7} and \eqref{eq:three8} give
\[
  1\le (2s+1)(6/7)^{\lfloor\kappa k\rfloor}=o(1).
\]
This proves proportionality on connected nonbipartite tests through
every fixed fraction below one at all degrees $d\ge3$ when $m=N$.

\subsection{Completing the regular graph}\label{sec:match}
The last step converts proportional counts into an isomorphism using
only partial information about missing neighborhoods. First $s>0$.
Indeed $H$ has an odd cycle of length at most $\max(3,2N/d)$ by the
degree count of Section~\ref{sec:multiplier}. This length lies in the
range of proportionality.

We first describe a useful choice of positions to delete.

Let $X$ be connected simple $d$-regular of order $N$, with $3\le d\le D$ and $D$ fixed. We can retain a connected induced subgraph $B$ by deleting $t\ge c_D N$ vertices mutually at distance at least three, for all sufficiently large $N$. If $X$ is nonbipartite we can require $B$ nonbipartite.

If an odd cycle is required, protect a shortest one as $C$.
It is chordless since a chord would yield a shorter odd cycle.
Otherwise protect a single vertex. Choose a maximal set $T$ of
deletions outside $C$ satisfying the distance condition and leaving
the graph $B$ connected. Put $t=|T|$.

Except for $O_D(t)$ remaining vertices within distance two of $T$
in $X$, every vertex of $B$ still has degree $d\ge3$. Outside $C$
each such vertex must be a cut vertex of $B$, since otherwise
we could add it to $T$. Lemma~\ref{lem:cut} applied to $B$ with
these distance-two neighborhoods as exceptions yields
\[
                  N-t-O_D(t)\le O_D(1+t).
\]
Thus $t=\Omega_D(N)$. This argument counts the vertices of $C$
as well, so no separate estimate on the length of the protected
cycle is needed.

Apply the deletion argument with $X=G$ and let $Y=H$. Take
$\eta_D>0$ sufficiently small and use
\[
 h_Y(F)=s h_X(F)
\]
for all connected nonbipartite $F$ of order at most $(1-\eta_D)N$.

On the same family this proportionality holds for the number of induced injections. Indeed apply kernel inversion and inclusion-exclusion on missing edges. Quotients with a loop do not contribute, and all other graphs still meet the connectivity and any nonbipartiteness requirement.

Use $B,T$ as above, retaining the odd cycle if necessary. Exactly $dt$ vertices of $B$ have degree $d-1$, and the others have degree $d$. In every induced injection of $B$ into either target, the $t$ outside vertices have total degree $dt$, all needed to supply the deficits. Thus they form an independent set and their neighborhoods partition those $dt$ named deficient positions into $t$ blocks of size $d$. Count the injections inducing each partition in $Y$ minus $s$ times the same count in $X$, giving a function $w$.

To prescribe some blocks, append one vertex per prescribed block with that precise neighborhood and no further edges. The number of induced injections of this graph equals the number of original injections whose partition contains all the prescriptions. Each specified outside vertex is uniquely determined when it exists. The support of $w$ has size at most $2ND^N$, by
following a spanning tree of $B$. As in the proof of
Lemma~\ref{grow:cycle}, Corollary~\ref{cor:partition} applies
with $n=N$, $t\ge c_D N$ and $A=2D$, since $2N\le2^N$. If $w$ were nonzero, a prescription of at most
$t-\lceil\eta_D N\rceil$ blocks would have nonzero weight for
small enough $\eta_D$. The resulting test is connected, retains
the protected odd cycle and has order at most $(1-\eta_D)N$.
This contradicts proportionality of induced counts.

Hence $w=0$. The canonical partition in $X$ occurs also in $Y$
and specifies every remaining adjacency. This proves isomorphism.
Proportionality then gives $s=1$ by a test with positive count,
for instance $B$.

This finishes Theorem~\ref{thm:residual} and hence
Theorem~\ref{thm:ratio}.\qed

%% file: fix.tex
\part{A fixed divisor}\label{fix:part}

\section{Plan of the fixed-divisor proof}\label{fix:plan}

We prove Theorem~\ref{thm:fixed}. Throughout this part the divisor
$G$ is fixed. The dividend $H$ can have vertices of arbitrarily large
degree and need not be connected. We write $L=\log(2N)$ and use
$L^{O(1)}$ for a bound polynomial in $L$, including a constant
factor. Constants can depend on $G$. Later we choose a bound
$\kappa$ on the orders of certain balls, held fixed as $N$ tends to
infinity. We specify which estimates are uniform in $\kappa$.

Suppose first that every test through $\lfloor N/2\rfloor$ passes.
Lemma~\ref{lem:gcd} allows us to cancel the uniform factor of $G$
for large enough $N$. We continue to write $G,H,m,N$ for the
resulting graphs and orders. Passing through half the new order
still holds. Every witness for these graphs works at the original
orders with at least the same proportional saving. If $m=1$ the
product conclusion is immediate. Otherwise put
\[
             Q=\widehat G=\prod_{P\in\mathcal P}P^{f_P},
             \qquad W=\widehat H .
\]
Every displayed prime is nonuniform. We call an individual coordinate
of a specified prime type a \emph{slot}. By
Proposition~\ref{prop:factor} slots and their class projections are
intrinsic up to permutations and isomorphisms.

Our first step is to compare a fixed prime factor with a target
missing it. Sections~\ref{fix:words} and~\ref{fix:moments} give the
algebraic tools for this comparison, and
Sections~\ref{fix:compare}--\ref{fix:local} carry it out.
We build tests with a small number of named vertices. At one chosen
placement in the target the pinned count is a unit modulo a large
prime $p$. At every placement in the fixed graph it vanishes modulo
$p$. We remove the names using a Gram matrix. The cost of this
comparison will have two consequences.
\begin{enumerate}
\item Every ball of any fixed, sufficiently large radius about a
nonisolated vertex of $W$ must contain $Q$ as a direct factor.
\item If a prime multiplicity is deficient, a component with minimum
multiplicity must have radius at least $\delta N$, for some
$\delta>0$ depending only on $G$.
\end{enumerate}
The second assertion makes it possible to choose small balls all
along long paths. In Sections~\ref{fix:paths} and~\ref{fix:detect}
we start at a small ball near a center and follow its slots
through other small balls. A slot fails to be global if it
fails a local extension test or reaches the same place in two
different ways. We detect both failures with pairs of paths. For
ordinary factors there is also a test with odd return paths, to read
the action of the exchange of shores.

Two features are important for the constant in the order bound.
We charge a pair of paths only up to the first failure of its slot.
At an intermediate distance, every slot still being followed
enlarges the sphere available to pay for the paths. Also, we remove
the names by a weighted pairing that uses the long paths only once.
Sections~\ref{fix:select} and~\ref{fix:finish} combine these
savings to leave a margin proportional to the radius.

\subsection{Named vertices and graph operations}\label{fix:conventions}

We use the conventions of Section~\ref{sec:base}. Gluing graphs at
named vertices multiplies their pinned counts, with all other
vertices fresh. Forgetting a name sums its image over actual
vertices, so in class notation this sum includes the class weights.
A tuple of names can have repeated images. All test graphs are
simple. Repeated edges in a gluing are suppressed. We use distinct
vertices for distinct free summation indices.

Some intermediate calculations use linear combinations. We will
always explain how to choose an individual graph. In particular a
linear combination which is zero modulo $p$ on the divisor need
not give a single test which is zero there. We will arrange the
required vanishing separately for every graph used in such a sum.

\input{fixwords}
\input{fixmoments}
\input{fixcompare}
\input{fixread}
\input{fixlocal}
\input{fixpaths}
\input{fixdetect}
\input{fixfinish}

%% file: fixwords.tex
\section{Short operations on pinned counts}\label{fix:words}

We need two forms of control over pinned counts. We will force an
image into a prescribed orbit on a fixed graph, while keeping at least
one possible image on a variable graph. Later, on a bounded list of
fixed graphs, we will prescribe entire arrays of residues at once.
Both operations use products of a few fixed matrices.

\subsection{Separating placements by positive tests}\label{fix:positive}

This first step is a variant of the orbit argument for labeled
graphs~\cite{lovasz}. We need positivity as well as spanning, since
a test must still admit a map at the other target. A list is a
specified nonempty union of classes to which a summation vertex can
be restricted. In an ordered graph it is on one specified shore.

\begin{lemma}\label{fix:pin}
Let $Z$ be fixed, ordinary or ordered, with an optional list.
For a fixed tuple of named vertices, pinned counts span over $\Q$
all functions on placements of their classes invariant under the
list-preserving automorphisms of $Z$. We may take the following
tests.
\begin{enumerate}
\item Each name is attached by paths with fresh interiors, of a
common prescribed sufficiently large odd length. There are no edges
between names.
\item In the ordered case the rest of the test maps to an edge
meeting the list if present. In the ordinary case it maps to an odd
cycle of any prescribed length at least three, with the list
restrictions at just one color of that cycle.
\end{enumerate}
The order is bounded by a constant depending on $Z$ and the tuple
length times the sum of the path length and, if used, the cycle
length. For a nonempty tuple we may take every component to meet a
name and each name to have an incident path.
\end{lemma}

\begin{proof}
For ordered $Z$, take a copy of $Z$ as an auxiliary graph. In a
linear combination require injectivity on each shore, by
inclusion-exclusion on pairs, identifying vertices within a shore.
Require auxiliary vertices from the list to take values in the
list. The surviving maps into $Z$ are the list-preserving
automorphisms, since a bijection preserving edges must preserve the
whole relation.

For ordinary $Z$ use the product of the chosen cycle and $Z$, with
cycle positions as colors. Require injectivity within each color
and the list conditions at one color. Between adjacent colors the
two bijections preserve the entire incidence matrix, by equality
of the number of ordered incident pairs. Bijections two steps apart
therefore agree on classes. The cycle is odd, so all induce the same
class automorphism, which preserves the list. Conversely one can
use any such automorphism, lifted to actual vertices, at every
color. These auxiliary graphs are connected, and remain so after
the identifications.

Against a full opposite shore, or one full color, specify each
name's class by its incidences and nonincidences. On the surviving
auxiliary maps each incidence can be expressed as a rational linear
combination of counts of paths of the indicated length to indexed
auxiliary positions. Indeed for a real symmetric adjacency matrix
$A$ the column spaces of $A$ and $A^{2s+1}$ agree by diagonalization.
For a bipartite graph take the corresponding off-diagonal blocks.
Coefficients at the identity placement work at every surviving map
by invariance under the common class automorphism and permutations
of twins. Use separate interiors in products of these expressions.
Every specified class has a neighbor, so we can retain at least
one path per name in every term. Expanding before imposing the
identifications gives a nonzero constant times the desired orbit
indicator. All identifications preserve the asserted coloring.
\end{proof}

All these tests are positive at arbitrary placements on a connected
target of the same kind if the lengths are sufficiently large
compared with its ordered diameter, using the cover in the ordinary
case. Indeed the auxiliary vertices can collapse to one edge or to
a closed odd walk through a list point, and the paths can then be
filled independently. In an ordered graph, bounded lengths suffice
if the names are within bounded distance of a common edge meeting
the list when present.

We also apply the lemma to products of fixed primes, with repeated
marks and the Cartesian product list. The corresponding evaluations
are products of evaluations on the factors. By
Proposition~\ref{prop:factor} equality of marked orbits amounts to
equality of multisets of marked prime types. This holds with the
list as well, since projection of the nonempty product list
recovers each coordinate list. Thus evaluations indexed by
distinct such multisets for one product are linearly independent
as functions of the test. For instance, equality of ratios of
two evaluations on $P$ and two on $P'$ would give equality
of the crossed products on the single target $P\times P'$.
All product comparisons below have this form or use powers
of one fixed prime.

\subsection{Positive words}\label{fix:expansion}

The following consequence of strong approximation and expansion
allows the graph operations to proceed only in the forward
direction. Write $\mathcal S=\prod_i\mathrm{SL}_{k_i}$, with each
$k_i\ge2$ fixed. A word means a product with repetitions allowed.

\begin{lemma}\label{fix:walk}
Suppose $\Omega\subset\mathcal S(\Q)$ is finite and the group
generated by $\Omega\Omega^{-1}$ is Zariski dense in $\mathcal S$.
For every sufficiently large prime $p$, every $e\ge1$ and every
$s\ge C_\Omega e\log p$, all elements of
$\mathcal S(\Z/p^e\Z)$ are products of exactly $s$ members of
$\Omega$ reduced modulo $p^e$.
\end{lemma}

\begin{proof}
Invert the finitely many denominator primes. By strong
approximation, in the form of Nori~\cite[Theorem~5.4]{fixnori}
(see also Matthews, Vaserstein and Weisfeiler~\cite{fixmvw}),
the difference group has open adelic closure outside those primes.
Indeed it is finitely generated and the complex group is connected
and simply connected, being a product of special linear groups.
Hence the closure contains the full local groups outside a finite
set. Reduction gives the full product modulo $p^e$ there, since
elementary matrices over this local ring lift.

Apply Salehi Golsefidy~\cite[Theorem~1]{fixsalehi} to the fixed
symmetric set of differences, embedded as block diagonal matrices.
The group is infinite and the connected Zariski closure is
perfect. Thus there is a uniform spectral gap on the reductions
at prime powers. If $T$ averages the left translations by $\Omega$,
then $TT^*$ averages their differences with fixed positive weights.
Its Dirichlet form dominates a fixed positive multiple of that for
the symmetric set. Thus $T$ has norm at most $1-c$ on mean-zero
vectors, with $c>0$ uniform. Starting at the identity, the error
from uniformity in counting-measure $\ell^2$ after $s$ steps is at
most $(1-c)^s$. This is less than the reciprocal of the group
order for the stated lengths since the order is at most
$p^{e\sum_i k_i^2}$. Every entry is then positive.
\end{proof}

Given invertible rational operations in these blocks, normalize
each by replacing a block $A$ by
\[
               (\det A)^{-a/k_i} A^a
\]
for a common multiple $a$ of the dimensions. Undoing this
normalization in a word gives a nonzero scalar in each block at
large primes. If the normalized generators are dense, adjoining
the identity to them gives the hypothesis of Lemma~\ref{fix:walk}.
This realizes any desired special linear actions projectively,
with $O(e\log p)$ original operations.

\begin{lemma}\label{fix:dense}
Let $M,D$ be rational block diagonal matrices. Each block of $M$
has positive entries and is diagonally similar, by a positive
diagonal, to a symmetric positive definite matrix. Let $D$ be
positive diagonal, with all
ratios of distinct diagonal positions within a block different
from one and pairwise distinct across all ordered pairs in all
blocks. The normalized operations $M,MD$ generate a Zariski dense
subgroup of $\mathcal S$. The same holds for $M,D$. In the latter
case we can prescribe special linear actions at precision $p^e$
using words with the \emph{same counts of both letters} for all
prescriptions, of length $O(e\log p)$.
\end{lemma}

\begin{proof}
All the matrices $M,MD,D$ are diagonalizable with positive real
spectrum in each block. The Zariski closure of powers of a
determinant-normalized matrix of this kind contains all its real
powers. A polynomial on the powers is a finite sum of exponentials
with positive bases, and the Vandermonde determinant gives the
assertion from the integer powers. Thus in both cases the closure
contains $M$ and $D$ up to determinant normalization by positive
scalars. In its Lie algebra take the logarithm of the normalized
$M$ and conjugate by powers of the normalized $D$. Another
Vandermonde argument isolates each off-diagonal matrix unit with
nonzero coefficient, block by block. The directed support of the
logarithm in each block is strongly connected, as otherwise its
exponential would be block triangular after reordering. Brackets
along paths and then of opposite matrix units give the entire
product Lie algebra. This proves density by connectedness.

For the last assertion write $U,V$ for the rational normalized
powers of $M,D$. Let $\Omega_b$ contain all words with $b$ copies
of each, and let $E_b$ be the algebraic closure of the group
generated by $\Omega_b\Omega_b^{-1}$. Common suffixes give
$E_b\subset E_{b+1}$. Prepending either generator and padding on
the right gives $UE_bU^{-1},VE_bV^{-1}\subset E_{b+1}$. Thus the
Lie algebras stabilize to an ideal of the full product Lie
algebra, by invariance under the dense group.

In every block the trace of $UV^tU^{-1}V^{-t}$ equals
\[
                 \sum_{i,j} U_{ij}(U^{-1})_{ji}
                              (V_{jj}/V_{ii})^t .
\]
Some off-diagonal coefficient is nonzero, since $U$ is positive
and its inverse cannot be diagonal. The transposed coefficient
is then nonzero as well by diagonal similarity to a symmetric
matrix. The largest active ratio is greater than one and cannot
cancel. For large integer $t$ the absolute trace exceeds the
dimension, so the projection has infinite order. This commutator
is a difference of words in $\Omega_b$ after padding for $b\ge t$.
An algebraic group has finitely many components, so each Lie
projection is nonzero. Simplicity of the special linear Lie
algebras now gives the whole ideal, even for isomorphic factors.
For some fixed $b$, Lemma~\ref{fix:walk} applies to $\Omega_b$.
Undoing normalization costs a scalar in each block depending
only on the letter counts.
\end{proof}

\subsection{Moving a name and forcing an orbit}\label{fix:move}

We give the graph implementation. Work first on an ordered prime,
with a bounded tuple of previously placed names. A new position
on one shore ranges over a domain cut out by incidences or fixed
walks from the tuple. Use one coordinate for each stabilizer orbit
on classes in that domain. A test with the tuple and the moving
name multiplies a pinned vector by a diagonal.

We can obtain a single positive diagonal $D$ satisfying
Lemma~\ref{fix:dense}. For example, equality of two ratios as
functions of the test would, after cross multiplication, identify
two different unordered pairs of marked types. This contradicts
Lemma~\ref{fix:pin} on the square. The same proof works across
different prime types, or across different already marked types,
using the appropriate products. Take finitely many separating
positive tests and glue them in multiplicities $1,h,h^2,\ldots$.
After taking real logarithms, each forbidden equality excludes
the roots of a nonzero polynomial in $h$. A fixed positive integer
$h$ suffices for all.

For a move from $u$ to $v$ take a fixed number $J$ of internally
disjoint paths of a fixed even length $2l$ and put
\[
           M_{v,u}=\big((A^{2l})_{v,u}\big)^J w(u).
\]
Here $A$ is adjacency, and $w(u)>0$ on the domain is the product
of the counts imposing its conditions at the old endpoint. Use
actual vertices or include class sizes in the summation. The
new endpoint is restricted at the next move or at final pinning.
Choose $2l$ so all entries on the fixed shore are positive.
Before the weights, the matrix is positive semidefinite on any
target by the tensor power Gram formula. On the fixed classes it
is positive definite for large enough fixed $J$. Indeed the Gram
vectors before the tensor power are nonzero and nonproportional
for distinct classes, by equality of the kernels of $A$ and
$A^l$ and the binary incidence rows. After normalizing their
lengths the Gram matrices of the tensor powers tend to the
identity. The orbit-constant restriction is therefore positive
definite in the diagonal inner product of the summed weights.

On the variable target ensure the diagonal tests are positive
on the whole domain by the distance convention after
Lemma~\ref{fix:pin}. Set $U=\im M$ there. Both $M$ and $MD$
preserve $U$ invertibly over $\Q$. For $M$ use self-adjointness.
For $MD$, if $v\in U$ and $MDv=0$, then $Dv$ is orthogonal to
$U$, so $v=0$ by positivity. These assertions persist modulo
$p$ if we protect the ranks of $M,M^2,MDM$ by nonzero minors.

Start the word at $M{\bf1}$, protecting its nonvanishing as well.
By Lemmas~\ref{fix:walk} and~\ref{fix:dense}, with $O(\log p)$
moves we can take this vector to any prescribed orbit axis
on the fixed target. Dimension one requires no further move.
On the variable target the output $r\in\im M$ remains nonzero.
Write $M=K\diag(w)$ with the domain weights above. Since
$\rank M^2=\rank M$ modulo $p$, we have $Mr\ne0$, hence
$\diag(w)r\ne0$. Pin the last endpoint, including its domain
condition, at a nonzero entry of this weighted vector. Hence a new name has been forced
into the prescribed orbit on the fixed target, in the sense that
all other assignments give zero modulo $p$. The pinned value at
the chosen placement on the variable target remains a unit.
This uses only bounded-length steps when all domain positions
and names are at bounded distance in the variable target.

\subsection{Two groups of rows}\label{fix:conditional}

A small incidence table gives a particularly useful conditional
operation. Suppose two groups of rows, of sizes $a,b$, and two
groups of columns, of sizes $c,d$, have table
\[
                        \begin{pmatrix}1&1\\1&0\end{pmatrix}.
\]
Call the first row group upper and the second lower. A two-step
move through a column, and multiplication by the count of a
column leaf, respectively give
\[
 M=\begin{pmatrix}c+d&c\\ c&c\end{pmatrix}\diag(a,b),
 \qquad D=\diag(c+d,c).
\]
Requiring the leaf to be adjacent also to a named row $x$ gives
$D_x=D$ if $x$ is upper and $D_x=cI$ otherwise. We can prescribe
independent projective special linear operations for the two
answers, using $O(\log p)$ steps from $M,MD,MD_x$. Indeed the
first two give the diagonal copy of $\mathrm{SL}_2$ by
Lemma~\ref{fix:dense}. Cancelling the normalized square of $M$
from that of the last generator gives a noncentral element of
the first factor alone. Otherwise the squares of $MD,M$ would be
proportional, impossible by their positive spectra and uniqueness
of the positive-spectrum square root. Conjugation by the diagonal
group gives the whole first factor in the closure. Its Lie
algebra is a nonzero ideal, nonzero by differentiating conjugation
at that noncentral element. This proves density in the product.

On any variable incidence with a universal column, $D,D_x$ are
positive on every row and $M$ is the product of incidence and its
transpose on actual rows. Thus the same rank protections suffice.
In a product of two fixed copies the operation acts in each copy
according to its own answer.

We can execute a specified special linear operation conditional
on a conjunction of $q$ such answers, and the identity otherwise,
projectively, in $(1+q)^{O(1)}O(\log p)$ steps. This is the
commutator recursion of Barrington~\cite[proof of Theorem~1]{fixbarrington}.
Here, for $p>3$,
\[
 [\diag(2,1/2),\,I+(t/3)E_{12}]=I+tE_{12},
 \qquad [A,B]=ABA^{-1}B^{-1}.
\]
Use the two halves of the conjunction for the two entries of the
commutator, computing the conditional inverses by the same
recursion. Exchanging the axes gives the other elementary
direction. Row reduction writes any determinant-one matrix as a
bounded product of these transvections. Each recursion level uses a bounded number
of calls on conjunctions at most half as long, rounded up.
The resulting cost is polynomial in $1+q$. All graph operations on the variable incidence are
forward moves and preserve the nonvanishing on $\im M$.

\subsection{Choosing the prime before the programs}\label{fix:prime}

For use throughout, a family of $\exp(L^{O(1)})$ nonzero integers
of at most $\exp(L^{O(1)})$ bits can all be kept nonzero modulo
one prime $p>N^C$, for any fixed $C$, with $\log p=L^{O(1)}$.
Apply this also to numerators and denominators of nonzero rational
numbers. Indeed the product has at most $\exp(L^{O(1)})$ bits,
whereas $\sum_{p\le z}\log p\gg z$. For the latter bound,
$\binom{2n}{n}\ge 4^n/(2n+1)$ divides
$\prod_{p^j\le 2n}p$ by the factorial formula, and the terms
$j\ge2$ contribute $O(\sqrt n\log^2(2n))$ to the logarithm.
We can include any fixed thresholds for the preceding lemmas.

We will specify all required rational data before choosing $p$.
The words chosen afterwards need no further prime exclusions.
In particular, the rank conditions for an entire program refer
only to its possible individual operations.

%% file: fixmoments.tex
\section{Recognizing a projection from moments}\label{fix:moments}

The comparison will recover a map of classes from the variable
target to a fixed prime. To prove it is a product projection we
will need only low order moments of walks and small stars. The
weights on internal walk positions can differ from the actual
class sizes. This freedom lets us work inside balls.

Let $P$ be an ordinary or ordered target, with class sizes $m_P(i)$
of gcd one on each relevant side. Let $Y$ be of the same kind.
Use either $B=Y$ or, in the ordered setting, the induced ball
$B=B_{a+4}(o)$ in $Y$ with $a\ge\diam P+4$. In the second case
call $B_a(o)$ the inner ball. In the first case the inner ball
means all of $Y$. Write $f$ for a surjective edge-preserving map
from the actual vertices of $B$ to the classes of $P$. It respects
shores in the ordered case. Take an arbitrary full-support
probability law $\rho_i$ on each fiber of $f$.

A test $T$ has a root and possibly prescribed positions in $B$.
On $P$ prescribe the corresponding classes by $f$. Write $T_B(y)$
and $T_P(i)$ for the values at the root, without weighting that
root. The identity of interest is
\begin{equation}\label{fix:moment}
           \sum_{f(y)=i}\rho_i(y) T_B(y)=c_T T_P(i),
\end{equation}
where $c_T$ is independent of $i$ on the side under consideration.
In the ordinary case there is just one side.

\begin{lemma}\label{fix:criterion}
Fix an even $s$ giving positive walk counts on $P$ between all
positions on each side, and put $b=1+\lceil\log_2(2|B|)\rceil$.
The inner ball has $P$ as a factor with class projection $f$ if
\eqref{fix:moment} holds for the following tests.
\begin{enumerate}
\item Use one edge to a prescribed position, or two paths from the
root to prescribed positions, of lengths one or $s$ independently.
Allow coincident endpoints. On each target fix one positive
weight function on classes, used at every internal position
of every path of length $s$.
\item Require adjacency of the root to at most $b$ prescribed
positions in a single fiber.
\item In addition to the second test, give the root one free
neighbor required to be adjacent to a nonempty set of at most
$|P|b$ prescribed positions. At least one of these is in the
inner ball. Sum this neighbor with its actual multiplicity.
\end{enumerate}
\end{lemma}

\begin{proof}
The single edge at $z$ has positive total on $B$, which has no
isolates. Thus \eqref{fix:moment} and edge preservation imply
$f(N_B(z))=N_P(f(z))$ on classes. Twins in $B$ have the same
image. Collapse them and combine their probabilities. Write $B_i$
for the resulting fibers, $A_{ij}$ for the binary adjacency block
between $B_i,B_j$, and $K_B,K_P$ for the walk matrices of length
$s$ including the chosen internal weights. For $y\in B_i$ set
\[
           R_i(y,w)=\frac{K_B(y,w)}{K_P(i,f(w))}
              \qquad(w\text{ on the same side as }y).
\]
The two-path identities make $R_i^\top\diag(\rho_i)R_i$ independent
of $i$ on this side. Full support gives equality of the kernels
of $R_i$, hence of their row spaces. For a fixed $j$, the same
applies to the augmented matrices $[\,R_i\ \ A_{ij}\,]$ for
$i\sim_P j$, using also the edge tests.

The columns of $R_i$ span the columns of the entire adjacency row
block at $B_i$. Indeed, with $A$ the binary symmetric adjacency
on classes and $D$ the positive diagonal of internal weights
including multiplicities,
\[
           K_B=D^{-1/2}(D^{1/2}AD^{1/2})^s D^{-1/2}.
\]
It has the column space of $A$ by symmetry. Restrict its rows to
$B_i$ and rescale columns. In the ordered case the other columns
of this even power are zero there.

Choose a basis of the common row space on each side and let $D_i$
give the row coordinates of $R_i$ in that basis. Each $D_i$ has
full column rank. The augmented common row space projects
bijectively to the first one, since adjoining those columns has
not increased the rank. Consequently there is one matrix $B'_j$
such that $A_{ij}=D_i B'_j$ whenever $i\sim_P j$. Symmetry gives
$D_iB'_j=(B'_i)^\top D_j^\top$. With a left inverse $L_i$ of
$D_i$ this implies $B'_j=C_iD_j^\top$ with
$C_i=L_i(B'_i)^\top$. Vertices $i,i'$ with a common neighbor
$j$ have $C_i=C_{i'}$ by full rank. Connectivity by even walks
yields
\begin{equation}\label{fix:block}
                 A_{ij}=D_i C D_j^\top\qquad (i\sim_P j),
\end{equation}
with one $C$ per side, transposed on reversing sides. Its row
rank is full because the entire adjacency row block has the rank
of $D_i$. Hence $x\mapsto xCD_j^\top$ is injective. Rows of
$D_i$ are distinct since equal ones would represent twins.

We use the elementary fact that on $q$ distinct binary vectors
all functions are spanned by multilinear monomials of degree at
most $\lfloor\log_2 q\rfloor$. Indeed a nonzero signed measure
annihilating monomials through degree $k\ge0$ needs at least
$2^{k+1}$ support points. For $k=0$ it needs two. Splitting on
a varying coordinate gives two nonempty restrictions annihilating
through degree $k-1$, by multiplication by the coordinate or its
complement.

For fixed $j$ the second tests make the binary row to $B_j$ have
the same law in each $B_i$ with $i\sim_P j$, by this interpolation.
There are at most $|B|$ rows in their union. By \eqref{fix:block}
and injectivity the rows of $D_i$ themselves have the same law.
Even walks show that their sets and laws agree throughout a side.
Thus the thin graph of $B$ has vertices $(i,x)$ and relation
\[
             A((i,x),(j,z))=P_{ij} Z_{xz},\qquad
             Z_{xz}=xCz^\top .
\]
This is a binary quotient relation, symmetric in the ordinary
case, with distinct rows and columns and no isolates.

In the ball case the inner ball now consists of all classes above
the quotient ball of radius $a$, with their actual twins. Indeed
the quotient walk reaches any such coordinate, and can be padded
to $a$ or $a-1$ according to parity. In the first coordinate use
a walk of that length to any desired position. Lifting a positive
length walk permits arbitrary twins at the end. Conversely a
short walk in $Y$ from $o$ stays in $B$ and projects to the
quotient.

It remains to recover the true multiplicities $m_{j,z}$ of the
classes. Fix a quotient coordinate $z$ in the inner ball and a
neighbor $x$ there. For a nonempty set $I$ of indices let $V(I)$
be their common neighbors in $P$. When $V(I)$ is nonempty put
\[
        r_w(I)=\frac{\sum_{j\in V(I)}m_{j,w}}
                        {\sum_{j\in V(I)}m_P(j)} .
\]
Compare $I$ and $I'=I\cup\{i'\}$ with $j_0\in V(I')$. In the
third tests put the prescribed set for the free neighbor equal
to $I\times D_0$, where $x\in D_0$ and $|D_0|\le b$. At the
root use any permitted set in $B_{j_0}$. Compare
\eqref{fix:moment} at $i\in I$ and $i'$, dividing by the two
divisor values, which are the denominators at $I,I'$.
Varying the root set isolates the coordinate $x$ by binary
interpolation on the rows of $Z$. Its common positive probability
cancels, leaving
\[
       \sum_{w\sim_Z x}\big(r_w(I)-r_w(I')\big)
                          \prod_{v\in D_0}Z_{vw}=0 .
\]
The factor at $x$ is one throughout the sum. The other factors
isolate $w=z$ by interpolation on columns. Thus $r_z(I)=r_z(I')$.
Adding indices successively and using even walks for the
singletons gives a common ratio $r_z$. The vector
$(m_{j,z}-r_z m_P(j))_j$ sums to zero over every nonempty
intersection of neighborhoods. Inclusion-exclusion on the
distinct nonempty column patterns gives $m_{j,z}=r_zm_P(j)$
for every $j$. The gcd assumption makes $r_z$ a positive integer.
This works for each $z$ on each side and proves the assertion.
\end{proof}

%% file: fixcompare.tex
\section{Reducing a comparison to two rows}\label{fix:compare}

Here we construct a graph which has a nonzero pinned count on a
chosen target and vanishes at all relevant placements on a prime.
Only a few names will be needed. We use the same construction
globally and to check whether a prescribed slot extends across a
larger ball.

\begin{proposition}\label{fix:exclusion}
Let $P$ be a fixed nonuniform prime. Let $Y$ be of the same kind
and order at most $2N$, and put $Y'=Y$ in the ordered case,
$Y'=\widehat Y$ in the ordinary case. Fix a starting position $o$
in $Y'$. The following comparisons are allowed. We give $o$ either
shore designation in the ordinary case by taking its chosen
lift.
\begin{enumerate}
\item In the global comparison $Y$ lacks $P$. Put $d=\diam Y'$.
For ordered $P$ we allow the following stronger variant.
Specify a bounded list of positions on either or both shores
of $Y$ and a class of $P$ on the matching shore for each.
It suffices that no $P$ slot, with any one choice of its
identification with $P$, realizes all the prescriptions at once.
\item In a local comparison $P$ is ordered. Put $d=a$ where
$R_*\le a\le C_0 N$ for a fixed $C_0$. Either $B_a(o)$ lacks
$P$, or we specify a second position $u$ on the same shore as
$o$ within fixed distance $d_*$ and an orbit $\alpha$ of ordered
pairs of classes of $P$. In this case $B_a(o)$ has no $P$ slot
projecting $(o,u)$ into $\alpha$.
\end{enumerate}
One can take $R_*$ depending only on the fixed data. Put
$s=|B_{R_*}(o)|$ in $Y'$ and $\eta=\log(2+s)$.
Outside prime exclusions of total bit size $\exp(L^{O(1)})$ as
in Section~\ref{fix:prime}, for every sufficiently large prime
$p$ there is a connected simple test with
an edge, with $O(L^4)$ names including $o$ and any specified $u$,
of order at most
\begin{equation}\label{fix:cost}
           C(1+d)\eta^3 + C L^C(1+\log p).
\end{equation}
Its pinned value on $Y$ at some placement with the prescribed
positions is nonzero modulo $p$. On $P$ it vanishes modulo $p$ at
every placement subject to the given class prescriptions or
orbit $\alpha$, if any. Each global prescription has its own
named terminal on the test. In the ordered case the test is ordered. In the ordinary case it is
nonbipartite and admits a map to $P$ taking the names to assigned
ends of a fixed edge. In the local case every vertex in the test
is at distance at most $R(P,a,d_*)$ from $o$, independently of
$p,N$. The constants in \eqref{fix:cost} do not depend on $s$.
\end{proposition}

The proof occupies this section and Section~\ref{fix:read}.
Choose the starting shore to be left, reversing the convention
if necessary. Names carry a designated placement in $Y'$, read
in $Y$ by projection when ordinary. The tests we glue will all
have pinned values nonzero modulo $p$ at this same placement.
To \emph{exclude} a branch of assignments to $P$ means to make
at least one such test zero there. We can therefore split the
assignments into cases, use different tests in different cases,
and glue all tests selected. For ordinary tests both copies of a
vertex of $Y$ may be named separately. Their auxiliary shore
designations allow all names to collapse to the two ends of the
same edge in $P$. This last assertion concerns existence of a
map, independently of any modular exclusion.

We prove the ordered case first, including its marked variant.
The ordered construction uses just one coordinate throughout
Sections~\ref{fix:branches}--\ref{fix:read}. Global prescriptions
play no role in choosing nearby names. Give every prescribed
occurrence a separate terminal, even for repeated images or
a repetition of $o$. These terminals meet the construction
only by paths with fresh interiors in individual readings and
connections. Their number is bounded, so they may lie anywhere
in $Y$ at a cost of $O(1+d)$ vertices. A conflicting reading
excludes the branch. Otherwise the projection recovered in
Section~\ref{fix:read} realizes every prescription simultaneously.
This is the ordered result we use in the ordinary case below.

\subsection{One or two ordered coordinates}\label{fix:branches}

We first arrange a bounded tuple of nearby names which specifies
all left classes of an ordered prime $S$. We will work either in
one such coordinate or in two identical ones with the tuple
diagonal. In the ordered comparison take $S=P$. In an ordinary
comparison with $\widehat P$ prime take $S=\widehat P$. Split
according to the image class of $o$. To obtain the tuple, list
the left classes of $S$. Force each in turn up to the stabilizer
of the previous tuple, by Section~\ref{fix:move}. Restrict the
moving name by a fixed even walk from $o$ long enough to reach
every class of that shore on $S$. This gives a nonempty domain
on $Y'$ with every position near $o$. Successive stabilizer
orbits determine the tuple up to one simultaneous class
automorphism. Split into the boundedly many exact images if
needed, in particular since a cover automorphism need not descend
to an ordinary one. All classes on the opposite shore are
determined as well, by their distinct incidences with the list.

There is one more ordinary case by Lemma~\ref{lem:exchange}.
Suppose $\widehat P=S\times S^{\rm op}$ with exchange interchanging
the slots. Present its left classes as $(v,w)$ with $v$ left and
$w$ right in $S$, the corresponding right classes as $(w,v)$.
Take a bounded tuple of left positions in $\widehat Y$ starting
at $o$ whose projections in every slot of type $S$ or $S^{\rm op}$
cover all its left classes. Keep other coordinates constant.
This is possible simultaneously, with repetitions, by taking a
common list length and lifting common even walk lengths in the
selected slots, backtracking in all others. Thus their distances
from $o$ are bounded in terms of $P$.

Split according to the tuple's assigned classes $(v_i,w_i)$ in
$P$. Mark $S$ by both lists $v_i,w_i$ and mark $\widehat Y$ by
both lifts of the tuple. If this marked factor is absent, use
the ordered comparison for $S$ with these prescriptions, replacing
$N$ by $2N$ since $|\widehat Y|\le4N$. Its initial ball is
unchanged. The right lifts can be far from $o$, as permitted
for the prescribed terminals. Identify the two terminals for
each position with its original left name in the ordinary graph.
To evaluate a pinned assignment, separate the occurrences and
lift them to their stipulated shores. Every other position has
a prescribed shore, so this gives a bijection of assignments.
On $\widehat P$ the projection onto $S$ has the prescribed
classes, so its zero pinned count suffices. The terminal paths
keep the graph simple and allow the common collapse on $P$
even after identification.

Otherwise the matching slot of $\widehat Y$ is fixed by exchange.
Indeed an exchanged pair involving it would give the missing
ordinary factor $P$. Transport the induced reversing involution
to $S$, calling it $\sigma$. Both lifts of the marks give
$w_i=\sigma(v_i)$, and the $v_i$ cover all left classes.
Use $\sigma$ to present the two coordinates of $\widehat P$ as
$S,S$. The tuple is now diagonal. The simultaneous swap commutes
with exchange and induces an ordinary class automorphism. It is
the only possible nonidentity one fixing the tuple, by
Proposition~\ref{prop:factor}.

In all cases we can now force any given class in a nonempty
common neighborhood of previously forced names, provided the
domain is nonempty at the designated placement. Use
Section~\ref{fix:move} with the incidences imposing the domain.
A fixed walk restriction can be used as well. In two identical
coordinates the operation factors, so the endpoint is forced to
the same class in both. All uses at this stage are within bounded
distance of $o$.

\subsection{Starting the reduction}

We choose a small incidence pattern in $S$ which will persist
while we shrink the variable incidence. For a set $A$ write
$N(A)$ for its common neighbors. Choose left classes $i,j$ with
\[
           \varnothing\ne C_*=N(i)\cap N(j)\subsetneq D_*=N(i)
\]
maximal among proper intersections for this $i$. Such an $i$
exists by connectivity of the overlap relation on distinct left
classes, orienting a pair of different overlapping rows suitably.
Put $X_*=N(C_*)$. Every row in $X_*$ sees either all of $D_*$
or precisely $C_*$ by maximality. Thus $X_*\times D_*$ has the
two-group table of Section~\ref{fix:conditional}, with all four
groups nonempty.

Force a name $a_0$ of class $i$ near $o$ and then a name of class
$j$ in the two-step domain from $a_0$. Among their common
neighbors force one representative of every class of $C_*$.
These domains at the designated placement are nonempty by the
walk condition. Denote the bounded set of representatives by
$S_0$. The variable incidence in $Y'$ has domains
\[
                     X_0=N(S_0),\qquad D_0=N(a_0).
\]
It has universal row $a_0$ and universal columns including $S_0$.
Choose $R_*$ large enough to include all positions just used,
both domains and the prescribed nearby marks, and at least
$\diam P+10$ in the local case. Thus both sizes are at most $s$.
Whenever we name a new row or column here, impose its initial
domain by these edges. On the fixed target this realizes
$X_*,D_*$ in every active copy. No full neighborhood has been
named.

\subsection{Halving the variable incidence}\label{fix:halving}

A node of the reduction records further restrictions on the two
domains. Ignore isolated rows and columns in the resulting
variable incidence. At least one edge will remain. If there is
no edge with both endpoints nonuniversal among the remaining
positions, stop. The incidence is then complete or has the
two-group table. Indeed if there is a missing edge, a
nonuniversal row has a neighbor which must be universal.
The dual assertion gives a universal row. Each nonuniversal
row sees precisely the universal columns, and dually.

Otherwise choose an edge $x y$ with neither endpoint universal,
naming its row $x$ and column $y$ and requiring the edge.
In one active copy there are two branches.
\begin{enumerate}
\item If $x$ is upper on the fixed target, cut the variable
columns by $x$. Keep whichever of its neighbors and
non-neighbors is smaller among the nonisolated columns.
\item If $x$ is lower, $y$ must be universal on the fixed target.
Make the corresponding cut of the rows by $y$.
\end{enumerate}
Either keeps an edge. In two active copies use these branches
when the answers in the two copies agree. For a mixed answer
retain on the column domain the positive requirement of
adjacency to $x$. This leaves an edge on the variable target.
On the fixed target, the copy with $x$ upper still has $D_*$,
whereas the other now has $C_*$ and hence is a complete
rectangle. Continue with the first copy active, recording
which copy it is. Require the mixed edge also on all subsequent
column names in this branch. The mixed step occurs at most
once. Every other step halves at least one active size, so the
depth is $O(\eta)$. In the mixed branch the positive requirements
of adjacency to $x,a_0$ implement a nonempty ordinary list
$D_*\times C_*$ or its reverse. It breaks the remaining swap of
Section~\ref{fix:branches} and is nonempty on $Y$ by the chosen
edge.

We explain precisely how to use a cut in subsequent tests.
On a summed position retaining neighbors means imposing the
edge to the cutting name. Retaining non-neighbors means
multiplying by $1-A$, where $A$ is that edge indicator. Expand
all such factors in a given test. At the designated placement
this signed calculation implements the desired restricted
summation. If it is nonzero modulo $p$, choose one actual term
nonzero there. On the fixed target, in this branch, \emph{each
term separately} has the original action. Indeed every cutting
edge is redundant because its fixed endpoint is universal in
the relevant coordinate, also in the inactive rectangle.
The positive mixed restriction is kept throughout. New names
at descendants need only their initial domains and the positive
mixed constraint when applicable. Optional edges do not have
to implement cuts at pinned positions. This argument applies
even to long words with many occurrences of the domains.
It costs no vertices for cutting edges.

\subsection{Keeping few terminal nodes}\label{fix:pruning}

The depth estimate alone could leave too many leaves. We show
how to exclude all but $O(\eta)$ leaves in one tree of ordinary
cuts. This can be the tree of same-answer children while both
copies are active, or any of the trees with one active copy.
Set aside the two mixed children at each visited node of the
former tree for separate processing.

Process levels from the top, retaining terminal leaves in the
current list. On one monitored coordinate, the first in the
two-copy tree and the active one otherwise, predicates for
membership in the listed nodes are disjoint conjunctions of
$O(\eta)$ upper or lower answers. Two distinct paths diverge at
a common query. For each binary pattern on the list we can
construct a word with the indicated output axis at each node
on the monitored coordinate. Use only the original $X_0,D_0$
incidence, even in a mixed tree. First take $M{\bf1}$ to the
first axis. For every node assigned bit one, use the conditional
program of Section~\ref{fix:conditional} to interchange the axes
projectively on its path predicate. There are no demands on
the other coordinate. On the variable incidence a universal
column makes every queried diagonal positive, and the rank
protections keep the output vector nonzero. Choose one row with
nonzero output.

If the list length exceeds $\lfloor\log_2 |X_0|\rfloor$, two
different patterns can use the same chosen row, by counting
patterns. Keep only the two corresponding words, pinning their
outputs at that common new name. At any node where they differ,
the two required axes have disjoint support, so the node is
excluded. Iterate this deletion until the list is short enough.
The list before any deletion round is $O(\eta)$ since each
retained nonterminal node has two ordinary children. In
particular each round needs only $O(\eta)$ deletions.

Each tree has $O(\eta^2)$ visited nodes and $O(\eta)$ retained
terminal nodes. At most $O(\eta^2)$ further trees arise at mixed
steps. Over the bounded preliminary branches we therefore use
$O(\eta^4)$ names in these reductions and retain $O(\eta^3)$
terminal comparisons. The total cost of the pruning words is
$\eta^{O(1)}O(\log p)$. Words only considered for the counting
argument contribute nothing.

\subsection{Comparing the terminal actions}\label{fix:projective}

At a terminal node use the two-step movements and column leaves
of Section~\ref{fix:conditional}. Isolated positions on the
variable side do not contribute, because every dynamic position
in a nonempty movement word lies on an incidence edge. Pin
outputs only at nonisolated rows. In a complete rectangle such
words on the constant vector give constant nonzero values for
$p>2N$. Two words forcing opposite axes in one active fixed
copy, pinned at the same row, then exclude the branch. Choose
the words nonempty, for instance by starting with $M{\bf1}$.

Suppose now that the variable incidence has two row and column
groups. Pin a new name $u_0$ at one of its upper rows. On the
fixed side take the action on one copy in the square case.
With an inactive rectangle include its multiplicities in the
sizes. We compare words in $M,MD$ on the constant vector,
using the variable upper output and either specified group
for the fixed output.

\begin{claim}\label{fix:action}
Either there is a word of length $O(\log p)$ zero on the
specified fixed output and nonzero on the variable one, or the
specified output is upper and the two pairs of matrices agree
up to scalars over $\Q$. This holds after excluding primes
dividing the nonzero rational differences of the proportionality
tests, including the tests with interchanged axes.
\end{claim}

\begin{proof}
Let $d_0=O(\log p)$ suffice to reach every projective special
linear action on the fixed side. Suppose no discrepancy occurs
through length $2d_0+2$. All words of length at most $d_0+1$
that reach the same fixed ray give the same variable ray.
Indeed append a word of length at most $d_0$ taking that fixed
ray to the axis where its specified output vanishes. The appended
operation on the variable side is invertible, so there is just
one preimage of the lower axis there.

This defines a map of projective lines intertwining the two
generators, by taking representatives of length at most $d_0$
and appending one letter. It intertwines the paired group
actions as well. It is nonconstant since it fixes the all-ones
ray and takes the designated vanishing axis to the lower axis.
Equality of images is an invariant equivalence relation for
the doubly transitive special linear action, so the map is
bijective. The degree diagonals, obtained by cancellation,
have exactly the axes as fixed points, and these must correspond.

After a possible interchange of the variable axes, the bijection
fixes $0,1,\infty$ in coordinates $(x,1)$. It conjugates
translation by one to a projective transformation fixing
infinity and of order $p$, thus to a translation. Evaluating at
zero shows that translation is again by one. The field is prime,
so the bijection is the identity. The matrices are therefore
proportional in this labeling. An interchange would make the
positive rational degree ratios $(c+d)/c>1$ reciprocal modulo
$p$, excluded in advance. The remaining proportionalities lift
to $\Q$ by the same exclusions.
\end{proof}

Apply the claim to both output choices and in each active copy.
In a surviving branch the name $u_0$ is upper in all active
copies. The second row of $M$ gives equality of the ratios of
the two row sizes. Pin a word reaching the lower axis at a
variable lower row, and require an edge from this name to a
universal column $c_0$ of the variable incidence. This forces
$c_0$ universal in all active copies. It is universal also in
any inactive rectangle. In subsequent free sums require rows
adjacent to $c_0$ and columns adjacent to $u_0$. These conditions
remove exactly the isolated positions from the variable
domains and are redundant on the fixed side.

A general attachment at a moving row can now be read by taking
its averages over the two groups. Indeed the compulsory first
move takes these averages and acts by $M$. We can undo $M$
projectively with a forward word, since $M^{-2}$ is projectively
special linear and $M^{-1}=M^{-2}M$. Thus in the one-active-copy
case a known fixed column and a nonproportional variable column
give an exclusion at cost $O(\log p)$ beyond the attachment.
Send the fixed ray to the lower axis and read at $u_0$. A zero
fixed column and nonzero variable column also give an exclusion,
by sending the latter to the upper axis. In the square case a
fixed array of four averages is acted on by congruence, since
the same matrix acts on the two indices independently.

%% file: fixread.tex
\section{Reading the target from a terminal comparison}\label{fix:read}

We complete Proposition~\ref{fix:exclusion}. A square on the
fixed side has an extra degree of freedom which directly gives
an exclusion. For one effective coordinate we will recover the
identities of Lemma~\ref{fix:criterion}.

\subsection{A square against a column}

A quadratic form detects the difference between the two
actions at a square. Suppose the fixed target is an ordinary
prime with two identical active coordinates. The diagonal anchors of
Section~\ref{fix:branches} leave only their swap on classes.
There is an ordinary attachment at a moving row and those
anchors whose four fixed group averages form a matrix
\[
                        A=\begin{pmatrix}u&v\\v&w\end{pmatrix},
           \qquad uvw\delta\ne0,\quad\delta=uw-v^2 .
\]
Indeed use Lemma~\ref{fix:pin} on the square of the ordinary
prime. The expansion of $uw$ uses one upper-upper and one
lower-lower placement in the two factors, whereas that of $v^2$
uses two mixed placements. These are disjoint marked types with
positive coefficients. Independence gives a test with nonzero
difference. Symmetry follows from the swap. Take the positive
tests there with cycle and path lengths $O(1+d)$, so the two
variable averages form a positive column $y$ as well.

Work modulo $p>5$ with these nonzero quantities protected. Apply
the attachment, act by
\[
                 L_t=\begin{pmatrix}1&0\\(t-v)/u&1\end{pmatrix},
\]
then apply it again. The averaging rule of
Section~\ref{fix:projective} gives, up to units, the fixed array
\[
 A'=A\circ(L_t A L_t^\top)
     =\begin{pmatrix}u^2&vt\\vt&w(\delta+t^2)/u\end{pmatrix},
       \qquad \det A'=\delta(uw+t^2),
\]
where $\circ$ denotes entrywise multiplication. The variable
column is $\diag(y)L_t y$ with first entry $y_1^2\ne0$.
Choose $t$ so $-\det A'$ is a nonzero square. Indeed
$z^2+\delta t^2=-\delta uw$ has at least $p-1$ solutions by
factoring in the split case and by the quadratic norm map
otherwise, with at most two having $z=0$. The form $A'$ has
two independent isotropic rows. Choose one nonorthogonal to
the variable column, complete it to a determinant-one matrix
and pin the upper output after its action. This gives the
required exclusion with $O(1+d+\log p)$ vertices.

\subsection{Positive readings in one effective coordinate}

We now have a fixed prime $P$, ordinary or ordered, with anchors
and possibly the ordinary list from Section~\ref{fix:halving}.
Their stabilizer on classes is trivial. In the projected ordered
case of Section~\ref{fix:branches} read $P,Y$ here as the
ordered prime and the ordered cover being compared. The additional
prescribed marks in that case are checked by individual readings.
Write $B=Y$ for a global comparison and $B=B_{a+4}(o)$ for a
local one. Denote the actual sizes of the two row groups on
$X=P,Y$ by $a_X,b_X$, and the column of averages on them by
$\pi_X$. We know $a_P:b_P=a_Y:b_Y$.

In the local comparison use an extra arm from $o$ to a terminal
$y$ on either shore. Its length $r$ is the largest integer at
most $a+4$ of the requisite parity. It gives the weight
\[
                      \theta_X(y)=(A_X^r)_{o,y},
\]
using the assigned image of $o$ on $P$. It is positive exactly
on $B$ on the variable target and everywhere on $P$, by
backtracking. All its walks stay in the ball on the variable
target. Its values are constant on the twin classes there. In
a global comparison take $\theta_X=1$.

A \emph{transfer} $T$ is a test of Lemma~\ref{fix:pin} with the
fixed anchors and two terminals, one at the moving row and one
at a far position. The list, if present, is implemented at
auxiliary positions by its positive incidences to the named
rows, with no optional cuts. Use path lengths and any cycle
length $O(1+d)$ large enough for positivity at all placements
under consideration, in particular throughout $B$. For an actual
far position $y$ define
\begin{align*}
            (u_T^X(y),v_T^X(y))^\top &=\pi_X T_X(\cdot,y),\\
            S_T^X(y)&=a_X u_T^X(y)+b_X v_T^X(y),\\
            r_T^X(y)&=a_X u_T^X(y)/S_T^X(y).
\end{align*}
The quantity $S_T^X$ is implemented by summing the near terminal
over its entire restricted row domain. The normalized reading
$r_T^X$ is used in the proof only.

\begin{claim}\label{fix:span}
For each kind of far terminal there is a bounded family
$\mathcal H$ of transfers whose vectors $(r_T^P(i))_i$ span all
functions on the far classes over $\Q$. We can also arrange that
for any two different nonempty subsets of these classes the
columns
\begin{equation}\label{fix:subset}
       \sum_{i\in I}m_P(i)\theta_P(i)\,\pi_P T_P(\cdot,i)
\end{equation}
are nonproportional for some member of the family.
\end{claim}

\begin{proof}
If $\sum_i c_i r_T^P(i)=0$ for every such test, multiply through
by all $k$ denominators, $k$ being the number of classes. Expand
\[
             \sum_i c_i a_P u_T^P(i)
                               \prod_{j\ne i} S_T^P(j)
\]
in actual row classes. The terms are marked evaluations on $P^k$.
Each far class occurs exactly once and thus identifies its factor
up to the permutation of factors. The repeated anchors and product
list allow no further class action. A placement having an upper
row just in position $i$ and lower rows elsewhere has coefficient
$c_i$ times a positive integer. Lemma~\ref{fix:pin} and product
independence force all $c_i=0$. Select a basis.

For the second assertion expand the determinant of the two
columns on $P^2$. The upper terminal of one factor and lower
terminal of the other distinguish them. Some coefficient is
nonzero because the two weighted indicator vectors have a
nonzero minor. The same independence gives the desired test.
Add one for each pair of subsets.
\end{proof}

\subsection{Individual images and sets of neighbors}\label{fix:sets}

We make deductions over $\Q$. Whenever a required equality fails,
we protect that discrepancy modulo $p$ and use the column test of
Section~\ref{fix:projective}. All such protections will be
specified before the words.

At a name with image $y\in B$, the fixed images $i$ with any
incompatible reading can each be excluded by one transfer and
one word. Indeed both columns are positive, and the group size
ratios agree. By Claim~\ref{fix:span}, unless this excludes the
whole branch, there is a unique $f(y)$ satisfying
\begin{equation}\label{fix:readings}
                         r_T^Y(y)=r_T^P(f(y))
                       \qquad (T\in\mathcal H).
\end{equation}
In an ordinary comparison either lift used as name gives the
same result by the ordinary transfers. If an edge is violated,
force just its two endpoints and impose that edge, using opposite
lifts when ordinary. Check every prescribed terminal separately by its individual
reading. A disagreement with its prescribed class excludes the
branch, even when two terminals with different prescriptions
occupy the same position in $Y$. Anchor disagreements are
handled in the same way. Thus $f$ preserves edges and realizes
all the prescriptions with the same labeling of $P$. We only
use the graph for a failed comparison, so the individual costs
have not been summed over all positions of $B$.

For a nonempty set $A_0$ of $O(L)$ names on one side with a
common neighbor in $B$, take the far terminal free, with
weight $\theta_X$ and adjacency to every member of $A_0$.
Its fixed column is \eqref{fix:subset} for the set $I$ of common
neighbor classes of the assigned images. Its variable column is
positive. Hence we can exclude the empty $I$, and all except at
most one nonempty choice, by the separating tests. There are
boundedly many choices since $P$ is fixed.

The forced value must be $N_P(f(A_0))$, or we have a bounded
contradiction. Indeed every subset still has a common neighbor
in $B$. For singletons compare with the individual prescription.
If a smallest wrong set is larger, split it into two proper
nonempty parts. The three forced values cannot agree with the
intersection rule on any assignment. Only those three collections
of tests are needed. Consequently we can impose a bounded number
of such set prescriptions at cost $O(1+d+L+\log p)$, even for
sets of logarithmic size. The weight $\theta_X$ was used to find
the fixed set and need not be used on a later occurrence of that
star.

\subsection{Leaving one transfer open}

We now produce one probability law per fiber, common to all the
tests of Lemma~\ref{fix:criterion}. For each actual vertex $y$
on the relevant side put
\[
                    w_X(y)=\theta_X(y)
                                 \prod_{T\in\mathcal H}S_T^X(y).
\]
Use any rooted test $T_0$ of that lemma, including the constant
one. In the paths put the extra weight $\theta_X$ on each
internal position, using the corresponding arm. This gives
exactly the weighted walks on $B$ and $P$. The free neighbor
in the third test has no arm. One of its required adjacent
positions belongs to the inner ball, so the sum stays in $B$
and uses the actual multiplicities. Prescribe individual names
or the common neighborhood sets by Section~\ref{fix:sets}.
If any required star has empty domain in $B$, the variable
total is zero and the moment identity holds with $c_T=0$.

At the root of $T_0$ attach the arm for $\theta_X$ if needed,
and glue the far terminal of every transfer in $\mathcal H$.
Sum the root freely. Sum all near terminals over the whole
restricted row domain except that of one $T$, left open for
the column comparison. The total over the two groups is
$\sum_y w_X(y) T_{0,X}(y)$ and the upper total is
$\sum_y w_X(y) T_{0,X}(y)r_T^X(y)$. Here the variable rooted
test is evaluated in $B$ by the support conditions. Set
\[
    q_i=\sum_{y\text{ in class }i}w_P(y)T_{0,P}(i),\qquad
    z_i=\sum_{y\in B,\ f(y)=i}w_Y(y)T_{0,B}(y).
\]
The only occurrences of $f$ that need forcing are the
prescriptions of $T_0$ just described. All others in the
calculation use \eqref{fix:readings} as numerical identities.
In the absence of an exclusion the columns must have zero
determinant for each $T$. Since the size ratios agree, the
same holds for group totals. Claim~\ref{fix:span} gives
\[
                       \left(\sum_i q_i\right)z
                       =\left(\sum_i z_i\right)q .
\]
If the fixed total is zero and the variable one positive, the
zero-column test already gives an exclusion. For the constant
test we obtain surjectivity and proportionality of the fiber
totals to the fixed class totals. Normalizing $w_Y$ on each
fiber now gives \eqref{fix:moment} for every indicated test.
All probabilities have full support there. Lemma~\ref{fix:criterion}
produces the missing factor with the required projection,
a contradiction. Hence some bounded collection of comparisons
suffices to exclude this terminal branch.

\subsection{Actual graphs, costs and prime exclusions}

We verify that the exclusions yield Proposition~\ref{fix:exclusion}
with the asserted order of choices. The words of the initial
prescription and pruning use only bounded-length steps. At a
terminal node the number of transfers in a single failed
comparison is bounded in terms of $P$. The paths in a moment
test have bounded length before adding their internal arms.
Thus only boundedly many paths there have length $O(1+d)$.
Each star needs $O(L)$ names and only edges to its free
position. For connectivity, join the names of each nonempty
star by one fresh common neighbor and one path from that
neighbor to $o$. This has positive count at the chosen
placement since we can use a common neighbor in $B$. Any
remaining individual names, boundedly many per comparison,
can be connected by separate paths. Use lengths $O(1+d)$ of
the appropriate parities, long enough for the fixed graph as
well. Local row and column names already meet the initial
anchors through their domain restrictions, and the bounded
initial tuple can be joined by bounded paths.

For ordinary tests use the auxiliary shores to alternate along
the paths of the moment tests and to impose star edges. Either
lift of an ordinary position is available by the identical
individual readings. The auxiliary color with a list in a
transfer can be sent to a neighbor of the collapsed left
endpoint, since the list is imposed just by adjacency to left
names. Choose the odd cycle long enough to visit such a point.
The long paths at the transfer terminals permit arbitrary
endpoint choices on the fixed graph. Thus the collapse to an
edge is available simultaneously for all selected ordinary
pieces, including the ordered comparisons with extra lifted
marks. Add a private odd cycle through $o$ of length $O(1+d)$
large enough for both placements in the ordinary case. This
ensures a connected nonbipartite test. No loop is introduced,
since incidences use distinct test vertices and the soft
connections to prescribed lifts have private interiors.

In the local comparison every dynamic position in an initial
word has its own walk or incidence restriction to nearby
names. The same holds in the later words, since initial
domain restrictions were never removed. All their decorations
are bounded. Transfer paths, star connections and arms have
length bounded in terms of the fixed data and $a$. Thus the
radius of the resulting graph about $o$ is bounded independently
of the word lengths.

For the prime exclusions, first consider all bounded preliminary
tuples at their possible placements. Fix tie choices in each
reduction tree before pruning. Even these full trees have
polynomial size since they have bounded branching and logarithmic
depth. Protect the ranks and nonzero starts for the initial
words and every individual query on the original incidence.
Protect the terminal sizes and rational cross-product tests of
Claim~\ref{fix:action}. At every possible terminal comparison
choose the square data or the families of transfers over
$\Q$. Protect the nonzero entries, positive totals, determinants
and nonzero differences in the comparisons, including
\eqref{fix:readings}. These data determine at most one candidate
$f$. For this candidate include all required star and moment
comparisons, and the positive counts used in connecting the
names. There are at most $\exp(O(L^2))$ choices for $O(L)$
further names. Each restricted calculation has polynomial bit
size in $2N$, since the graphs before word operations have order
$O(1+d+L)$ and the matrices have polynomial size. The exclusions
thus satisfy Section~\ref{fix:prime} and may be combined over
polynomially many choices of targets and marks.

Now take the words, choose the collision outputs and retain
individual nonzero expansion terms. Earlier choices of terms
only need to leave a unit at the designated placement. They have
the asserted action on each fixed branch separately. Every fixed
assignment either fails a previous condition or is dealt with
in a surviving branch. The product at the designated placement
is a unit. The $O(\eta^3)$ terminal comparisons use
$O(1+d+L+\log p)$ vertices and $O(1+L)$ names each. Adding the
$O(\eta^4)$ names and the polynomial cost of the earlier
programs gives \eqref{fix:cost} and $O(L^4)$ names, as claimed.
This finishes the proof of Proposition~\ref{fix:exclusion}.

%% file: fixlocal.tex
\section{Global diameter and products inside balls}\label{fix:local}

We remove the names in two applications of
Proposition~\ref{fix:exclusion}. For the global application we
use a starting vertex with a small ball. For the local application
we use a specified center and sum over all possible centers in
the dividend only after cancelling the common multiplicity.

\subsection{A pairing chosen before the test}\label{fix:gram}

The following linear algebra argument will also be used later
with nonconstant weights. Let a family of tests with $h$ names
give integer vectors $v_T$ of pinned counts on a finite set
of placements. Placements can range over several targets and
can have prescribed images at some names.

\begin{lemma}\label{fix:pair}
Give the placements positive rational weights and use the
corresponding weighted dot product. Outside prime exclusions
depending on the family and weights, every $v_T$ nonzero modulo
$p$ pairs nontrivially modulo $p$ with some $v_{T'}$ of that
family. If the dimension of the ambient vector space, the bit
sizes of entries and weights, and the number of families are
all at most $\exp(L^{O(1)})$, the total bit size of the
exclusions is $\exp(L^{O(1)})$.
\end{lemma}

\begin{proof}
Choose a basis over $\Q$ from the vectors. Its Gram determinant
is positive. Protect it and the denominators at $p$. Then the
basis is independent modulo $p$ and spans all the reductions,
since the rank of an integer matrix cannot increase upon
reduction. The pairing is nondegenerate on that span. For the
size assertion clear denominators by their product and bound
the determinant by expansion. The estimate depends on the
number of placements but is independent of the number of tests.
\end{proof}

We may use this lemma for all orders up to $N^3$ simultaneously
and all auxiliary shore assignments for $O(L^4)$ names. On
polynomially many targets of order at most $2N$ there are only
$\exp(L^{O(1)})$ placements and each count has polynomial bit
size. For a test chosen after $p$ we can therefore find a
companion of no greater order. With weights the multiplicities
of the targets, gluing on the names gives exactly the weighted
sum of the unpinned counts. Prescribed images remain prescribed
in this statement.

\subsection{A linear lower bound on the radius}\label{fix:radius}

Apply the cancellation of Section~\ref{sec:missing} to a required
prime of deficient multiplicity. For ordered primes we can
use \emph{all} components with an edge in $W$ at once, before
the ordinary question is settled. Indeed every ordered map lifts
as in Section~\ref{sec:base}, and we cancel the same minimum
multiplicity across this whole list. For an ordinary prime use
only nonbipartite components of $H$, as in that section.

Choose any minimizer and let $Y$ be its residual target in
\eqref{eq:prime}. With $Y'$ and $d$ as in
Proposition~\ref{fix:exclusion}, choose $o$ with minimum
$R_*$-ball size $s$. Disjoint such balls along a diameter path
give $s(1+d)=O_G(N)$. On the residual list, apply
Lemma~\ref{fix:pair} to the family of connected tests with an
edge, ordered in the ordered case, nonbipartite in the ordinary
case. In the latter require a map to the fixed prime taking all
names to the specified endpoints of one fixed edge. The family
contains the test of Proposition~\ref{fix:exclusion}, and gluing
preserves this common map. Take $p$ with $\log p=L^{O(1)}$
protecting both constructions.

The glued test has positive count on the prime, divisible by
$p$ since every pinned value of the first graph vanishes there.
The residual sum is nonzero modulo $p$ by the pairing. Thus
\eqref{eq:prime} fails on a test of order
\begin{equation}\label{fix:diameter}
       O_G\left((1+d)\log^3\frac{4N}{1+d}+L^{O(1)}\right).
\end{equation}
Here $d\le 2N-1$, and the preliminary order bound is indeed
below $N^3$ for all large $N$. Since $z\log^3(4/z)\to0$ as
$z\downarrow0$, passing through half the order forces $d$ to
be at least a positive multiple of $N$. Projection cannot
increase diameter, so this applies to the original component
of $W$, or to the cover of the original ordinary component,
before cancellation of the minimum exponent.

We will occasionally use distances in the underlying ordinary
component itself. The cover diameter of a connected nonbipartite
graph of diameter $D$ is at most $3D+1$. From any root an edge
between equal-parity distance layers provides an odd closed walk
of length at most $2D+1$ to adjust a shortest path's parity.
For a bipartite graph either ordered component has the original
diameter. Radius is at least half the diameter. Thus for all the
minimum choices above, in either indicated metric, we have
\begin{equation}\label{fix:margin}
                             r\ge\delta N
\end{equation}
for a single $\delta>0$ depending only on $G$. In particular
ties between minimizers may be resolved later.

\subsection{Central fibers and restriction of slots}\label{fix:fibres}

We record geometric facts which also explain how to cancel
factors locally. Put
\[
                       D_*=4+\max_{P\in\mathcal P}\diam P .
\]
In this and subsequent sections $D_*$ is a distance bound.
A product of any number of primes from $\mathcal P$ permits
walks between any two given positions at every length at least
$D_*-2$ of the correct parity, by synchronizing backtracks.
Consequently in a product of such factors with a residual graph
$Z$, a ball of radius at least $D_*$ is the product of those
factors with the same-radius ball in $Z$. Use the largest
permitted length of the right parity to reach each quotient
position.

In a ball $B_b(x)$ with $b\ge 4D_*$ split off all slots of a
specified type $P$, writing it as $P^k\times Z$. Define its
\emph{central fiber} through $x$ by varying these slots freely
and taking all actual twins over the residual class of $x$.
This prescription is intrinsic by Proposition~\ref{prop:factor}.
We can equally split off all types in $\mathcal P$, obtaining
a larger fiber. A uniform factor is always retained in the
residual graph.

\begin{lemma}\label{fix:geometry}
All members of such a fiber have the same ball of radius $b$,
and the fiber has diameter at most $D_*$. The fibers partition
each shore. Distances from a fiber to any vertex at distance at
least $D_*$ from one of its members are constant on the fiber.

If $\operatorname{dist}(x,y)+c\le b$ and $c\ge D_*$, the slots
of $B_b(x)$ of a selected type restrict injectively to slots
of $B_c(y)$, with class isomorphisms. These restrictions compose
under further such inclusions.
\end{lemma}

\begin{proof}
Members $x,x'$ of the fiber are within $D_*$ in the product.
Their residual positions are twins. Inside $B_b(x)$ one may
therefore reach all its positions from $x'$ within $b$.
Conversely a walk from $x'$ of length at most $D_*$ stays in
$B_b(x)$. For a longer walk its first $D_*$ steps stay there
and can be replaced by $D_*$ steps from $x$ to the same point,
using the identical first choices in the residual graph.
This proves equality of balls, hence the partition, and works
also with just some slots split off under a fixed presentation.
The same replacement proves the distance assertion for walks
of length at least $D_*$. A shorter walk from the other member
could be padded to length $D_*-1$ or $D_*-2$ and then taken
from either, contradicting the distance assumption.

For restriction take the ball about $y$ in the given product,
which is the ambient ball by the distance margin. All the
specified slots survive by synchronization. Factor the residual
ball and apply Proposition~\ref{prop:factor}. Each inherited
slot is identified by its class projection on the smaller ball,
up to relabeling. Distinct slots cannot have the same projection
up to relabeling, since their classes vary independently. This
also proves composition.
\end{proof}

In particular we can choose class labels once for a common
central fiber. Within distance $b-3$ of the center, a twin
class in the ball agrees with its ambient class. Any twin is
within two steps and its entire neighborhood is visible there.
This applies also in a residual ball. In particular, if some
slots in the small ball come from a larger product, its central
fiber varies the inherited slots freely. Membership in this
fiber depends only on the remaining classes inside that product.
Indeed the small ball is obtained by taking a ball in the
residual factor and then factoring that ball further.

\subsection{Forcing every fixed-radius ball}\label{fix:localforce}

For a fixed large radius we may cancel a minimum multiplicity
in a family of larger balls. Equality of two successive minima
ensures that some chosen residual target still lacks the prime
on the smaller ball.

\begin{proposition}\label{fix:balls}
For each sufficiently large fixed $A$, passing the connected
bipartite tests with an edge through order $L^{O_{G,A}(1)}$
forces every induced radius-$A$ ball about a nonisolated
position in $W$ to have $Q$ as an ordered factor.
\end{proposition}

\begin{proof}
Fix $P$ with $f=f_P$ and use left centers, reversing shores
and the type for right centers. Assume there is an edge.
Choose fixed radii
\[
                        A=a_0<a_1<\cdots<a_f
\]
so each $a_{i+1}$ bounds the radius in the local conclusion of
Proposition~\ref{fix:exclusion} at $a_i$. Take $A$ large enough
for that proposition and Lemma~\ref{fix:geometry}. The minimum
multiplicity of $P$ on these balls over nonisolated left
centers, truncated at $f$, is nonincreasing by restriction.
If the initial minimum is below $f$, two adjacent minima
coincide at some $k<f$.

Split off $P^k$ in each larger ball of that pair, taking the
same presentation whenever the ball is the same subset of $W$.
For any one such ball the set of centers is a union of full
fibers over actual residual positions $z$ by the proof of
Lemma~\ref{fix:geometry}. Group by the ball and by $z$,
calling the residual graph $Z$. There are at most $N$ groups.
At a center attaining the smaller minimum the smaller residual
ball $B_{a_i}(z)$ lacks $P$, by restriction of that product.

For an ordered connected test $F$ with edge and distinguished
left vertex $o$ of eccentricity at most $a_{i+1}$, every image
lies in its center's larger ball. Summing over the full $P^k$
coordinates of the center gives
\[
            h_H(F)=h_P(F)^k\sum_{(Z,z)}h_Z(F\,;\,o\mapsto z).
\]
Here the left side counts ordinary maps using their unique
ordered lifts. Since $h_G(F)$ contains the factor $h_P(F)^f$,
passing requires divisibility of the sum by the positive
integer $h_P(F)$.

Use Proposition~\ref{fix:exclusion} locally on the chosen
residual, prescribing its center on the variable target.
Use Lemma~\ref{fix:pair} on all the residuals with the center
fixed, restricting both tests to the indicated eccentricity.
Gluing at the names preserves that bound. The same choice of
prime as for \eqref{fix:diameter} gives a test of order
$L^{O_{G,A}(1)}$ for which the sum is nonzero modulo $p$ and
$h_P(F)$ vanishes modulo $p$. This contradiction proves the
required multiplicity. Applying it to every type and using
Proposition~\ref{prop:factor} proves the assertion.
\end{proof}

%% file: fixpaths.tex
\section{Following slots through small balls}\label{fix:paths}

We now have $Q$ as a factor of every sufficiently large fixed-radius
ball. A ball may still have many other factors. We first show how
to prescribe arrays on each prime of a ball of bounded order.
We then explain how to follow a slot over a long distance using
only boundedly many such balls, even when other balls have
unbounded order.

\subsection{Prescribing a table inside a ball}\label{fix:tables}

Fix $R\ge4D_*$ and $\kappa$. To control every factor of a
bounded ball at once, we will encode its center by path counts.
In an ordered graph consider a ball
$B_R(c)$ of order at most $\kappa$ with an edge. Call $c$ the anchor
and take its shore as left within this construction. Write
\[
           B_R(c)=K_{a_0,b_0}\times\prod_i S_i ,
\]
where the complete ordered factor collects the uniform
multiplicities. Let $c_i$ be the class of $c$ in $S_i$.

\begin{lemma}\label{fix:core}
Fix $q\ge1$. For each possible marked prime $(S,d)$ in these
balls prescribe a table $T_{S,d}$ modulo $p^e$ on ordered
$q$-tuples of left classes, respecting all marked isomorphisms.
For all large enough primes $p$, one connected ordered graph
with anchor $c$ and $q$ other distinct left pins realizes the
following count simultaneously on every such ball, with maps
taken in the ambient graph. If any pin is outside the ball the
count is zero. Otherwise it is
\begin{equation}\label{fix:corevalue}
            A_c B_c^s\prod_i T_{S_i,c_i}
                           (u_{1,i},\ldots,u_{q,i})\pmod{p^e},
\end{equation}
where $u_{j,i}$ are the projected pin classes. Here
$s\ge C_{\kappa,R,q}e\log p$ can be specified and the graph has
order $O_{\kappa,R,q}(s+1)$. The positive rational constants $A_c,B_c$
depend only on the rooted ball and fixed parameters, independently
of the tables, $s,p,e$. An isolated anchor has zero count.
\end{lemma}

\begin{proof}
First consider any fixed finite list of pairwise nonisomorphic
nonuniform ordered primes, without anchors. We claim one
connected ordered graph $J$ can prescribe arbitrary invariant
arrays at $q$ left pins on all of them. Moreover its shore orders
are fixed affine functions of $s$.

Use $q+1$ pins temporarily and on each prime take the orbits of
their class tuples as coordinates. There are at least two,
by equality or inequality of two entries. Use a common diagonal
$D$ as in Section~\ref{fix:move}. Cross multiplication of two
ratios compares marked products of the same two primes, and
the pair of marked types distinguishes the crossed placements
by Proposition~\ref{prop:factor}. Thus the ratios separate also
across the different blocks. Move all pins independently by the
even-path kernels there. The tensor product, restricted to orbit
functions with the actual tuple weights, satisfies
Lemma~\ref{fix:dense}. Start with a single right vertex joined
to all pins by sufficiently long odd paths. This gives a
positive initial vector in each block. All operations preserve
connectedness and simplicity.

Use the equal letter counts of Lemma~\ref{fix:dense}, with
exactly $s$ blocks of words as in Lemma~\ref{fix:walk}. The
scalar from undoing normalization is a known unit depending
only on the counts in each block. The special linear group
over $\Z/p^e\Z$ acts transitively on vectors with a unit entry,
by completion to determinant-one bases. We can therefore
prescribe any such vector, compensating the scalar first.
To obtain an arbitrary array at $q$ pins, prescribe one when
the extra class differs from the first class, and on equality
solve for the entry giving the desired sum over the last
actual position. The first class size is a unit and a different
class always exists. This array is invariant and has a unit
entry. Forget the last pin. Each operation has fixed fresh
shore sizes, proving the affine assertion. An empty list can
be supplemented by a dummy prime.

To encode the anchor, take the largest even and odd lengths
$\alpha,\beta$ at most $R$. Give each actual vertex $u$ in
the ball the positive weight
\[
       w(u)=\omega(u)^{t_0},\qquad
       \omega(u)=
        \begin{cases}
           (A^\alpha)_{c,u}&u\text{ left},\\
           (A^\beta)_{c,u}&u\text{ right},
        \end{cases}
\]
where $A$ is adjacency of the ambient graph. Each walk stays
in the ball. Thus $w$ factors exactly over its product,
including a constant weight on each shore of the rectangle.

In a prime factor multiply each class size $m_u$ by
$\omega(u)^{t_0}$ using its own projected counts, then divide
by the two shore gcds. For sufficiently large fixed $t_0$ all
these normalized graphs are still prime. Indeed only finitely
many coordinate identifications on the class sets are possible.
For a proposed nontrivial split the weights on each shore must
satisfy rank-one cross products. If these hold for infinitely
many $t_0$, positivity gives the same equalities at exponent
zero. A positive integer rank-one array factors over positive
integers by extracting a primitive row direction. Thus the
original graph would split, a contradiction.

Likewise a given isomorphism of normalized expansions for
infinitely many exponents would preserve the original sizes
up to a scalar per shore, hence exactly by their gcds. It
would also match the even-arm rows up to a scalar. With actual
incidence matrix $A_0$, the left kernel of
$(A_0 A_0^\top)^{\alpha/2}$ equals that of $A_0$. Proportional
even-arm rows therefore mean proportional nonzero binary rows
of $A_0$, hence identical classes. The isomorphism must respect
the original marked class. The converse follows by equivariance.
Choosing $t_0$ once for the finite list thus distinguishes the
marked types and preserves precisely their class actions.

Apply the first construction to the resulting normalized primes.
Join a fresh anchor to \emph{every} vertex of $J$, including
the pins, by $t_0$ private paths of length $\alpha$ or $\beta$
according to shore. These paths enforce the ball and give all
the indicated weights. If $J$ has shore sizes $l,r$ and the
normalized expansion $S'$ of one factor had gcds $g_l,g_r$,
its contribution at specified pins is
\[
        g_l^{l-q}g_r^r
               \prod_{j=1}^q w(u_j)\,
                          h_{S'}(J\,;\,u_1,\ldots,u_q).
\]
Prescribe the desired table divided by the product of those
pin weights, possible at large primes. The rectangle contributes
$a_0^{l-q} b_0^r w_l^l w_r^r$ with its two uniform weights.
The remaining scalars have exactly the form in
\eqref{fix:corevalue} by the affine shore sizes.
\end{proof}

We call such a graph a \emph{core}. We will require the pins
to equal the projected anchor class in every prime type other
than one selected $P$. They then range independently in the
central fiber of the $P$ slots, with all residual twins allowed.
At a right anchor use the locally reversed convention and the
opposite prime type. The formula is required only on bounded
balls, including the whole fixed cover. A later selection
argument will restrict the variable evaluations accordingly.

\subsection{Light vertices and short steps}\label{fix:light}

Choose $R$ once depending only on $G$, sufficiently large for
Proposition~\ref{fix:balls}, for $R\ge4D_*$ and for the initial
radius $R_*$ of Proposition~\ref{fix:exclusion} at $d_*=D_*$
for every relevant type and opposite. Also take $R\ge\diam Q$.
For the rest of the proof $\kappa$ is a large fixed integer, at least
$2m$, to be chosen in the final estimate. In a component of
$W$ with an edge call $v$ \emph{light} if $|B_R(v)|\le \kappa$.
Fix $P$ with $f=f_P$. Write
\[
             B_R(v)=P^{k(v)}\times Z_v,\qquad
             F(v)\subseteq\widetilde F(v)
\]
for the corresponding central fiber and its enlargement to all
types of $\mathcal P$. We have
\begin{equation}\label{fix:capacity}
            k(v)\ge f,\qquad |\widetilde F(v)|\ge m\,2^{k(v)-f},
\end{equation}
since each extra nonuniform slot has at least two positions on
each side. Lightness holds on entire fibers and at a light
vertex $k(v)\le\log_2 \kappa$.

Put
\begin{equation}\label{fix:parameters}
 \rho=(2R+1)(2+\lceil 2N/\kappa\rceil),\quad
 L_0=3\rho,\quad a=10\rho,\quad J_0=3+\lceil2N/\rho\rceil .
\end{equation}
Every segment of $\rho$ edges on a shortest path contains a
light vertex. Otherwise balls at spacing $2R+1$ are disjoint
and together have more than $2N$ vertices. In a component with
a light vertex, every vertex is within $\rho$ of a light one.
A shortest path with light ends splits into at most $J_0-1$
positive steps of length at most $L_0$ between light vertices.
Choose a light division point between $\rho$ and $2\rho$ from
the previous one whenever more than $2\rho$ remains. In
particular $J_0$ is bounded in terms of $G,\kappa$.

Call a slot at light $v$ \emph{extendible} there if it is the
restriction of a slot of $B_a(v)$. The extension, if it exists,
is unique on classes by Lemma~\ref{fix:geometry}. Along a walk
of length at most $L_0$ from $F(v)$ to a light $F(w)$ we can
transport that slot, by extending and then restricting to
$B_R(w)$. Indeed the entire walk is in the extended ball, and
\[
              \operatorname{dist}(v,w)+R\le 2D_*+L_0+R<a .
\]
The record is the arriving slot together with the induced
ordered class isomorphism. If extension is possible at every
center of $F(v)$, the transport is independent of the center.
The extensions agree on $B_{5\rho}(v)$ because they restrict
there and coincide on $B_R(v)$, and this intermediate ball
contains $B_R(w)$ with the required margin. The arrival
center is immaterial by equality of the small balls.

\subsection{Marked obstructions and disagreement}\label{fix:events}

We explain how to detect a slot that cannot be continued.
At a light center $w$, choose $u\in F(w)$ differing in its
class from $w$ in just the slot under consideration. Let
$\alpha$ be the orbit of this ordered pair of distinct classes
on $P$. No other slot of this type gives that orbit.
The distance is at most $D_*$.

Use one prime $p$ satisfying all local exclusions of
Proposition~\ref{fix:exclusion}, as well as the conditions
specified later. We call this mark \emph{excludable} if some
connected ordered graph $E$ with these two names, at most
$C_G L^4$ other names and order at most
\begin{equation}\label{fix:near}
          C_G(1+a)\log^3(2+\kappa)+C_G L^{C_G}(1+\log p)
\end{equation}
has the following two properties. Its pinned value on $P$ is
zero modulo $p$ at every placement with the marked orbit
$\alpha$. Its pinned value on the component of $W$ is nonzero
modulo $p$ at the indicated pair and some further placement.
Use the opposite convention on the other shore. The constants
can be taken independent of $\kappa$ by Proposition~\ref{fix:exclusion},
since $a=O_G(N)$ and $|B_{R_*}(w)|\le \kappa$.

Failure of extension implies excludability, since any marked
projection of $B_a(w)$ would restrict to the designated slot.
Conversely no mark of a global slot is excludable, by factoring
the pinned count through that slot. We do not need a converse
for local extension.

A \emph{route} from a light root $x$ is a sequence of at most
$J_0$ positive steps of lengths at most $L_0$ between light
central fibers, starting at $F(x)$. Its length is the sum of
the lengths. It is feasible if an actual walk can meet the
successive fibers at the indicated times. Equivalently we may
join steps at two positions of the same twin class, since
internal twins can be substituted. Include the empty route at
the starting fiber. Transport a root slot $i$ along the route,
recording its successive slots and the composite relabeling.
Define $L_i$ to be the first length at which either event below
occurs, taking $\infty$ in the absence of an event.
\begin{enumerate}
\item A feasible route reaches a slot with an excludable mark
somewhere in its terminal fiber.
\item Two feasible routes reaching the same terminal fiber
give different records. Use the maximum of their two lengths.
\end{enumerate}
These events can be checked in increasing length, including
zero. Every strict prefix has smaller length, and in the
absence of an earlier event its slot extends at every center
of that fiber. Thus all required arrivals are well defined.

\begin{lemma}\label{fix:infinite}
In a component with light root $x$ the slots with $L_i=\infty$
are exactly the restrictions of its global $P$ slots. All
finite lengths are at most $r_x+L_0$, where $r_x$ is the
eccentricity of $x$.
\end{lemma}

\begin{proof}
A global slot has consistent restrictions everywhere and cannot
be excluded. Suppose $t'$ slots have no event through $r_x+L_0$.
Reach every light vertex by a subdivided shortest path from
$x$. These slots have distinct images by injectivity and their
records are independent of the chosen routes within the length
bound. They extend at every light vertex. At two light vertices
$v,w$ within $L_0$, compare the route to $v$ followed by the
extra step to $w$ with the chosen route to $w$. The spare step
and length suffice. Their extensions agree on $B_{5\rho}(w)$
by restriction and injection into $B_R(w)$.

For any vertex $y$ choose a light vertex within $\rho$ and
restrict its extended slots to $B_R(y)$. The result is independent
of the choice and consistent on each edge $y z$. Indeed the
chosen light vertices are within $2\rho+1\le L_0$ and their
common comparison ball contains both small balls with margin.
The same reasoning applies to two members of a central fiber,
replacing one by $D_*$ in that bound.

These consistent projections split off all $t'$ slots at once.
To see this explicitly, on each central fiber choose the
remaining positions after removing the $t'$ selected coordinates.
Across fibers with an edge use the common larger product just
described. Each fiber varies the selected slots freely, with
all twins, while membership of its other positions is determined
by residual classes. This follows by restriction from the
larger product to its central ball. Hence the incidence between
these fibers equals the product of the selected incidences and
a relation on the remaining positions. Pairs of fibers without
an edge have zero relation. We may index actual twins separately
in each fiber, since the incident blocks are constant on
classes and the actual multiplicities factor. Taking the
disjoint union of the remaining sets on each shore gives a
global product with $P^{t'}$. Uniqueness of slots proves the
claim.
\end{proof}

\subsection{A lower bound for each intermediate sphere}\label{fix:layers}

Suppose the component has radius $r$ and choose a light $x$
within $\rho$ of a center. Then $r_x\le r+\rho$. For
\begin{equation}\label{fix:range}
              \rho+D_*+2\le d\le r-\rho-D_*-2
\end{equation}
the sphere $S_d(x)$ is a union of at least two entire enlarged
fibers $\widetilde F$. It is a union by
Lemma~\ref{fix:geometry}. If there were just one fiber, move
$\rho+1$ steps from $x$ towards one of its members. Every
vertex originally at distance at least $d+D_*$ could be reached
by a shortest path through that member, by distance constancy
on the fiber. Its new distance would be at most
$r_x-\rho-1<r$. All closer vertices have new distance at most
$d+D_*+\rho<r$, also impossible.

A slot with $L_i>d$ survives to each $y\in S_d(x)$, even if $y$
is not light. Use a shortest path to $y$ through its last light
position. The latter is within $\rho$ of $y$. The slot extends
there by the absence of an earlier event, and restricts to
$B_R(y)$. One path gives distinct images for all these slots.
Let $t$ be the global multiplicity, $k=k(x)$, and for a list
of lengths write $h(d)$ for the number on it exceeding $d$.
By \eqref{fix:capacity} we have the following bounds.
\begin{enumerate}
\item If $t<f$, take the smallest $k-f+1$ lengths. For
$h(d)>0$ at least $f+h(d)-1$ slots survive, counting also the
unchosen ones. Thus $|S_d(x)|\ge 2m\,2^{h(d)-1}$, and for
$h(d)=0$ we still have $|S_d(x)|\ge2m$.
\item If $t\ge f$, take all $k-t$ finite lengths. At least
$t+h(d)$ slots survive, so $|S_d(x)|\ge 2m\,2^{h(d)}$.
\end{enumerate}

\subsection{The ordinary metric for two vertices}\label{fix:two}

After uniform cancellation the only divisor of order two is an
edge with a loop at one end. Its ordered cover $P$ has the
symmetric two by two matrix with three ones, with trivial
ordered class action and a unique identification of shores.
In this case use the preceding arguments directly in an
ordinary component $V$ of $H$, including a bipartite one.

More precisely take balls at the left lifts in the cover,
identifying the corresponding right-lift balls by exchange.
The projected central fibers on one shore are independent
of the lift and project bijectively to subsets of $V$.
Transport along ordinary walks by their alternating lifts.
Compare arrivals of different parity by exchange at one end.
For the consistency check on an edge $yz$ use the walk from
the chosen light center of $y$ to $y$, across $yz$, and from $z$
to its light center. Its length is at most $2\rho+1\le L_0$,
even if it returns to the opposite lift of the same center.
For two members of a fiber, use an even walk between their
lifts in the ball, giving the bound $2\rho+D_*\le L_0$ instead.
Thus the spare step in Lemma~\ref{fix:infinite} has the required
parity. An empty comparison needs no extra step.
When the incidence splits
in Lemma~\ref{fix:infinite}, take identical indexing on the
two lifts. The residual relation is symmetric by symmetry
of the total and selected incidences, using any allowed
selected pair. This works also within one fiber. Thus $t$
now counts ordinary global copies. Conversely every ordinary
copy clearly gives a consistent slot. The marked tests use
the indicated lift at their own anchor, valid by uniqueness
of the ordered lift for each ordinary map.

Distances and spheres are ordinary throughout this version.
The first-segment replacements of Lemma~\ref{fix:geometry}
apply by lifting a shortest walk at its starting point.
A nonlight vertex has ordinary $R$-ball of size greater than
$\kappa/2$, since the lifted ball has more than $\kappa$ vertices.
The packing proof of \eqref{fix:parameters} therefore still
works on at most $N$ vertices. In the first sphere estimate
above use $m=2$, $f=1$, $t=0$ when the ordinary factor is
missing.

%% file: fixdetect.tex
\section{Tests on paths and odd returns}\label{fix:detect}

The geometry has described when a local slot fails to be global.
We now give numerical tests for this failure. All tables in this
section are rational, or polynomials over $\Q$. They will be
reduced at a good prime and prescribed by Lemma~\ref{fix:core}.
We omit the positive scalars in \eqref{fix:corevalue}, which will
be restored at the final interpolation.

\subsection{Walk matrices along a route}\label{fix:route}

We first compute what one route transmits while its slot
continues to extend. At each light position use a core
restricting pins to the central
fiber as after Lemma~\ref{fix:core}. Join successive cores by paths
with private interiors, with two separate pins for the incoming
and outgoing ends at each intermediate anchor. On each $P$ slot
of an intermediate core put the table
\[
             I_{\rm cl}(u,v)=
                      \frac{{\bf1}_{[u]=[v]}}{|[u]|},
\]
where $[u]$ denotes the twin class in $P$. The residual positions
within the fiber are unrestricted. Thus each junction requires
a common class and includes a class average on the $P$ slots.
This average acts identically on the incidence image spaces.
In particular infeasible routes have zero contribution.

Use actual positions as matrix indices. Write $M_l$ for the
length-$l$ walk matrix on $P$ from the starting to the ending
shore, rows at the start. In Section~\ref{fix:two}'s ordinary
case use powers of the symmetric two by two matrix, including
when two compared routes have different parities. Write
$J$ for an all-ones matrix of the indicated size in table
formulas. It is not a restriction on the pins.

For a chosen source slot $i$ and a route $\gamma$, sum freely
over the other starting coordinates of the fiber and perform
the intermediate summations above. Let $Z_\gamma$ be the resulting
matrix, with row at the chosen starting position $u$ on $P$ and
column at the actual terminal position
$q=(q_1,\ldots,q_{k'},q_*)$. Here $k'$ is the terminal
multiplicity and $q_*$ accounts for residual twins.

\begin{lemma}\label{fix:factorwalk}
If $\gamma$ is feasible of length $l\le L_i$, with arriving
slot $j$ and inverse relabeling $g$ on the ending shore, then
\begin{equation}\label{fix:arrival}
              Z_\gamma(u,q)=M_l(u,g q_j)
                              w_\gamma(q_{\ne j},q_*),
\end{equation}
where $w_\gamma$ is nonnegative, positive somewhere and
independent of $u,q_j$. Class relabelings may be lifted to
weight-preserving bijections of actual positions.
\end{lemma}

\begin{proof}
Every step starts strictly before the first event. In the
large product of the departing center every walk of the
specified step length between the two fibers stays in that
product. Both endpoint fibers vary the transmitted slot freely,
by restriction of this product to their balls. The step
therefore factors as its walk matrix on that slot times a
nonnegative matrix on the other positions. Along the route
the intermediate averages factor in the same slot. They
disappear between positive-length walk matrices, and the
relabelings can be moved to the end by equivariance. The
remaining summation gives the stated weight, positive somewhere
by feasibility. For length zero identify the two pins, taking
$M_0=I$ with compatible actual indexing on the common fiber.
Equivalently average its rows over classes, since all the
source tables below are class-constant.
\end{proof}

\subsection{Comparing two arrivals}\label{fix:comparearrivals}

Our comparison separates the direction produced by summing
freely from the directions that distinguish classes. On the
ending shore put $U$ equal to the column space of the
incidence from the opposite shore. Write $\Pi_U$ for orthogonal
projection, and put
\[
        v=\Pi_U{\bf1},\quad E=\frac{vv^\top}{\|v\|^2},\quad
        C=\Pi_U-E,\quad b_0=\dim U-1,\quad
        E'=\frac{J}{\|v\|^2}.
\]
The row sums show $v\ne0$, and $b_0\ge1$ since a nonuniform
prime has nonproportional incidence rows. Ordered automorphisms
preserve $U$ orthogonally and fix $v$. Their action on
$\im C$ is faithful on class permutations. Indeed fixing this
subspace pointwise fixes $U$ pointwise, hence every incidence
column and therefore every row class. Opposite classes are
then fixed too.

Write $M_l^+$ for the inverse between the incidence image
spaces, zero on their orthogonal complements. It exists since
the two-step block is a positive definite Gram operator on its
image. Put $M_0^+=\Pi_U$. Thus $M_l^+M_l=\Pi_U$ in all cases.
The projections and inverses are rational by rational bases
of the image spaces. The longer inverses are products of the
fixed one-step inverses.

Take two routes to a common terminal fiber with lengths $l,l'$,
using separate intermediate cores and a common core at arrival.
In the ordered problem require equal parity. On the chosen
source slot prescribe the matrix
\begin{equation}\label{fix:sourcepair}
            X_{l,l'}(z)=(M_l^+)^\top(z b_0 E-C) M_{l'}^+ .
\end{equation}
On each terminal slot use $E'+zC$. All other indices within
the fibers are unrestricted. The source matrix is invariant
under ordered automorphisms and constant on classes, by
equivariance of walks, so these are allowed prescriptions.
For one consistent global slot the entrywise inner product
satisfies
\begin{equation}\label{fix:pairzero}
     \left\langle X_{l,l'}(z),M_l(E'+zC)M_{l'}^\top\right\rangle
         =\langle z b_0 E-C,E+zC\rangle=0 .
\end{equation}
This holds identically in $z$.

\begin{lemma}\label{fix:pairtest}
At lengths $l,l'\le L_i$ the coefficient of $z$ in the
contraction on the two routes is nonnegative, and is positive
exactly for feasible routes with different records.
\end{lemma}

\begin{proof}
For feasible routes write $j,j'$ for their arriving slots
and $G_\gamma,G_{\gamma'}$ for the permutation matrices of
their inverse relabelings, taking local unit vectors to the
reference ending shore. Put
\[
                     a_\gamma=\frac{\sum w_\gamma}
                                          {\|v\|^{k'-1}},
\]
and similarly for $\gamma'$. By \eqref{fix:arrival} the
coefficient in question is
\begin{align*}
 &[z]\left\langle X_{l,l'}(z),
       Z_\gamma\big((E'+zC)^{\otimes k'}\otimes J\big)
                                          Z_{\gamma'}^\top\right\rangle\\
 &\hspace{12mm}=a_\gamma a_{\gamma'}
       \left(b_0-{\bf1}_{j=j'}\,
       \tr\left(G_\gamma^\top G_{\gamma'}\big|_{\im C}\right)\right).
\end{align*}
Indeed the source term $zb_0 E$ uses $E'$ in every terminal
slot. After inversion the selected slot supplies $v/\|v\|$
on each side and the rest supply the two masses. The other
linear term uses $-C$ at the source and $zC$ in just one
terminal slot. Unless that slot is selected on both routes,
one selected coordinate is summed against the all-ones vector,
giving after inversion a multiple of $v$ killed by $C$.
If both select it, contraction on that coordinate gives the
negative trace and the same two masses. An orthogonal matrix
has trace at most its dimension, with equality only at the
identity, by its squared distance to the identity. Faithfulness
and positivity of the masses give the result.
\end{proof}

\begin{example}
For the two-vertex divisor of Section~\ref{fix:two}, $U=\R^2$,
$E=E'=J/2$ and
\[
                       C=\tfrac12\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
Suppose the terminal ball has two slots. An arrival in the
first slot and one in the second give coefficient
$(\sum w_\gamma)(\sum w_{\gamma'})/2$. For two arrivals in
the same slot the trace is one, cancelling this entire term.
There is no possible relabeling within a slot in this case.
\end{example}

\subsection{Selecting an arriving mark}\label{fix:marktest}

For a marked test use the same route twice, with the same
intermediate anchors but distinct pins and paths. Use a single
four-pin core at each intermediate anchor with the tensor
product of the two class averages. This enforces identical
transfers at every placement of the anchors. In a zero-length
route identify the two respective source and terminal pins,
keeping the two pairs distinct. At the source use
\[
                       X=(M_l^+)^\top C M_l^+ .
\]
At the terminal anchor $w$ expose a third pin $u$ in the fiber.
On each $P$ slot put $C$ on the two arrivals if the pair of
classes of $(w,u)$ in that slot has the chosen orbit $\alpha$,
and $J$ otherwise. On other primes require all three pins to be
in the projected anchor class. We will select the rooted ball
with $u$ differing at precisely one slot. Attach separately
the excluding graph of Section~\ref{fix:events}, calling it
$E_\alpha$ to distinguish it from the projection $E$.

If the marked orbit is present on a particular global slot,
$E_\alpha$ vanishes modulo $p$ there. Otherwise the all-ones
table on that slot gives zero in the path contraction, since
\[
                          C M_l^+ M_l{\bf1}=0 .
\]
At a placement with the prescribed ball and mark, omit
$E_\alpha$ temporarily. The contraction has the form
$\langle X,Z_\gamma Y_0 Z_\gamma^\top\rangle$, with $Y_0$
equal to $C$ on the indicated slot and all-ones elsewhere.
It is nonnegative since both tables are positive semidefinite.
For a feasible route through the first event,
\eqref{fix:arrival} makes it strictly positive if the record
reaches that slot. It is the square of the remaining mass
times $\tr C>0$. If it reaches another slot the all-ones
identity gives zero.

Order the two kinds of tests, which we call \emph{probes}, by
maximum route length, with any fixed tie order on the kind,
lists of segment lengths and marked orbit when used. Ignore
actual anchors, ball shapes and the particular excluding graph
in this order. A probe is available at a root slot if its
comparison coefficient or its marked contraction is nonzero
for some choices of light anchors, with an excludable mark at
that placement in the latter case. Use rational values for
these tests, with the separate excludability requirement modulo
$p$. We have proved the following consequence.
\begin{corollary}\label{fix:first}
A slot's first available probe has maximum length $L_i$, with
none available on a global slot. At that first probe all
contributions are nonnegative wherever the mark conditions
hold, and some such contribution is positive.
\end{corollary}
\begin{proof}
Before the first event the two calculations give zero. At an
event the corresponding construction gives a positive value.
Both calculations apply through its length, including any
ties. On a global slot the whole comparison polynomial vanishes
and no mark on it can be excluded.
\end{proof}

\subsection{Reading the exchange by odd paths}\label{fix:odd}

When all ordered multiplicities are present, there can still
be a deficit in the action of the exchange of shores on a
self-opposite type $P$. By Lemma~\ref{lem:exchange} the counts
to check are fixed slots of each conjugacy class of reversing
involutions, called \emph{polarities}, and exchanged pairs.
We give a table for either count. It applies to the whole set
of global slots of type $P$, which is invariant under exchange.

Suppose a reference polarity exists and use it to identify
the two shores, including actual twin indices. Incidence is
then a symmetric matrix $A$. Write $U=\im A$, $r_0=\dim U$,
$v=\Pi_U{\bf1}$, and $E=vv^\top/\|v\|^2$. A fixed slot carries
a left-to-right permutation $S$, the reference being $I$.
The ordered automorphism group $\Gamma$ acts by
$S\mapsto g_r S g_l^{-1}$, where $g_l,g_r$ are its two actions.
These permutations and $S$ preserve $U$ orthogonally and fix
$v$. For $g_l,g_r$ this follows from preserving incidence,
and for $S$ from composing two reversing isomorphisms. One
can take all actual lifts preserving the class maps. On a
pair of exchanged slots we can align the two inverse maps
using the reference polarity.

\begin{lemma}\label{fix:oddtable}
For a selected fixed-polarity class take it as reference.
For a selected pair count use any reference polarity.
For any odd $l\ge3$ there is an invariant table $O(x)$ on
$j$ pairs of starting positions per slot, polynomial in $x$,
where $1\le j\le n_P-1$ in the fixed case, $n_P$ the number
of left classes, and $j=2$ in the pair case. On joining the
pairs by paths of length $l$ with exchange at the last end,
the order at zero of the global contraction is exactly the
selected count. For $t$ global slots its leading sign is
$(-1)^t$ in the fixed case and positive in the pair case.
\end{lemma}

\begin{proof}
Take a rational matrix $X(x)$ from the right $U^{\otimes j}$
to the left one, zero on the orthogonal complement and
intertwining the two ordered actions. Use
\[
                        O(x)=X(x)\big((A^l)^+\big)^{\otimes j}.
\]
It is invariant on the left and class-constant. Send the second
tuple of indices of the table along the paths to the exchanged
first tuple. Summing those indices cancels the inverse walks.
For a fixed slot and an exchanged pair, respectively, the
answers are
\begin{equation}\label{fix:oddtraces}
                  \tr\big(X(x)S^{\otimes j}\big),
                      \qquad \tr\big(X(x)^2\big).
\end{equation}
For the second identity the remaining indices contract across
the swapped slots.

For a fixed class we first construct a nonzero symmetric
intertwiner $X_0$ with trace in the first expression zero on
the selected orbit and negative on the others. Write
$\chi(S)=\tr(S|_U)$. This is an integer by rationality and
finite order. The full trace on the $n_P$-dimensional
class-constant space counts fixed classes, so
$\chi(S)\ge r_0-n_P$. A nonidentity class action has
$\chi(S)\le r_0-2$. To check the last bound, some binary
column $w$ of $A$ is moved. Hamming distance gives
$\|w-S^2w\|^2\le2\|w-Sw\|^2$. A trace deficit less than two
would make every moving eigenvalue have positive real part,
since nonreal ones occur in conjugate pairs and $-1$ alone
costs two. For each such eigenvalue $\lambda$,
$|1+\lambda|^2>2$, giving the strict reverse inequality by
orthogonal decomposition on $U$.

Take $j=n_P-1$ and put
\[
                          q(z)=\prod_{a=r_0-n_P}^{r_0-2}(z-a).
\]
Average $q(\chi(S))$ over $S\mapsto g_r S g_l^{-1}$ and
subtract its value after averaging at $I$. Indeed $q(\chi)$
is positive at the identity class action and zero elsewhere.
The difference has precisely the desired trace values.
Before averaging, each power $\chi(S)^h$ is obtained in
\eqref{fix:oddtraces} using
$\Pi_U^{\otimes h}\otimes E^{\otimes(j-h)}$.
Averaging $(g_l^{-1})^{\otimes j} X g_r^{\otimes j}$ gives an
intertwiner and preserves symmetry since interchanging the
two actions preserves the group under the reference polarity.
The subtracted constant uses $E^{\otimes j}$. If the resulting
matrix is zero there is only one orbit. In that case take
$j=1$ and $X_0=A-\tr(A)E$. This is a symmetric intertwiner,
nonzero by $r_0\ge2$ and of zero trace on the unique orbit.

Now put $X(x)=X_0-x E^{\otimes j}$. Each selected fixed slot
contributes $-x$, each other fixed slot a negative constant at
zero, and each pair a positive constant there since
$\tr(X_0^2)>0$. The number of fixed slots has the parity of $t$.

For a pair count take $j=2$. In $U^{\otimes2}$ use the vectors
$v\otimes v$ and the vector listing the entries of $\Pi_U$.
Both are fixed by the two tensor actions and by
$S^{\otimes2}$. They are independent by the ranks $1,r_0$
of their matrices. On their span in this basis take
\[
                         X(x)=\begin{pmatrix}1+x&1\\-1&1+x\end{pmatrix}
\]
and zero on its orthogonal complement. The two traces are
$2(1+x)$ and $2((1+x)^2-1)$, proving the assertion.
\end{proof}

%% file: fixfinish.tex
\section{Selecting the balls and removing the names}\label{fix:select}

Each probe is designed for particular small balls. We must
extract a single test without controlling where its vertices
are sent. The method is to select all the balls with one large
polynomial, then apply Lemma~\ref{fix:pair} only to the short
exclusions at marked terminals. The long paths enter the
weights of the pairing and are used just once.

\subsection{The arrangements to be evaluated}\label{fix:data}

We consider a source core and at most $\log_2 \kappa$ probes with
their respective pairs of pins at that common source, possibly
also a bounded number of odd return paths. Each probe has
intermediate cores and one terminal core as in
Section~\ref{fix:detect}, with distinct vertices between cores
apart from the pin identifications for steps of length zero.
For a marked probe the two routes share their intermediate
anchors as described in Section~\ref{fix:marktest}. Give each
core a specified rooted ordered ball of order at most $\kappa$,
also naming $u$ in the ball at a marked terminal. The
arrangement, including the path lengths, tables and a
coefficient to extract, will be specified in
Section~\ref{fix:finish}. The number of cores, their pin
counts and the degrees of the table polynomials are bounded
in terms of $G,\kappa$. Lengths are $O_{G,\kappa}(N)$.

All final counts are ordinary. On each ordered piece we use
the unique lifts for the prescribed shore convention at its
anchor. Odd return paths use exchange at their last end.
In the two-vertex case the conventions of Section~\ref{fix:two}
apply, so paths to the same terminal may have different parities.
For fixed images of the external names these evaluations are
exact ordinary counts on the pieces, regardless of any extra
edges between the external names. The vanishing we will prove
on $G$ is conditional on \emph{every} such placement. It does
not require positivity or prior cancellation.

\subsection{One union of ordinary neighborhoods}\label{fix:union}

At each core attach a named copy of its specified ball with
the center identified with the anchor. Identify also the
exposed marked pin with the corresponding ball name if present.
The other pins remain private. Use separate ball copies at
different cores, even if their designated images coincide.
Require all ball edges. By Section~\ref{sec:invert}, impose
injectivity within each shore and exact incidence across the
shores in a signed sum. For ordinary maps this is induced
embedding into the cover with the stipulated lift. Opposite
shores can have matching ordinary images.

Let $I$ be all names in the copies at distance strictly below
$R$ from their respective centers, and $B_0$ the sum of the
orders of the copies. For a placement $\alpha$ in $H$ put
\[
        U(\alpha)=\left|\bigcup_{z\in I}N_H(\alpha_z)\right|,
        \qquad M=\max_{\alpha:I\to V(H)} U(\alpha).
\]
The maximum ignores all edge conditions. The union is on
ordinary vertices, counting a loop neighbor once. Take the
polynomial of degree at most $M$ which is one at
$0,\ldots,\min(B_0,M)$ and zero at the remaining integers
through $M$. Its interpolation denominators are units for
$p>\max(N,B_0)$. A factor $U$ is implemented by a fresh
vertex seeing at least one of the indicated names. Use
inclusion-exclusion over nonempty subsets, so every term
joins it to the graph. The polynomial costs at most $M$
new vertices in any term.

On a surviving placement every interior image has degree at
most $B_0$. At each such name use the additional polynomial on
$0,\ldots,B_0$ selecting exactly its indicated degree in the
ball, implemented by fresh leaves. This costs $O_{G,\kappa}(1)$
vertices. There can now be no neighbor outside the copy
at any interior name. Following shortest paths from the
center proves that it exhausts the full ball. Conversely
every required collection of ball isomorphisms survives,
since every ordinary neighbor of an interior position is
represented in its copy. Thus the product of these operations
is the exact ball indicator on $H$.

All identifications within one copy preserve simplicity.
The only contacts outside a copy are the anchor and possibly
the exposed pin on the same shore. There is no edge between
these in its core or its excluding graph, and we will require
the same in its companion. The added stars have fresh centers.
Hence no merge creates a loop. A count after a merge can be
read as a sum over assignments of the original labels with
the corresponding equalities. This preserves any vanishing
proved separately for each assignment.

There is a useful estimate for the cost $M$. In a component
and about a root as in Section~\ref{fix:layers}, take a
placement attaining $M$. Each of its ordinary interior
images has at most two lifts in this component. The neighbors
of either lift meet at most three distance levels about the
root. Thus all but at most $6|I|$ of the intermediate levels
\eqref{fix:range} project entirely outside the counted union.
Writing $\mathcal D$ for these remaining levels, we have
\begin{equation}\label{fix:unused}
                   N-M\ \ge\ \tfrac12\sum_{d\in\mathcal D}|S_d(x)|.
\end{equation}
The projection is at most two-to-one. In the ordinary metric
of Section~\ref{fix:two} omit the factor $1/2$. This works
even if the maximizing assignment uses other components.

\subsection{A weighted pairing for the short pieces}\label{fix:weighted}

Here are sufficient conditions for extracting one graph from
a proposed arrangement. Write $x$ for a distinguished polynomial
variable, and take precision $1\le e\le\lfloor\log_2 m\rfloor$.
This covers every required prime multiplicity, since each
nonuniform prime has at least two positions per shore in its
cover or ordered graph. Repeat every
marked exclusion $e$ times, gluing its copies on all their names
and keeping their interiors private. Let $\alpha$ range over
placements of the ball names and $\beta$ over placements of
the further names of the exclusions. Put
\[
                V(\alpha,\beta)
                    =\prod_i h_H(E_i\,;\,\alpha,\beta)^e,
\]
with value one for the empty product. Define $W_0(\alpha)$
to be the specified rational coefficient of the contraction
of the tables and paths on $H$, including a specified overall
sign but \emph{omitting} the scalar factors of
\eqref{fix:corevalue} and the separate exclusions. Set it
to zero if any required ball isomorphism fails.

\begin{proposition}\label{fix:extract}
Suppose the coefficient uses $x^g$ with $g<e$. Assume that
after substituting $x=p u$ the count on $G$ with the repeated
exclusions is zero modulo $p^e$ at every placement of the
external names, for every specialization of the other variables
and $u$. Suppose further that
\begin{align}
  V(\alpha,\beta)\not\equiv0\pmod p
         &\ \Longrightarrow\ W_0(\alpha)\ge0,\label{fix:sign}\\
  V(\alpha,\beta)\not\equiv0\pmod p,\quad W_0(\alpha)>0
         &\quad\text{for at least one placement}.\label{fix:strict}
\end{align}
The prime may be chosen before the probes, as described below.
There is then an actual witness of order at most
\begin{equation}\label{fix:allcost}
          M+\mathcal L+C_G(1+\rho)\log^4(2+\kappa)+L^{O_{G,\kappa}(1)},
\end{equation}
where $\mathcal L$ is the sum of all route and odd path
lengths, counting both paths in each probe.
\end{proposition}

\begin{proof}
For each possible arrangement and coefficient form in advance
the nonnegative weights
\[
                          W_+(\alpha)=\max(W_0(\alpha),0).
\]
These do not require knowing the graphs $E_i$. At the
arrangement eventually selected, \eqref{fix:sign} implies
\[
             W_0(\alpha)V(\alpha,\beta)
                    \equiv W_+(\alpha)V(\alpha,\beta)\pmod p .
\]
Use Lemma~\ref{fix:pair} on coordinates $(\alpha,\beta)$ with
positive $W_+$, weighted by that number. The family of vectors
comes just from short attachments. At each marked terminal
allow a connected simple graph on the two indicated names and
its further names, with no direct edge between the two indicated
names. Use disjoint interiors between the pieces. This includes
the repeated exclusions after suppressing duplicate edges.
Ignore the other ball names in the vectors. If there are no
marked terminals take just the constant vector. By
\eqref{fix:strict} the chosen vector is nonzero modulo $p$ on
the indicated coordinates. There is a companion in the same
family of no greater total order, with vector $V'$, such that
\begin{equation}\label{fix:nonzero}
      \sum_{\alpha,\beta}W_0(\alpha)V(\alpha,\beta)
                              V'(\alpha,\beta)\not\equiv0\pmod p .
\end{equation}
Indeed this holds with $W_+$ by the pairing and hence with
$W_0$. Glue that companion on the same names.

For clarity, the complete family of arrangements used below
is small enough for a simultaneous prime choice. For fixed
$G,\kappa$ there are only $N^{O_{G,\kappa}(1)}$ possibilities for path
lengths, numbers of steps, rooted balls, orbits, source
assignments of table types, orders of extraction and signs.
All rational weights have polynomial bit size in $2N$.
The number of pins is bounded, the paths have at most
$N^{O_{G,\kappa}(N)}$ maps, and inverse walks are products of
fixed rational matrices. Thus denominators divide a common
power of a fixed integer with exponent $O_{G,\kappa}(1+N)$.
Protect their denominators and nonzero numerators, including
those of $W_+$. There are $O_{G,\kappa}(L^4)$ further names
independently of $p$ by Proposition~\ref{fix:exclusion}, and
$\exp(L^{O_{G,\kappa}(1)})$ placements. Include every grouping
of such names among the boundedly many terminals and all size
bounds through $N^3$ for the short attachments. Their entries
have polynomial bit size. The simultaneous exclusions in
Lemma~\ref{fix:pair} and those in the local comparisons and
Lemma~\ref{fix:core} are therefore covered by
Section~\ref{fix:prime}. We can take $p>N$ above all fixed
thresholds with $\log p=L^{O_{G,\kappa}(1)}$. At such primes
\eqref{fix:near} and the repeated graphs fit the protected
range for all large $N$. The excludable marks and resulting
first probes may now depend on $p$.

Finally use $x=p u$ at precision $p^e$ and realize all tables
on a bounded integer grid of specializations of the variables,
including $u$. Take the same word parameter $s=O_{G,\kappa}(\log p)$
in Lemma~\ref{fix:core} throughout. On $G$ every actual graph
of every selection term has count zero modulo $p^e$ by the
conditional vanishing. On $H$ sum the selection terms first.
At every surviving placement the factors $A_c B_c^s$ are the
same units, independently of the placement and grid point.
Interpolate the specified monomial with $u^g$ in place of
$x^g$, using a grid larger than the degrees in each variable.
All interpolation denominators are units. The answer modulo
$p^e$ is, up to a common unit, $p^g$ times the sum in
\eqref{fix:nonzero}. This is nonzero since $g<e$. Some actual
graph thus has count nonzero modulo $p^e$ on $H$. It is a
witness even if its integer count on $G$ is zero.

The graph is connected by the cores, paths and attachments.
The selectors cost $M+O_{G,\kappa}(1)$ vertices. Besides the paths
and the bounded number of cores we use at most $\log_2 \kappa$
marked exclusions as in \eqref{fix:near} with $a=10\rho$,
repeated a bounded number of times depending only on $G$,
and a companion of no greater order. This gives
\eqref{fix:allcost} with $C_G$ independent of $\kappa$.
\end{proof}

\section{Proof for a fixed divisor}\label{fix:finish}

We assemble the probes to meet the hypotheses of
Proposition~\ref{fix:extract}. The same source table will
test many slots without naming or ordering indistinguishable
factors. Minimizing a list of first probes lets us control signs
at every contributing placement, even in components far from
the one used to construct the table.

\subsection{Selecting and assigning the probes}\label{fix:assign}

Here is the common construction. A source has $k$ local slots of
type $P$. We want to assign $b$ probes to distinct slots without
specifying those slots in the test. The remaining $k-b$ slots
will measure the multiplicity in question. In the ordered case
each such slot contributes $x$. To read the exchange in the
ordinary case we instead use the table $O(x)$ of
Lemma~\ref{fix:oddtable} on $j$ pairs of pins for odd paths.
Thus we can include the ordered case by taking $j=0$ and the
scalar $O(x)=x$.

\paragraph{Choice of the list.}
In each application we specify eligible light roots with the same
$k$, including an initial root $x_0$ with at least $b$ finite first
probes. Write $D^0$ for its smallest $b$ first probes in sorted
order, counting ties. Consider eligible roots whose smallest $b$
first probes are finite and componentwise at most $D^0$. Choose
the lexicographically least such sorted list $(D_1,\ldots,D_b)$.
This cannot increase any maximum route length. The realizing root
may be in a different component from $x_0$.

At that root choose the $b$ corresponding distinct slots. For each
probe choose anchors, and when applicable a mark and its exclusion
with further placements, giving a positive contraction or comparison
coefficient and a nonzero exclusion value modulo $p$. This is possible
independently for each slot by Corollary~\ref{fix:first}. These choices
specify the rooted balls for the selection.

\paragraph{One table for every slot.}
Write $X_i$ for the source matrix of probe $D_i$. For a comparison
use a distinct variable $v_i$ in place of $z$ in
\eqref{fix:sourcepair} and in its terminal table. Use a single
source core, with $j$ pairs of odd path pins and $b$ pairs of
transfer pins. Prescribe on \emph{every} local $P$ slot the array
\begin{equation}\label{fix:ordertable}
 O(x)\otimes J^{\otimes b}
  +\sum_{i=1}^{b} z_i J^{\otimes j}\otimes
              J^{\otimes(i-1)}\otimes X_i\otimes J^{\otimes(b-i)} .
\end{equation}
Here $J$ is the all-ones matrix and $J^{\otimes 0}=1$. On the other
prime types impose equality to the projected anchor class at all pins.
Repeat each marked exclusion $e$ times for the precision $e$ of the
application. For $b=0$ the list is empty and the table is just $O(x)$.

On $G$ every core at any anchor uses the full ordered cover up to
the indicated shore convention. At an external placement, if some
marked exclusion is zero modulo $p$, its repetitions suffice.
Otherwise the designated marked orbit cannot occur on any corresponding
global slot, by factorization of that pinned count. Assigning a probe
to a global slot gives zero by~\eqref{fix:pairzero} or the all-ones
identity of Section~\ref{fix:marktest}. The intermediate class averages
act identically on the walk images. This calculation factors from all
other indices, even if several slots choose the same probe, since the
odd indices of that summand are unrestricted. Thus only the first
term of~\eqref{fix:ordertable} can survive on each global slot.

\paragraph{Why the signs agree.}
On $H$ we extract
\begin{equation}\label{fix:ordermonomial}
                   x^g\prod_{i=1}^b z_i
                         \prod_{i:\,D_i\text{ comparison}} v_i
                     \qquad(g<e).
\end{equation}
On an exact source ball there are exactly $k$ slots. Each probe must be
assigned to a distinct slot because no summand of the table contains
two $z_i$ variables. For a fixed injection the individual probe
values multiply. Unused source positions on each transfer pair are
unrestricted in the fiber, different pairs have independent pins and
all interiors are private between probes. We can therefore examine the
remaining contraction on the odd pins separately.

Suppose $V\not\equiv0\pmod p$ and the root is eligible. For a
nonzero contribution, the first available probe of each assigned
slot is at most the probe assigned to it. Sort these first probes.
The smallest $b$ first probes at the root are componentwise at most
this sorted list, which in turn is at most $(D_1,\ldots,D_b)$.
By minimality all three lists agree. Even before sorting, each
assignment must therefore use the first probe of its own slot.
Indeed assign increasing integer ranks to the probe types in their
fixed order. Each assigned rank is at least the corresponding first
rank, and the sums agree, so equality holds term by term. This also
handles ties.

Corollary~\ref{fix:first} now gives nonnegativity of the probe
product and strict positivity for the chosen injection at the
realizing placement. It remains in each application to check
eligibility for contributing placements, the sign of the remaining
coefficient and the power of $x$ on $G$.

\subsection{An ordered multiplicity deficit}\label{fix:orderedfinish}

Suppose first $m\ge3$ and some component with an edge in $W$
has fewer than $f=f_P$ copies of $P$. Choose a component of
minimum multiplicity $t<f$. Its radius $r$ satisfies
\eqref{fix:margin}. Take $\kappa$ so large that $\rho<\delta N/2$
for all large $N$, allowing the further restriction below.
Choose a light root $x_0$ within $\rho$ of a center, by the
packing argument. We may reverse both shore conventions so
this root is left, replacing $P$ by its opposite if needed.
Put $k=k(x_0)$ and $b=k-f+1$. There are at least $b$ finite
first probes at this root by Lemma~\ref{fix:infinite} and
Corollary~\ref{fix:first}. Use Section~\ref{fix:assign} with
\[
             j=0,\quad O(x)=x,\quad e=f,\quad g=f-1.
\]
Every light left root in $W$ with this $k$ is eligible.
On $G$ the $f$ global slots give a factor $x^f$ unless the
repeated exclusions already suffice. This proves conditional
vanishing at $x=p u$. On $H$ an exact source ball
ensures lightness and the required slot count. Each of the $k-b$
unassigned slots supplies $x$, so their product is exactly $x^{f-1}$.
Its coefficient is one. The sign argument gives~\eqref{fix:sign}
and~\eqref{fix:strict}. Hence Proposition~\ref{fix:extract} gives
the required witness, subject to the final size estimate.

\subsection{The divisor of order two}

For $m=2$, if some ordered component lacks the single prime
of $\widehat G$, its underlying ordinary component lacks $G$.
Take such a component using the ordered minimum in
Section~\ref{fix:radius}. If all ordered multiplicities are
present, the bipartite components with edges already contain
$G$ as an ordinary factor by forgetting the shores of the
quotient. Any remaining failure on a component with edges is
in a nonbipartite one lacking $G$, to which the ordinary
minimum applies. In both cases the ordinary radius satisfies
\eqref{fix:margin}.

Use Section~\ref{fix:orderedfinish} directly on ordinary
components in the convention of Section~\ref{fix:two}, with
$f=1$ and $t=0$ on the chosen component. Thus $b=k$, $g=0$ and
$j=0$. Every slot must receive a probe. The search for the
minimal list now ranges over light ordinary roots. The
calculation \eqref{fix:pairzero} uses the symmetric incidence
matrix, with no parity requirement between the two lengths.
On the divisor the identification of the two shores agrees
with the ordinary identification, so the same conditional
vanishing applies. The coefficient proof is unchanged. For
the size estimate these are ordinary spheres.

\subsection{An ordinary multiplicity deficit}\label{fix:ordinaryfinish}

Let $m\ge3$ and suppose every required ordered multiplicity
is present on every component with an edge in $W$. Every
bipartite component with an edge in $H$ then has $G$ as a
factor. By Lemma~\ref{lem:exchange} a missing ordinary
multiplicity on a nonbipartite component must come from a
self-opposite type $P$. Indeed distinct opposite types must
pair and yield the same ordinary prime for every identification.
Choose a deficient count of fixed slots of a specified polarity
class or a deficient count of exchanged pairs. Write $e\ge1$
for the required count and minimize the actual count $g<e$
over nonbipartite components. Among the minimizers take one
of smallest total ordered multiplicity $t$ of $P$. Here
$t\ge f=f_P$. The count minimized is an ordinary prime
multiplicity, so the chosen component's cover has radius
$r$ satisfying \eqref{fix:margin}.

Let $\tau$ be exchange in this cover. Choose a light left
root $x_0$ within $\rho$ of a center, using $\tau$ if needed,
and put
\[
  l=\max\{3,\operatorname{dist}(x_0,\tau x_0)\},
               \qquad k=k(x_0),\qquad b=k-t .
\]
There is an odd walk of length $l\le r_{x_0}+2$ from $x_0$
to $\tau x_0$, padding by backtracks. Use Lemma~\ref{fix:oddtable}
at this length. A reference polarity is available from the
specified class in the fixed case, and in the pair case
from the chosen component, since $t\ge f$ and it has fewer
pairs. In both cases
\[
             j\le J_*=\max\big(\{2\}\cup
                     \{n_S-1:S\text{ has a fixed slot in }Q\}\big)
                        \le m-1 .
\]
Here $n_S$ counts left classes and fixed slots refer to the
exchange of $Q$.

At any potential source the central fiber varies every global
$P$ slot freely, by restriction. Join $j$ pairs of starting
positions in that fiber by ordinary paths of length $l$,
thus from the fiber to its image under exchange in the cover.
With all nonglobal indices unrestricted in the fiber, the
contraction on the remaining positions is a nonnegative
\emph{residual odd count}. It is independent of the global
odd polynomial, because the whole set of global $P$ slots is
exchange-invariant. It is positive at $x_0$ by projecting
the indicated walk and using it on each path. This argument
on class tuples with product multiplicities suffices because
all tables are class-constant and $l>0$.

Use Section~\ref{fix:assign} with this $j$ and $O(x)$ and the
specified $e,g$. At $x_0$ all $b$ nonglobal slots have finite first
probes and all global slots have none. Eligible roots are light
left roots in nonbipartite components with the selected orbit count
$g$, global multiplicity $t$, the same $k$ and positive residual
odd count at length $l$.

The odd paths make the assembled
graph nonbipartite, since their ends are on the same shore
of the connected source core. Already over $\Q$ the contraction
vanishes on a bipartite component, since both pins of each
odd path project to the same shore there. Comparison probes
still have equal parities on their two routes.

On $G$ all global slots must use the first term
of~\eqref{fix:ordertable} unless the exclusions already suffice.
The resulting odd polynomial has a factor $x^e$ by
Lemma~\ref{fix:oddtable}. This gives vanishing at $x=p u$.

On $H$ we verify eligibility for~\eqref{fix:ordermonomial}.
Suppose $V\not\equiv0\pmod p$. Probes assigned to
global slots give zero \emph{over the rationals}. In fact a
marked terminal selecting that global slot would force its
excluding graph to be zero modulo $p$ by projection, and
in its absence the all-ones identity is exact. Comparison
probes on a global slot vanish identically. Every surviving
term therefore contains the global odd polynomial. Components
whose selected count exceeds $g$ disappear in the specified
degree. Among the rest the global multiplicity $t'$ is at
least $t$. With exactly $k$ slots in the selected source
ball, the $b=k-t$ mandatory probes require $t'=t$ and
occupy every nonglobal slot. Thus all residual odd indices
are unrestricted, and a nonzero contribution requires a
positive residual odd count. These are precisely the eligibility
conditions for Section~\ref{fix:assign}, which gives positivity
of every nonzero probe product. The leading sign of the
global odd polynomial is common by Lemma~\ref{fix:oddtable},
since $t$ is fixed. Include that sign in $W_0$. This gives
\eqref{fix:sign} and \eqref{fix:strict}, also for the empty
probe list.

\subsection{Paying for paths by distance levels}\label{fix:account}

Use the original component and root $x_0$ before minimizing
the probe list. Write $h(d)$ for the number of maximum lengths
in $D^0$ exceeding $d$. The sum $\mathcal L$ of all path
lengths is at most
\[
                    j(r_{x_0}+2)+2\sum_{d\ge0} h(d),
\]
taking $j=0$ when there are no odd paths. Indeed minimization
does not increase any maximum length. Use \eqref{fix:unused}
at this original root, even though the chosen ball shapes
might come from a different component. At a retained
intermediate level put $h=h(d)$.
\begin{itemize}
\item In Section~\ref{fix:orderedfinish}, half the sphere
size gives at least $m\,2^{h-1}\ge 2h+1$ when $h>0$, and at
least $m$ otherwise.
\item For $m=2$ the ordinary sphere gives at least
$4\cdot 2^{h-1}\ge2h+1$ when $h>0$, and at least four
otherwise.
\item In Section~\ref{fix:ordinaryfinish} half the sphere
gives at least $m\,2^h$. Since $2\le J_*\le m-1$,
$j+2h\le J_*2^h\le m\,2^h-1$.
\end{itemize}
These bounds are those of Section~\ref{fix:layers}. Each
retained level therefore pays for its paths and saves at least
one vertex. There are at least
$r-O_G(1+\rho)-O_{G,\kappa}(1)$ such levels. All omitted levels
up to $r_{x_0}+L_0+2$ cost at most
$O_G((1+\rho)(1+\log \kappa))+O_{G,\kappa}(1)$ in path charges,
by Lemma~\ref{fix:infinite} and $k\le\log_2 \kappa$. Their
sphere sizes need no upper bound. Consequently
\[
             M+\mathcal L\le
             N-r+O_G((1+\rho)(1+\log \kappa))+O_{G,\kappa}(1).
\]
Proposition~\ref{fix:extract} gives an actual witness with
\[
       |F|\le N-r+C_G(1+\rho)\log^4(2+\kappa)+L^{O_{G,\kappa}(1)} .
\]
The coefficient $C_G$ is independent of $\kappa$. The radius $R$
was fixed from $G$ alone. By \eqref{fix:parameters} we can
first choose $\kappa$ so large that for all large $N$ we have
$\rho<\delta N/2$ and the middle positive term is at most
$\delta N/2$, since $\log^4(2+\kappa)/\kappa\to0$. Then take $N$
large enough that the last term is at most $\delta N/4$.
Using \eqref{fix:margin}, every deficit thus yields a witness
of order at most $(1-\delta/4)N$.

If there is no deficit, every component with an edge has
the factor $G$. Passing the singleton test leaves a multiple
of $m$ isolates. Each group of $m$ is accounted for by one
isolated vertex of the quotient. Taking the disjoint union
of the quotients and restoring the canceled uniform factor
proves Theorem~\ref{thm:fixed}, with
$\varepsilon_G=\min(1/2,\delta/4)$ in the nontrivial case
and $1/2$ when uniform cancellation alone suffices.

%% file: end.tex
\section{What remains open}\label{sec:open}

The main question is whether every failure has a witness with at most
$|H|$ vertices. Proposition~\ref{prop:sharp} shows that even a uniform
saving of one vertex would need further restrictions. It is also open
here whether $N-2$ is the right general bound for sufficiently large
simple targets.

At bounded degrees a remaining regime is particularly concrete.
Theorem~\ref{thm:fixed} takes care of bounded $m$, and
Theorem~\ref{thm:growing} takes care of large $m$ and large $N/m$.
Can one remove simplicity and regularity from Theorem~\ref{thm:ratio}?
When the divisor is irregular, the number of ways to map even a
single new leaf can depend on the image of its parent. With loops,
merging the ends of an edge in the inversion for distinctness can
produce a test outside the permitted family. The signed expansion of
Theorem~\ref{thm:signed} still applies after the common multiplicity
has been removed. The question is how to recover a genuine product
from that information.

\clearpage
\begingroup
\small\raggedright
\phantomsection
\addcontentsline{toc}{section}{References}
\apptocmd{\thebibliography}{\setlength{\itemsep}{2pt plus .2pt minus .2pt}}{}{}
\bibliographystyle{linkedtitles}
\bibliography{references}
\endgroup